\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr,booktabs}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={The generalized Hall--Paige conjecture for groups without sporadic composition factors},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\abs}[1]{\lvert#1\rvert}
\allowdisplaybreaks

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The generalized Hall--Paige conjecture for\\[3pt] groups without sporadic composition factors\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small December 30, 2026\\[3pt]Version 1.1.0\quad\href{https://doi.org/10.5281/zenodo.25794205}{doi:10.5281/zenodo.25794205}\\[2pt]First public release and DOI: December 30, 2026 (UTC)\par}
\end{center}
\vspace{6pt}
\begin{abstract}
Take triples of points from a set of $v$ points, and label each point of a triple with an element of a finite group $G$. Labels $g_i$ and $g_j$ give the pair $i,j$ the quotient $g_ig_j^{-1}$. When can a collection of labelled triples give every pair of points every element of $G$ exactly $t$ times? Such a collection is a generalized Bhaskar Rao design with blocks of size three. On three points with $t=1$ this is the problem that Hall and Paige posed in 1955 and that Wilcox, Evans and Bray settled. For four or more points, Abel, Combe, Price and Palmer conjectured that simple counting and parity conditions decide the answer. This is the generalized Hall--Paige conjecture.

The author's previous paper proved the conjecture for all sufficiently large groups, without an explicit cutoff. Here we prove it for every finite group, of any size, that has no sporadic composition factor. Repeated triples are allowed. The class contains every solvable group, every alternating group, every finite simple group of Lie type, and every group built from these by repeated extension. For $t=1$, designs exist on four points exactly when $\abs G$ is even, on five when it is divisible by three, on six when divisible by four, and on eight when divisible by six. Together the two papers leave at most finitely many open cases, all with a sporadic composition factor.

A group of least order for which our theorem failed would have a normal subgroup of index prime to three that is, modulo a cyclic central $2$-group, a product of at most five copies of one simple group. We rule it out by dividing the simple group into double cosets and filling them with triples whose quotients multiply to the identity. Some finite cases are checked by computer, and parts of the proof are formalized in Lean~4 assuming published theorems.
\end{abstract}

\section{Introduction}
Take five points. Their ten pairs cannot be split into triangles, because three does not divide ten. Now give each point of a triangle a label from a finite group $G$ of order $n$, and ask instead that every pair of points see every element of $G$ exactly once as the quotient of its two labels. There are $10n$ quotients to supply and each triangle supplies three, so three must divide $n$. Is that enough? For the groups treated here it is.

In general, let $G$ be a finite group and let $v$ and $t$ be positive integers. A \emph{labelled triple} is a set of three of the $v$ points together with an element $g_i$ of $G$ at each of its points $i$. It gives the ordered pair $(i,j)$ the quotient $g_ig_j^{-1}$. A \emph{design} on $v$ points over $G$ of multiplicity $t$ is a collection of labelled triples, repetitions allowed, that gives every ordered pair of distinct points every element of $G$ exactly $t$ times. These are the generalized Bhaskar Rao designs of block size three.

On three points with $t=1$, writing the three quotients of a triple as $x$, $x^{-1}f(x)$ and $f(x)$ turns a design into a complete mapping of $G$: a permutation $f$ of $G$ for which $x\mapsto x^{-1}f(x)$ is also a permutation. Hall and Paige \cite{hp} proved in 1955 that a complete mapping can exist only if the Sylow $2$-subgroups of $G$ are trivial or noncyclic, and conjectured the converse. Wilcox \cite{wilcox} reduced the conjecture to the $26$ sporadic simple groups and the Tits group. Evans \cite{evansadm} and Bray completed the proof, and Bray and coauthors \cite{bray} recorded the last case.

For four or more points, Abel, Combe, Price and Palmer \cite{abel} conjectured in 2009 that the necessary conditions are again sufficient, and Abel, Combe, Nelson and Palmer described the conjecture as a generalization of the Hall--Paige conjecture \cite[Conjecture 7]{twogroups} and later named it the generalized Hall--Paige conjecture \cite[Conjecture 13]{odd}. We use Nelson's formulation \cite[Theorem 10 and Definition 12]{nelson}, which covers every multiplicity.

\begin{theorem}\label{main}
Let $G$ be a finite group of order $n$ with no sporadic simple group among its composition factors, and let $v\ge4$ and $t\ge1$ be integers. A design on $v$ points over $G$ of multiplicity $t$ exists if and only if
\begin{enumerate}
\item $nt$ is even or $v$ is odd,
\item $3$ divides $nt$ or $v\not\equiv2\pmod3$, and
\item if $n\equiv2\pmod4$, then $t$ is even or $v\equiv0,1\pmod4$.
\end{enumerate}
\end{theorem}

The conditions are necessary for every finite group. The content of the theorem is that they suffice. By the classification of finite simple groups, its hypothesis says that every composition factor of $G$ is cyclic of prime order, alternating, a simple group of Lie type or the Tits group. The factors may occur any number of times and in any mixture, and nothing is assumed about how $G$ acts on them. The theorem says nothing about a group with a sporadic composition factor. We do not claim that the conjecture fails for such a group, or that it would follow for all of them from a check of the $26$ sporadic groups.

\subsection*{Earlier work, and what remains}
For four or more points the conjecture was known for several families of groups. Ge, Greig, Seberry and Seberry \cite{ge} completed the case of abelian groups, after work of several authors. Abel, Combe, Nelson and Palmer settled nilpotent groups of even order \cite{twogroups}, groups of odd order \cite{odd}, supersolvable groups and solvable groups of order prime to three \cite{supersolvable}, and groups of order $2^a3^b$ \cite{twothree}. Nelson \cite{nelson} developed induction theorems for these designs and used them to settle further groups, among them the nonsolvable groups $A_5$, $C_2\times A_5$ and $S_5$. Theorem~\ref{main} covers all solvable groups. Known lifting theorems extend some of these results, for example from $A_5$ to its direct powers. In the sources we searched we found no earlier theorem, apart from the asymptotic one described next, that covers all alternating groups or all simple groups of Lie type.

Kline \cite{large} proved the conjecture for all sufficiently large groups, sporadic factors included, but with no explicit bound. That theorem leaves at most finitely many triples $(n,v,t)$ undecided, and it cannot list them. Theorem~\ref{main} has no size condition but restricts the composition factors. The two proofs have little in common: the first is probabilistic, the second uses the subgroup structure of the simple groups. Together they give the following.

\begin{corollary}\label{both}
There are at most finitely many triples $(G,v,t)$, with $G$ a finite group up to isomorphism, $v\ge4$ and $t\ge1$, for which conditions 1--3 hold and no design exists. In each of them $G$ has a sporadic composition factor.
\end{corollary}
\begin{proof}
By \cite[Theorem 1]{large} with blocks of size three, there are finitely many possible values of $(\abs G,v,t)$, and each order belongs to finitely many groups. Theorem~\ref{main} excludes every group without a sporadic composition factor.
\end{proof}

\subsection*{How the proof goes}
Suppose the theorem fails, and take a counterexample of least order. If $G$ has a normal subgroup $N$ with a complete mapping, a design over $G/N$ lifts to one over $G$, because each of its triples can be filled over $N$. This and similar reductions leave very little. In the groups that remain, twelve divides the order and the Sylow $2$-subgroups are noncyclic, and for such groups a theorem of Nelson \cite[Theorem 13]{nelson} reduces the question to $t=1$ on four, five, six and eight points. On four and six points a least counterexample must itself be simple. On five and eight points it has a normal subgroup which, modulo a central cyclic $2$-group, is a product of at most five copies of one simple group $S$, with a quotient of order prime to three.

It remains to treat each simple group $S$, first alone and then inside such a product. Choose a subgroup $B$ of $S$ that is already understood, usually the stabilizer of a point, a subspace or a flag. Labels inside $B$ are handled by induction. The remaining labels fall into double cosets of a smaller subgroup $U$ of $B$. When three double cosets of equal size contain elements $x$, $y$ and $xy$, and $U$ has a complete mapping, a matching argument of Wilcox \cite{wilcox} lists all their elements in triples with the same property. A design over a small auxiliary group then says which double cosets to place on which triangles. This follows Wilcox's treatment of three points. The new difficulties are that five and eight points need triples of double cosets in patterns that three points do not, and that the auxiliary design must respect the way $G$ permutes the copies of $S$ and acts on each one.

Section~\ref{red:section} carries out the reduction, and Section~\ref{kit:section} gives the lemmas on double cosets. Sections~\ref{r1:section} to~\ref{exc:section} treat the simple groups: first the groups of Lie type with a doubly transitive action whose two-point stabilizer is a torus, then the alternating, the remaining classical and the exceptional groups. Section~\ref{asm:section} puts the pieces together, and Section~\ref{cmp:section} lists the finite computations.

\section{Reduction to a normal section}\label{red:section}

This section replaces Theorem~\ref{main} by constructions for simple
groups and for one kind of extension of them. We first show that the
three conditions are necessary and collect the results we quote. We
then study a group of least order for which the theorem fails.
Proposition~\ref{red:paired} settles four and six points once these
are settled for simple groups. On five and eight points
Proposition~\ref{red:residual} leaves groups with a normal subgroup
that is, modulo a cyclic central $2$-group, a product of one, two,
four or five copies of a simple group. The later sections construct
the designs that these two propositions ask for.

\subsection{Quotients and fillings}

Write $F_v(G)$ for a design of multiplicity one over $G$ on $v$ points,
or for the assertion that one exists. For an inverse-closed subset $X$
of $G$, a filling $F_v(X)$ uses just the elements of $X$ once on
each pair. Fix one direction on each unordered pair of distinct points.
In the opposite direction read the inverse. Three quotients on a cyclically
ordered triple come from point labels if and only if their product in
cyclic order is one. Indeed, given the quotients on the two edges out
of the first point, give it label one and the other points the inverses
of those two quotients. We call each occurrence of a labelled triple a row.

Call $(v,t)$ admissible for $G$ when it satisfies the three tests in
Theorem~\ref{main}. To see necessity, count rows through one point
and rows in total. The counts are $nt(v-1)/2$ and $ntv(v-1)/6$.
If $n$ is twice odd, the sign of the regular permutation action is a
nontrivial character, since an involution interchanges an odd number
of pairs. Exactly half the elements have negative sign. Each row has
an even number of negative quotients, so $t(n/2)\binom v2$ is even.
This gives the third test.

Say that $G$ satisfies the conjecture if every admissible $(v,t)$ with
$v\ge4$ and $t\ge1$ has a design. We use the following results.
\begin{itemize}
\item A complete mapping is a permutation $f$ of $G$ such that
$x\mapsto x^{-1}f(x)$ is a permutation. Equivalently there are three
bijective lists $a,b,c$ of $G$ with $ab=c$ entrywise, or $F_3(G)$
holds. By the Hall--Paige theorem \cite{hp,wilcox,evansadm,bray}
this happens exactly when a Sylow $2$-subgroup is trivial or noncyclic.
\item Supersolvable groups, solvable groups of order prime to three,
groups of odd order and groups of order $2^a3^b$ satisfy the conjecture
\cite[Theorem 10(2)]{nelson}. If $12\mid |G|$ and a Sylow $2$-subgroup
is noncyclic, it suffices to construct $F_v(G)$ for $v=4,5,6,8$
\cite[Theorem 13]{nelson}.
\item At order prime to three with noncyclic Sylow $2$-subgroups it
suffices to construct $F_v(G)$ for $v=3,4,6$
\cite[Lemma 26]{supersolvable}. For $v=4,6$ over a group of prime
order there is a multiplicity-one design allowing block sizes
$3,4,6$ \cite[Lemma 27]{supersolvable}. The quotients on a larger
block are formed from point labels just as on a triple.
\end{itemize}

\begin{lemma}[Normal composition {\cite[Theorem 10]{odd}}]\label{red:composition}
Let $N\lhd G$. Given a design over $G/N$ with possibly varying block
sizes, suppose that $F_k(N)$ holds for each block size $k$ used.
Then there is a design over $G$ of the same multiplicity using triples.
\end{lemma}
\begin{proof}
In one block lift the point labels to $p_i\in G$. For every row
of the filling over $N$ on this block, replace its labels $x_i$
by $p_ix_i$. On $ij$ this exhausts $p_iNp_j^{-1}$ once. These are
exactly the lifts of the given quotient. Repeat independently in
each block.
\end{proof}

\subsection{Two central lifts}

\begin{lemma}\label{red:four}
Let $s$ be a central involution of $G$. If $Q=G/\langle s\rangle$
has a complete mapping, then $F_4(G)$ holds.
\end{lemma}
\begin{proof}
Take a transversal $A$ of $\langle s\rangle$. By the complete mapping
choose bijective lists $y,z$ of $A$ with $zy^{-1}$ a transversal,
and bijective lists $u,w$ of $sA$ with $u^{-1}w$ a transversal.
For the first choice lift the second and third lists in $ab=c$.
For the second choose the first two factors as $u^{-1},w$ modulo
$\langle s\rangle$. Use the following quotients, completing each row
by the product rule.
\[
\begin{array}{c|cccc}
 &13&14&23&24\\ \hline
123&z&&y&\\
124&&z&&sy\\
134&u&w&&\\
234&&&u&sw
\end{array}
\]
The four columns exhaust $G$. On $12$ the two lists are $zy^{-1}$
and $szy^{-1}$, and on $34$ they are $u^{-1}w$ and $su^{-1}w$.
\end{proof}

\begin{lemma}[Parity on a graph of rows]\label{red:parity}
Give every vertex of a finite loopless multigraph a prescribed bit.
One can put opposite bits on the two ends of every edge, summing
modulo two at each vertex to the prescribed bit, if and only if in
each component the prescribed sum equals the number of edges modulo two.
\end{lemma}
\begin{proof}
Every edge contributes one. Conversely start with any opposite bits.
The vertices with wrong sum occur in even number in each component.
Pair them and flip both bits on every edge of a path joining each pair.
Only the two end sums change on each path.
\end{proof}

\begin{lemma}[Two pentagons]\label{red:six}
Let $s$ be a central involution of $G$. Suppose $Q=G/\langle s\rangle$
has even order, a complete mapping and a generating set of size at most
two. Then $F_6(G)$ holds.
\end{lemma}
\begin{proof}
On $\{\infty\}\cup\Z/5\Z$ use the ten faces
\[
 O_i=(\infty,i,i+1),\qquad I_i=(i+3,i,i+1).
\]
Each pair lies on two faces. The spokes join outer faces, the sides
join corresponding inner and outer faces, and the diagonals join
inner faces two steps apart. Choose generators $a,b$ of $Q$, allowing
redundancy. For a complete mapping $f$ put
\[
 f_1=f_2=f_3=f,\quad f_4(x)=f(x)a,\quad f_0(x)=f(x)b,\quad
 z_i(x)=x^{-1}f_i(x).
\]
Each $f_i$ and $z_i$ is bijective. At $I_i$ use one row per $x\in Q$
with outgoing quotients $x,f_i(x)$ in the displayed vertex order.
Use the same pair at $O_i$, interchanging the two entries only at $O_0$.
The side quotient there is $z_0(x)^{-1}$.

Join rows across each pair when their quotients agree in the fixed
direction. The graph is cubic. In any component let $S_i$ consist
of the indices at $I_i$ and put $T_i=f_i(S_i)$. All faces occur since
every adjacency of faces lifts to a matching and the face graph is
connected. For $i\ne0$ the indices at $O_i$ are $S_i$. The spokes
give $T_i=S_{i+1}$ for $i=1,2,3$. The diagonals give
$S_i^{-1}=T_{i+2}$ for all $i$. In particular
$S_1^{-1}=T_3=S_4$ and $S_4^{-1}=T_1=S_2$. Thus
$S_1=S_2=S$, say, and $f(S)=S$. Now $S_3=S_4=S=S^{-1}$,
$T_4=S_2^{-1}=S$, $T_0=S_3^{-1}=S$ and $S_0=T_2^{-1}=S$.
Consequently $Sa=Sb=S$. This forces $S=Q$ and the side matching at
zero brings in all of $O_0$. The graph is connected.

Choose a section $\sigma:Q\to G$ and define $\iota(q)$ by
$\sigma(q)^{-1}=s^{\iota(q)}\sigma(q^{-1})$. Lift the outgoing
quotients by $\sigma$, retaining the interchange, and determine the
side by the product rule. Record the bit of each incidence relative
to $\sigma$ in directions $\infty\to i$, $i\to i+1$, $i+3\to i$.
The spokes and first diagonals contribute zero. The second diagonals
are reversed and contribute five copies of $\sum_{q\in Q}\iota(q)$.
The copied sides cancel except at zero, where at equal index the
lifts are mutual inverses. Their total is a sixth copy of the same sum.
This computation uses only the total and does not require equal indices
to be matched on the exceptional side.

The incidence sum is therefore even, as is the edge count $15|Q|$.
Apply Lemma~\ref{red:parity} prescribing the original sum at each row.
Multiplying by $s$ at every changed incidence preserves the row product,
since each row changes in an even number of positions. Each quotient
now occurs in both lifts once per pair.
\end{proof}

\subsection{The joint reduction}

We use the odd order theorem of Feit and Thompson \cite{ft}.
We also use the following elementary observation. A finite group with
cyclic Sylow $2$-subgroup has a characteristic normal odd complement.
Indeed a generator of a nontrivial Sylow $2$-subgroup acts by an odd
permutation in the regular action. Pass to the kernel of the sign and
iterate. Each kernel is characteristic and the final odd subgroup
has index the full $2$-part.

\begin{proposition}\label{red:paired}
Let $\mathcal C$ be a class of finite groups closed under normal
subgroups and quotients. Suppose each nonabelian simple member has
$F_4$ and $F_6$. Then every member of even order has $F_4$ and every
member with noncyclic Sylow $2$-subgroups has $F_6$.
\end{proposition}
\begin{proof}
Choose a smallest failure of either conclusion. In the cyclic Sylow
case only four is required. Factor out the odd complement and lift
the cyclic result by Lemma~\ref{red:composition} and Hall--Paige.

Suppose a quotient has prime order with kernel $N$. If $N$ has
noncyclic Sylow $2$-subgroups, fill the prime-order variable blocks
by Hall--Paige and minimality. Otherwise the prime must be two and
$N$ is even. Its characteristic odd complement is normal in $G$.
The quotient by that complement is a $2$-group with the same Sylow
$2$-subgroup as $G$ up to isomorphism. Use the known result there
and lift. Thus $G$ is perfect.

Every nontrivial quotient is now perfect, even and has noncyclic
Sylow $2$-subgroups. A nontrivial proper normal subgroup with a
complete mapping would allow lifting from a smaller quotient.
Consequently every nontrivial proper normal subgroup has nontrivial
cyclic Sylow $2$-subgroups, and its characteristic odd complement
must be trivial by the same argument. It is cyclic of $2$-power order
and central, since its automorphism group is abelian.

The simple case is excluded by hypothesis. Hence $G/Z(G)$ is
nonabelian simple and $Z(G)$ contains an involution $s$. The quotient
$Q=G/\langle s\rangle$ has a complete mapping. A generating pair of
$G/Z(G)$ exists by \cite[Theorem 2.1]{burness}. Its lifts generate
a subgroup $D$ with $Q=DZ(Q)$, so $Q=Q'\le D$. Apply
Lemmas~\ref{red:four} and~\ref{red:six}.
\end{proof}

\begin{corollary}\label{red:prime}
Every group of order prime to three satisfies the conjecture.
\end{corollary}
\begin{proof}
The nonabelian simple groups here are Suzuki groups
\cite[Theorem 3.1]{tw}. Their four- and six-point fillings are
given in Lemma~\ref{r1:suzuki}, using only solvable groups of
order prime to three and the elementary constructions of
Section~\ref{kit:section}. Apply Proposition~\ref{red:paired} and
the prime-to-three propagation above if a Sylow $2$-subgroup is
noncyclic. Otherwise the group is solvable by the odd complement
observation and the odd order theorem.
\end{proof}

\subsection{Removing odd normal subgroups and odd prime quotients}

For the remainder of this section take a group $G$ of least order
failing the conjecture in a class closed under normal subgroups and
quotients. Assume it has the four- and six-point fillings whenever
required by Proposition~\ref{red:paired}. By Corollary~\ref{red:prime}
and the odd order result, $6\mid |G|$.

\begin{lemma}\label{red:oddprime}
If a Sylow $2$-subgroup of $G$ is noncyclic, $G$ has no quotient
of odd prime order.
\end{lemma}
\begin{proof}
Only $F_5$ and $F_8$ remain by Nelson's theorem. Let the quotient
be $C_p$ with kernel $N$. Its kernel contains a Sylow $2$-subgroup
of $G$. Thus $N$ can fill blocks of sizes three and four, and for
$p\ne3$ also five and eight by minimality since $3\mid |N|$.
It suffices to give a multiplicity-one design over $C_p$ using
those sizes. For $p\ge v$ take an injection of the points into $\F_p$
and all $p$ scalar multiples as labels on the full set.

This leaves $p=3$ at both sizes and $p=5,7$ at $v=8$. For $p=3$ and
$v=5$ use the five sets of four points, with labels
\[
 0001\ \text{on}\ 0123,\quad 0210\ \text{on}\ 0124,\quad
 0101\ \text{on}\ 0134,\quad 0222\ \text{on}\ 0234,\quad
 0102\ \text{on}\ 1234,
\]
in the order of the points. On each of the ten pairs the three
differences are $0,1,2$.

At $v=8$ use $\{\infty\}\cup\Z/7\Z$ and translate the finite points
in each row below by all seven residues, retaining the corresponding
labels. An entry $(i,a)$ gives point $i$ label $a$. At $p=5$ include
also one copy of the full set with every label zero.
\[
\begin{array}{c|lllll}
p&\multicolumn{5}{l}{\text{Rows to translate}}\\\hline
3&(\infty,1)&(0,0)&(4,1)&(5,2)\\
 &(3,0)&(5,0)&(6,0)\\
 &(0,0)&(2,2)&(6,1)\\\hline
5&(\infty,0)&(0,1)&(1,2)&(2,4)&(4,3)\\
 &(0,0)&(1,4)&(2,2)&(4,3)\\\hline
7&(\infty,0)&(0,0)&(1,1)&(2,3)&(3,2)\\
 &(\infty,0)&(0,4)&(2,6)&(4,5)\\
 &(0,0)&(1,0)&(3,4)\\
 &(0,0)&(1,5)&(3,5)\\
 &(0,0)&(1,4)&(4,0)\\
 &(0,0)&(1,3)&(3,1)
\end{array}
\]
For each of the four types $\infty\to i$ and $i\to i+j$ with
$j=1,2,3$, subtracting the second label from the first in the base
rows gives each nonzero residue once for $p=5$ and each residue once
for $p=3$ and $p=7$. The extra full set supplies zero for $p=5$.
Lemma~\ref{red:composition} finishes the proof.
\end{proof}

\begin{lemma}[Hyperplanes]\label{red:hyperplane}
Suppose $A\lhd H$ is elementary abelian of order $3^d$, $d\ge3$.
A design at multiplicity $3t$ over $H/A$ gives one at multiplicity
$t$ over $H$ on the same points.
\end{lemma}
\begin{proof}
For each directed pair in its fixed orientation and each quotient
element group the $3t$ occurrences into $t$ sets of three. In the
fiber $Ar$ of a fixed lift $r$, prescribe the three cosets of one
linear hyperplane of $A$, one per occurrence in the set. We choose
the direction separately for each such set.

In each row lift its point labels to $p_i$ and vary them as $p_ix_i$
with $x_i\in A$. The new quotient is
$p_i(x_i-x_j)p_i^{-1}p_ip_j^{-1}$, writing $A$ additively.
Relative to $r$ the change of coordinates is affine with invertible
linear part. Reversing direction in the cyclic sum just negates the
difference. Choose the directions successively, requiring distinct
transported directions within each row. A choice affects three rows,
each with at most two directions already fixed. At most six choices
are forbidden among $(3^d-1)/2\ge13$. A single set cannot meet
a row twice since the three physical pairs are different.

The three resulting affine hyperplanes in a row admit bijective lists
summing to zero. Choose origins summing to zero, possible since two
distinct directions span $A$. Divide out the common intersection of
the three directions. In dimension two the three distinct lines
have nonzero generators summing to zero after scaling. Take common
multiples. In dimension three the normals are independent. In the
resulting coordinates use, for $a,b\in\F_3$,
\[
 (0,a,b),\qquad(a+b,0,-b),\qquad(-a-b,-a,0).
\]
Each position exhausts its plane once. Lift by a common linear
section and add $(z,z,-2z)$ for all $z$ in the intersection. Replacing
the origins gives the desired lists. Each row now has $|A|/3$
replacements and the prescriptions exhaust each fiber $t$ times.
\end{proof}

\begin{lemma}\label{red:oddnormal}
The group $G$ has no nontrivial normal subgroup of odd order.
Consequently its Sylow $2$-subgroups are noncyclic, $12\mid |G|$
and one of $F_5(G),F_8(G)$ fails.
\end{lemma}
\begin{proof}
An odd normal subgroup leaving the quotient order divisible by three
preserves admissibility in the quotient and allows lifting. Thus a
minimal normal subgroup $A$ inside an odd normal subgroup is a full
Sylow $3$-subgroup, elementary abelian by the odd order theorem.
Put $|A|=3^d$. The parameters $(v,3t)$ are admissible for $G/A$
whenever $(v,t)$ are admissible for $G$. For $d\ge3$ apply
Lemma~\ref{red:hyperplane}.

For $d=1,2$ put $C=C_G(A)$. Its central Sylow subgroup $A$ splits
off. Indeed, choose representatives $r_i$ of the cosets of $A$ in
$C$ and write $gr_i=r_{\pi_g(i)}a_i(g)$. The product of the $a_i(g)$
is a homomorphism $C\to A$ inducing the invertible power $[C:A]$ on
$A$. Hence $C=A\times K$ and $K$, the set of elements of order prime
to three in $C$, is normal in $G$. The quotient $G/C$ embeds in
$\mathrm{GL}_d(3)$ and has order prime to three. It is a $2$-group
since the linear group has order $2$ or $48$.

If $K$ has cyclic Sylow $2$-subgroups, its characteristic odd
complement must be trivial by the first observation. Then $G$ has
order $2^a3^b$, already covered. Otherwise $G$ has noncyclic
Sylow $2$-subgroups, so only five and eight remain. If $G/K$ is
even its order is divisible by six, and both sizes are admissible
even at order twice odd. Lift from $G/K$ by Hall--Paige. If $G/K$
is odd then $G=C$ and the projection onto $A$ gives an odd prime
quotient, contrary to Lemma~\ref{red:oddprime}.

Finally a cyclic Sylow $2$-subgroup of $G$ would leave a nontrivial
odd complement. The last assertion follows by Nelson's theorem.
\end{proof}

\subsection{Bounding the number of simple factors}

\begin{lemma}\label{red:many}
Let $L\lhd H$ with $L/Z(L)\cong S^d$ for a nonabelian finite simple
group $S$ of order divisible by three and $d\ge7$. A design over
$H/L$ at multiplicity $3t$ gives one over $H$ at multiplicity $t$.
\end{lemma}
\begin{proof}
We first partition $S$ into three equal parts. Take bijective lists
$x,y,z$ with $xy=z$ in $S$ by Hall--Paige. Here a nonabelian simple
group has even order by the odd order theorem and noncyclic Sylow
$2$-subgroups by the odd complement observation. Choose a subgroup
$P$ of order three. Each row joins $yP$ to $zP$ in a bipartite
multigraph with two copies of $S/P$. Its degree is three at every
vertex. By Hall's marriage theorem applied successively it splits
into three perfect matchings. Partition the $x$ values by matching.

Fix one part $B$. The triples $(x,yp,(zp)^{-1})$ from its matching,
for $p\in P$, give three lists, one per $p$. Each list uses $B$
bijectively in the first position. Across the three lists the other
positions each exhaust $S$ once. We may prescribe any translate
$u\alpha(B)w$ for $u,w\in S$ and $\alpha\in\operatorname{Aut}(S)$,
by applying $\alpha$ and changes $g_{ij}\mapsto h_i g_{ij}h_j^{-1}$
at the vertices. Cyclic rotation or reversing the triangle and
inverting its quotients allows any position and either direction.

Group the occurrences over each fixed pair and quotient element
in threes as in Lemma~\ref{red:hyperplane}. In each set of three
restrict one common coordinate of $L/Z(L)$ to the three parts in
turn. After lifting row labels to $p_i$ and removing them as in
Lemma~\ref{red:composition}, each prescription still concerns one
coordinate. Indeed conjugation permutes the simple direct factors
and acts by isomorphisms on them, while changes of representatives
give translations. At most six choices of coordinate are forbidden
by earlier choices, so arrange for each triangle to restrict three
different coordinates.

Project $L$ onto these three factors. Use the three lists above in
each coordinate, restricting a different edge in each. Index the
lists by $\F_3$ and take list indices $(r,s,r+s)$ for all $r,s\in\F_3$.
For each choice take all independent combinations of rows in the
selected lists. On any given edge its two unrestricted entries
determine their two list indices, hence the third index as well.
The restricted entry then determines its row uniquely. Thus every
allowed triple of coordinate values occurs once on that edge.
The kernel of this projection surjects onto $S^{d-3}$, so has
noncyclic Sylow $2$-subgroups. Lift each product-one row by
Hall--Paige through that kernel and reinsert the $p_i$. The kernel
may depend on the row. Each prescription covers its entire preimage,
which suffices for the required multiplicity.
\end{proof}

\begin{proposition}[Structure of a least failure]\label{red:residual}
In the setting of Lemma~\ref{red:oddnormal}, put $D=O_{3'}(G)$,
the largest normal subgroup of order prime to three. Then $D$
is a cyclic $2$-group, possibly trivial. The group $G/D$ acts
faithfully by conjugation on its unique minimal normal subgroup
$E/D=S^d$, where $S$ is nonabelian simple, $3\mid |S|$ and
\[
 d\in\{1,2,4,5\}.
\]
Put $L=E'$ and $K=G/L$. Then $L$ is perfect, $E=LD$,
$Z(L)=L\cap D$, and $K$ has order prime to three and is even
or trivial. If $K=1$ then $d=1$.
\end{proposition}
\begin{proof}
If $D$ has noncyclic Sylow $2$-subgroups and $G/D$ is even, lift
at five and eight from the smaller quotient, whose order is divisible
by six. An odd nontrivial quotient is impossible by the odd order
theorem and Lemma~\ref{red:oddprime}. Thus $D$ has a cyclic Sylow
$2$-subgroup, and its characteristic odd complement is trivial by
Lemma~\ref{red:oddnormal}.

Take a minimal normal subgroup $E/D$ of $G/D$. Its order is divisible
by three by maximality of $D$. It cannot be elementary abelian.
Indeed in that case it centralizes $D$ since $\operatorname{Aut}(D)$
is a $2$-group, and $E$ is a direct product of $D$ with its Sylow
$3$-subgroup. The latter would be characteristic in $E$.
Thus $E/D=S^d$ as stated. This perfect group also centralizes $D$
since $\operatorname{Aut}(D)$ is abelian. Hence $E=LD$ and
$L=E'=L'$, with $Z(L)=L\cap D$ by the trivial center of $S^d$.

If $3\mid |G/E|$, either lift at five and eight through $E$, whose
Sylow $2$-subgroups are noncyclic, or exclude the odd quotient
as before. Hence $G/E$ and $K$ have order prime to three.
The centralizer of $E/D$ in $G/D$ injects into $G/E$ and must
be trivial by maximality of $D$. A second minimal normal subgroup
would centralize the first. Conjugation permutes the $d$ factors
transitively through $G/E$, so $3\nmid d$ and $d=1$ if $K=1$.
For $d\ge7$, $K$ is even. At both sizes the parameters of multiplicity
three are admissible for $K$. Apply Corollary~\ref{red:prime} and
Lemma~\ref{red:many} to exclude this case.
\end{proof}

\begin{corollary}\label{red:soluble}
Every group whose nonabelian composition factors are Suzuki groups
satisfies the conjecture. In particular every solvable group does.
\end{corollary}
\begin{proof}
The joint reduction applies by Lemma~\ref{r1:suzuki}. A least failure
would have a nonabelian composition factor of order divisible by
three by Proposition~\ref{red:residual}. No Suzuki group has such order.
\end{proof}

\section{Filling sets of quotients}\label{kit:section}

The constructions in the later sections follow one plan. Divide the
group into a subgroup that is already understood and a family of double
cosets. Decide which three double cosets to place on each triangle, so
that they contain elements whose product in cyclic order is one. Then
list all their elements in triples with the same property. This section
gives the lemmas for the last step, for choosing the double cosets by a
design over a smaller group, and for carrying the choice through a group
that permutes several simple factors.

A \emph{cell} will mean one part of a specified partition of the
quotients on a pair. Most cells will be double cosets. Fixing the
direction of the pair matters. Reading a cell backwards replaces
the entire set by its inverse. We call three particular representatives
on a triangle a \emph{seed} if their product in cyclic order is one.
To fill three prescribed sets on a triangle is to produce a list of
seeds exhausting each set once in its position.

\subsection{Matching and changes at vertices}

Changes $g_{ij}\mapsto p_i g_{ij}p_j^{-1}$ preserve the product
condition. We shall use this both to change coordinates and to
obtain many rows from a single seed. When a cell has unique coordinates
$u_i g_{ij}u_j^{-1}$ for $u_i,u_j$ in two sets of the same size,
one can vary the three vertex choices by a Latin square. Number the
choices at each vertex modulo their common size and take the indices
$(a,b,a+b)$ for all $a,b$. Every ordered pair of choices occurs once.

\begin{lemma}[Local matching]\label{kit:matching}
Let $H_1,H_2,H_3$ be subgroups of equal finite order in one group.
Suppose
\[
 X=H_1xH_2,\quad Y=H_2yH_3,\quad Z=H_1xyH_3
\]
have equal cardinality. If $H_3$ has a complete mapping then
$X,Y,Z^{-1}$ can be filled.
\end{lemma}
\begin{proof}
We give the local version of the argument of Wilcox
\cite[Proposition 14 and Corollary 15]{wilcox}. Two partitions of a
finite set into parts of the same fixed size have a simultaneous
transversal. The bipartite multigraph with one edge for each element
is regular, so Hall's marriage theorem applies.

Choose $h_i$ simultaneously representing the left cosets in $H_1$ of
$H_1\cap xH_2x^{-1}$ and $H_1\cap xyH_3(xy)^{-1}$. Both indices
are $|X|/|H_1|$. Choose $y_i$ simultaneously representing the two
partitions of $Y$ into sets $H_2y_i$ and $y_iH_3$. Write
$y_i=p_iyq_i$ with $p_i\in H_2,q_i\in H_3$ and put
\[
 x_i=h_ixp_i^{-1},\qquad z_i=x_iy_i=h_ixyq_i.
\]
Then $x_iH_2$ partition $X$ and $z_iH_3$ partition $Z$.
Take bijective lists $a_j,b_j,c_j$ of $H_3$ with $a_jb_j=c_j$.
Write $y_i a_j=d_{ij}y_{\pi_j(i)}$ with $d_{ij}\in H_2$.
For fixed $j$, right multiplication permutes $H_2\backslash Y$,
so $\pi_j$ is a permutation. For fixed $i$, equality of two
$d_{ij}$ puts the two representatives on the right in the same
left coset modulo $H_3$. They are equal, forcing equality of the
indices $j$. Thus $d_{ij}$ runs through $H_2$. The identities
\[
 (x_i d_{ij})(y_{\pi_j(i)} b_j)=z_i c_j
\]
now give the required lists.
\end{proof}

\begin{lemma}[Passing to full preimages]\label{kit:preimage}
For a surjection of finite groups, take the full preimages of three
cells as in Lemma~\ref{kit:matching}. They have a filling if the
full preimage of $H_3$ has a complete mapping. In particular this
works when $H_3$ has noncyclic Sylow $2$-subgroups.
\end{lemma}
\begin{proof}
Lift $x,y$ arbitrarily and use their product for the third representative.
The double cosets of the full preimages are precisely the full preimages
of the double cosets. All sizes acquire the same factor. A Sylow
$2$-subgroup maps onto one in the image, so Hall--Paige gives the
last assertion.
\end{proof}

\subsection{Four-element cells}

Let $c$ be an involution, $V=\langle c\rangle$, and let $\Omega$
be an inverse-closed collection of double cosets $VgV$ of size four.
Use one reference $g$ per cell, taking inverse references on distinct
inverse cells. Give $c^a g c^b$ bit $a+b$ modulo two. In a self-inverse
cell $g^{-1}=c^i g c^j$ implies $i=j$ by inverting again and using
uniqueness of coordinates. Thus inversion preserves bits.

When each pair and cell occurs twice, join its rows by an edge.
Suppose in each component the sum of the seed bits equals the edge
count modulo two. Apply Lemma~\ref{red:parity} with the seed sum at
each row. The desired changes in the three bits of a row have even
sum, so are of the form $a_i+a_j$ at the three pairs. There are
two complementary solutions for the three vertex bits. Applying
both vertex changes by powers of $c$ gives precisely the two elements
of the assigned bit on each pair. The adjoining row supplies the
other two.

\begin{lemma}\label{kit:free}
Suppose there is one list of seeds exhausting $\Omega$ once per
position at the level of cells. Then the union of its cells has
a four-point filling. It also has a six-point filling if there are
$a,b$ centralizing $c$, acting on the cells by right multiplication,
such that every orbit of the group they induce has even size.
\end{lemma}
\begin{proof}
At four use faces $123,124,134,234$. Copy the first list to the
second face, keeping the two ends of $12$ fixed, and the third to
the fourth keeping $34$ fixed. Every component contains the same
number $r$ of rows on each face since all face adjacencies are
matchings. It has $6r$ edges. The sums cancel on the copied rows.

At six use the faces in Lemma~\ref{red:six}. Write the list in
outgoing form $A_x,B_x$ with side $A_x^{-1}B_x$, where $x$ is the
cell of $A_x$. Replace $B_x$ by $B_xa$ on face $I_4$ and $B_xb$
on $I_0$. The second outgoing and side cells are both permuted.
Copy the rows to $O_i$ with the interchange on $O_0$ as before.
The component argument of Lemma~\ref{red:six} through
$Sa=Sb=S$ applies to cells, with $f(x)$ the cell of $B_x$ and
inversion the involution of the cell set. Thus each component has
$r=|S|$ even rows over each face and $15r$ edges. The copied row
sums cancel in that component, also at zero since inversion preserves
bits and the indices on $O_0$ are exactly those on $I_0$. For the
last assertion, the side cells on $I_0$ in the component are the
inverses of the side cells of the rows on $O_0$ before the interchange.
Equivalently, the indices on $O_0$ are determined by its spoke to
$O_4$, which gives $f_0^{-1}(T_4)=S$ in the notation of the
two-pentagon proof. The bit construction above completes both fillings.
\end{proof}

\subsection{Templates and restrictions to thirds}

A template is a design whose rows specify sets of quotients to be
filled. We specify the multiplicity whenever it exceeds one.
At five points all ten triples use each pair three times. At eight
take four-sets $X,Y$ with points $X_i,Y_i$, $1\le i\le4$.
In addition to the two four-sets use $Y_iX_jX_k$ for distinct
$i,j,k$ with $j<k$, and $X_jY_jY_i$ for $i\ne j$. Each internal
pair occurs twice in triples and once in a four-set. A cross pair
occurs $2+1$ times for different indices and $0+3$ times for equal
indices. Thus one can assign three equal classes of cells once
each per pair, using a common class on the four-sets, provided those
four-set prescriptions have fillings and all assigned triples can
be filled. Another multiplicity-three template at eight consists
of the fourteen affine planes of $\F_2^3$. Each pair lies on three
planes. In each application a four-set is filled on its own points.

\begin{lemma}[Three occurrences]\label{kit:trit}
Suppose each prescribed pair and cell has three occurrences. In a
triangle with a seed let the shifts at its three vertices have
coordinates in ternary vector spaces of the same dimension $a\ge2$.
On each edge suppose the two endpoint coordinates are well defined
on the cell and range independently and bijectively over the
coordinate pairs after identifying each fiber to a point. At each
end the coordinate as a function of the shift there must be invertible
affine, with the two ends exchanged on reversal. Suppose for any
three shifts the remaining fibers have a filling. Then each cell can
be divided into thirds and one third filled at each occurrence.
\end{lemma}
\begin{proof}
At each end of each pair and cell choose a nonzero linear form in
the physical coordinates. Require the two forms pulled back to any
one vertex of a row to have independent linear parts. Choose forms
successively. Each has only three occurrences and at most one
previously chosen neighbor per occurrence. Each constraint forbids
one projective direction among $(3^a-1)/2\ge4$. The same argument
allows a common form for a family of cells whenever the family has
at most three distinct constraints after transport.

Prescribe the sum of the two readings on an edge to be $0,1,2$
in turn at its three occurrences. In a row the two readings at each
vertex serve as its first two affine coordinates. On each edge vary
one reading freely and solve for the other. Take all three free
readings independently. On a fixed edge its four endpoint readings
recover all three free choices, since the other two edges each meet
it. Complete the remaining $a-2$ coordinates at each vertex by
a Latin square. Every allowed pair of shifts is therefore seen once.
Fill the remaining fibers.
\end{proof}

For example, if the shifts lie in $V$ and the coordinates in
$V/N$ for $N\lhd V$, the two endpoint coordinates on $VgV$ are
well defined if $V\cap gVg^{-1}$ and $V\cap g^{-1}Vg$ lie in $N$.
Each fiber is then an $N$ double coset. Its size is
$|N|^2/|V\cap gVg^{-1}|$, since the stabilizer of the two-sided
action is already in $N\times N$. Equal sizes and a complete mapping
of $N$ suffice by Lemma~\ref{kit:matching}.

\subsection{Components and their transports}

In applications of Proposition~\ref{red:residual} put $Z=Z(L)$,
$\overline G=G/Z$ and $A=L/Z=S^d$. The following facts fix how
we use these groups.

\begin{lemma}\label{kit:components}
The preimages in $L$ of the individual simple factors have commuting
perfect derived groups generating $L$. The map
\[
 \overline G\longrightarrow K\times\operatorname{Aut}(A)
\]
given by projection and conjugation is injective. For a fixed image
in $K$, the automorphism can be changed by arbitrary independent
inner automorphisms of the components.
\end{lemma}
\begin{proof}
If $B$ is one preimage, $B=B'Z$ since the factor is perfect.
Thus $B'$ is perfect. Commutators between distinct preimages lie in
$Z$ and are multiplicative in each variable, so vanish on the
derived groups. Their product covers $A$ and hence equals $L$ by
perfectness. The kernel of the two maps from $G$ lies in $L$ and
maps to the center of $A$, which is trivial. Conversely $Z$ is in
the kernel. Multiplication by elements of $A$ gives all the indicated
changes.
\end{proof}

In particular a perfect lift of one factor has central kernel a
quotient of its Schur multiplier. Each use of a bound on that kernel
will specify the factor. To choose identifications of the components
in a transitive orbit, transport one fixed identification along
one chosen group element to each component. In these identifications
every transport between components is represented by a stabilizer
action on the first. Indeed compose it on the right with the chosen
outward transport and on the left with the inverse transport at the
destination. Thus a restriction on stabilizers can be imposed
simultaneously on all transports. This argument does not choose a
subgroup lifting $K$.

When we restrict the permitted actions on chief factors, the
restriction refers to the image of the stabilizer of an individual
simple component, up to a change of identification. We use restrictions
invariant under such changes and inherited by subgroups. Chief
series give the same factors with their actions up to isomorphism
by Jordan--Hölder with operators. A quotient can be treated using
a series through the kernel. For a normal subgroup intersect a chief
series with it. In a nonabelian chief factor the image is trivial or
the entire factor by invariance under $G$. On refinement the latter
splits into subproducts over orbits of components, since normal
subgroups of a direct product of nonabelian simple groups are
subproducts. The stabilizer actions restrict. This verifies the
closure conditions for the reductions.

\begin{lemma}[Orbit assembly]\label{kit:orbit}
Let a group $D$ map onto $K$ acting on a finite set of types.
A quotient $g$ on $ij$ acts from $j$ to $i$. It can carry a formal
type at each end, say $J$ at $j$ and $I$ at $i$, with
$I=\bar g J$, where $\bar g$ denotes its image in $K$.
Assume reversal interchanges the types and inverts the quotient.
Allow several formal copies of a quotient, each with specified
types. Work on one orbit of size $m$ with base type $T$ and choose
$p_I\in D$ taking $T$ to $I$. Suppose the formal copies in each
sector have a disjoint description
\[
 g=p_I t_a y t_b^{-1}p_J^{-1},\qquad
 1\le a,b\le l,\quad y\in Y,\qquad \bar y\in K_T ,
\]
where $t_a$ map to the identity and reversal on the base set $Y$
is inversion. The description is required to be bijective including
the endpoint indices. Suppose a template on $R\times C_m\times C_l$
is given, where $R$ indexes the sets to be filled in $Y$.
Then for each physical pair and each fixed $R$ quotient, every
ordered pair of orbit indices and every ordered pair of secondary
indices occur together exactly the template multiplicity many times.
A cyclic factor may be omitted if one uses independent Latin squares
for those indices on every row instead.
\end{lemma}
\begin{proof}
Number the indices by the corresponding cyclic group. On every
template row take all common translates of its cyclic point labels
in each group independently. A prescribed ordered pair determines
the cyclic difference, and when that difference occurs precisely one
common translate gives the prescribed pair. The same count follows
for a Latin square from the bijection of each two projections.
At a vertex use the same $p_I t_a$ on both incident edges. These
factors cancel around the triangle. Thus any fillings in the base
coordinates give fillings of the prescribed sectors upon restoring
the vertex factors.
\end{proof}

In the geometric applications the type records a tuple of relative
positions at the target. Lifts preserving the standard objects
carry positions by the action of $K$. A quotient of target type $I$
has source type $\bar g^{-1}I$, so removing $p_I,p_J$ reduces to the
base sector. When a type also includes a choice of orientation of a
diagram, use both formal copies before any division into parts.
Carry the source orientation by the actual diagram action. To obtain
a filling of the original set we must partition each physical cell
among its copies in a single fixed direction on that pair. In
particular, if there are two copies and a bit is used, the bit must
be the same function on the underlying set for both copies. Retain
the two complementary parts. With several such coordinates apply
this rule independently. A division into parts must still admit a
simultaneous filling on every row. Lemmas~\ref{kit:trit}
and~\ref{kit:affine} give two ways to meet this last requirement.

\begin{lemma}[Twisted transport]\label{kit:twist}
In a finite group let $R$ normalize $V$ and let $s$ normalize $R$.
Suppose the three cells
\[
 VsV,\quad VsV,\quad Vs^{-1}V
\]
have a seed. On a pair in increasing order replace the quotient
$a\in R$ by the cell $VasV$. In the opposite direction use the
inverse cell. Every triangle of a template over $R$ then has a seed
in its three prescribed cells. These cells have equal sizes.
\end{lemma}
\begin{proof}
Read the vertices in increasing order and return to the first. For
the successive original quotients $a,b,c$ we have $abc=1$. The
product of the three new indices is
\[
 (as)(bs)(s^{-1}c)=asa^{-1}.
\]
Write $d_1=s,d_2=s,d_3=s^{-1}$ and $e_1=as,e_2=bs,e_3=s^{-1}c$.
Starting with $r_1=a$, solve $r_{i+1}=e_i^{-1}r_id_i$.
Normalization of $R$ by $s$ puts each $r_i$ in $R$, and the product
identity gives $r_4=r_1$. Changing the seed by these vertex factors
therefore gives the required cells, since $R$ normalizes $V$.
Each cell is a translate of $VsV$ or its inverse.
\end{proof}

We record how we check the cell indexing used with this lemma.
Suppose in the normal subgroup $A$ one has a disjoint decomposition
on a stratum
\[
 \coprod_{a,b,\,h\in H_0} t_a V h s V t_b^{-1},
\]
with independent left and right choices of transversals of a
subgroup $H_1$ in $H$. Suppose $R$ maps onto $K_T$ with kernel
$H_0$, preserves $H,H_1,V$ by conjugation, and $s\in A$ normalizes
$R$. If the base sector above each $k\in K_T$ is this stratum
times a lift $r\in R$ on the right, choose the right transversal
before multiplication to be $r t_b r^{-1}$. Move $r$ through $V$
and across $s$. Then $h s r s^{-1}$ ranges over the complete fiber
of $k$ in $R$. This gives exactly the disjoint indexing by
$t_a V r' s V t_b^{-1}$, $r'\in R$. No multiplicative choice of
representatives is needed.

\begin{lemma}[Odd shifts through a cyclic center]\label{kit:odd}
In the preceding decomposition in $\overline G$, let $V\le A$
have odd order and take $s\in A$. Lift $R$ to its full preimage
in $G$, $V$ to the unique odd complement in its preimage in $L$,
and $s,t_a$ to elements of $L$. The lifted decomposition enumerates
the full preimage of the sector without repetition of cells.
If the three cells of Lemma~\ref{kit:twist} have a seed downstairs,
one can choose the lift of $s$ so they have a seed upstairs.
\end{lemma}
\begin{proof}
The preimage of $V$ is a central extension by the $2$-group $Z$.
It splits by Schur--Zassenhaus, and in the direct product the odd
elements form the unique odd complement. Equivalently the product
over coset representatives used in Lemma~\ref{red:oddnormal},
now for the central subgroup $Z$, gives a retraction after inverting
the odd power $|V|$. Write $\widehat V$ for this complement.
Conjugation by the preimage of $R$ preserves it. The intersection
of $\widehat V$ and a conjugate projects isomorphically onto the
intersection downstairs, since every element there has a unique
odd lift in $L$. Thus each cell lifts with unchanged size. All
lifts of its $R$ index together exhaust its preimage, as the kernel
can be inserted into that index. Counting gives disjointness.
Any lift of $s$ still normalizes the full preimage of $R$.

Lift a seed in the indicated three cells using one choice $\hat s$.
Its product is some $z\in Z$. All three representatives lie in $L$,
where $Z$ is central. Replacing $\hat s$ by $z^{-1}\hat s$ changes
the product by $z^{-1}$, since the first two factors acquire $z^{-1}$
and the third acquires $z$. This proves the claim even when $Z$
is not central in $G$.
\end{proof}

\subsection{Binary restrictions}

\begin{lemma}\label{kit:affine}
Let three vertex shift spaces over $\F_2$ have common dimension
$n\ge6$. Suppose shifts of a seed preserve the triangle product
and on each edge parametrize its cell bijectively modulo the graph
of an isomorphism of two $d$-dimensional subspaces of the incident
spaces, with the same $d$ on all three edges. Prescribe one half
of each cell by an affine linear equation on that quotient.
If at each vertex the restrictions of its two incident forms are
linearly independent, the three halves have a filling.
\end{lemma}
\begin{proof}
The three equations are independent. Their common affine solution
space maps onto each prescribed half since the remaining vertex
allows two independent adjustments. In its direction space $W$ the
three kernels $A,B,C$ have dimension
$3n-3-(2n-d-1)=n+d-2$. Any two meet in dimension at most $d$,
since the shared vertex in a $d$-space determines both others.
We construct a common complement.

First suppose, after renaming, that $x\in A\cap B$ lies outside $C$.
While the common codimension is at least two, divide out by a line
outside the union of $A,B,C+\langle x\rangle$, using current images.
Such a line exists. The last space occupies at most half the ambient
space and the first two together strictly less than half, since
they intersect and each occupies at most a quarter. The condition
on $x$ persists. At codimension one take $y$ outside $A\cup B$.
Both $y,y+x$ avoid $A$ and $B$ and one avoids $C$. The inverse
image of this last line gives a common complement.

Otherwise the pairwise intersections all equal the common intersection.
Divide it out. The resulting spaces are pairwise disjoint except
at zero and have equal dimension $l\ge n-2$. In $A+B$ the intersection
with $C$ is the graph of a partial isomorphism $A\to B$. Extend
it to an isomorphism and precompose with multiplication by a scalar
other than zero and one in a field structure of order $2^l$ on $A$.
Its graph misses all three spaces except at zero. In the quotient
by this graph the images of $A$ and $B$ coincide and have the same
dimension as the image of $C$. Two equal-dimensional subspaces have
a common complement, obtained by matching bases modulo their
intersection, taking the diagonal and adding a supplement to their
sum. Pull this complement back through the graph quotient and lift
by a linear section through the first quotient. This gives the
required common complement in $W$. Its translate through any affine
solution maps bijectively onto all three halves.
\end{proof}

For free binary endpoint coordinates of dimension at least two with
two occurrences, one can instead use the proof of Lemma~\ref{kit:trit}
over $\F_2$. There are at most two forbidden directions among at
least three, and the two prescribed sums are now zero and one.
This variant does not require the dimension bound of
Lemma~\ref{kit:affine}.

\subsection{Matching endpoint frames in three roles}\label{kit:roles}

Distinguish one point of a triple as its apex. On a pair $i<j$
the three roles are base, spoke from $i$ and spoke from $j$, according
as the apex is the third point, $i$, or $j$. We use the following
schedule when a later construction treats the two spokes and the
base differently.

\begin{lemma}\label{kit:schedule}
Let $v=5$ or $8$, $1\le j\le5$, and $f$ be odd and prime to three.
Let $\phi:R\to H$ be a surjection with kernel $Y$, where
$H\le C_{2f}\wr\operatorname{Sym}(j)$ has order prime to three.
There is a list of triples with apex, point labels $r_i\in R$ and
frames $h_i\in H$ satisfying
\[
 h_i h_k^{-1}=\phi(r_i r_k^{-1}).
\]
For each pair in increasing order and each prescribed quotient in
$R$, every role occurs $2^e$ times with the same multiset of ordered
endpoint frames in all three roles. One may take $0\le e\le1$ for
$j=1$. For $j\ge2$ one may take $0\le e\le j$ if $Y$ has a complete
mapping and $0\le e\le j+1$ otherwise.
\end{lemma}
\begin{proof}
Number points from zero. For each apex $z$ take the consecutive
pairs, including the closing pair, in a cyclic order of the remaining
points. At five add $z$ modulo five to $(1,2,4,3)$. At eight, for
$z\ne7$, add $z$ modulo seven to $(1,3,7,6,2,4,5)$, keeping $7$
fixed. At $z=7$ use $(0,1,2,3,4,5,6)$. Each role occurs twice.

We give three ways of placing further labels on these supports.
First, for any abelian group $O$ of order prime to six, one can use
$|O|$ rows per support giving all differences once, with the two
endpoint labels determined solely by the pair and its difference.
Work on cyclic prime-power factors. At $p\ge v$ take all scalar
multiples of the point numbers modulo the prime power. For $v=8$
and $p=5,7$ fix point $7$ at zero and a unit $u$ of order $p-1$
primitive modulo $p$ in the residue ring. For finite points require
the label at $k$ to be the label at $i$ times $u^{w(k-i)}$, with
argument modulo seven and entries in order from zero given by
\[
\begin{array}{c|rrrrrrr}
 p=5&0&1&1&2&2&3&3\\
 p=7&0&3&1&4&2&5&3
\end{array}
\]
The entries for opposite nonzero arguments sum to zero modulo $p-1$,
and the three exponents around every finite triangle used sum to
zero modulo $p-1$. Thus vary one finite label freely. Each multiplier
on a pair differs from one by a unit, as required.

Second, for any even $m$ we may supply all ordered pairs of indices
from an $m$-set once per role. For $m=2$ read these strings in order
of apex, then position in its cyclic order, starting at the first
displayed entry.
\begin{center}
\texttt{10100100001001000000}\\
\texttt{11101100110110010101000010100001010000101000000100000000}
\end{center}
Write $s_i$ for the bit at position $i$ in the current list.
For consecutive positions $i,k$ give the apex bit $b$ and the
leaves $b+s_i,b+s_k+1$ as $b$ runs over both bits. Spokes have
complementary offsets. The finite checks on the $20$ and $56$
supports are as follows. For each unordered base pair collect the
two values $s_i+s_k+1$ modulo two, which give $\{0,1\}$.
For each eight-point row $(z,x,y)$ avoiding $7$, check
$w(x-z)+w(y-x)+w(z-y)=0$ modulo $p-1$ for both tables.
These checks verify also the base counts and the multiplier rule.
Inflate the bits to $m$ indices by independent Latin squares of
order $m/2$. For $m=1$ retain the doubled supports.

Third, a difference matrix with $v$ columns and index $\lambda$
over a group supplies an additional factor $\lambda$ in multiplicity.
Here the matrix means a list of $v$-tuples giving each group element
$\lambda$ times as a quotient in every two columns. For each tuple
copy the entire schedule, using its entries at the corresponding
points. For any fixed pair and quotient the same tuple indices
work in all roles.

These operations compose down a series of quotients. With fixed
sections, put the lifts of the outer point labels on the left of
the next labels. For a specified edge quotient, fixing the outer
endpoint labels determines the next residual quotient by removing
the two lifts. Uniform indices for a quotient group of order $m$
give exactly $m$ endpoint pairs per difference, once each in every
role for even $m$, or the unique pair twice when $m=1$. Each odd
abelian step contributes a uniquely determined pair on every support,
and each matrix step contributes its same list of pairs. Hence at
every stage the distribution of endpoint lifts is identical among
roles. Take for frames the resulting point labels in $H$. At the
bottom lift through $Y$ by a complete mapping. If its Sylow
$2$-subgroup is nontrivial cyclic, use a complete mapping of
$Y\times C_2$ and project, doubling multiplicities.

Suppose $j\ge2$. Let $P$ be the permutation image of $H$. It is a
$2$-group unless $j=5$ and $5\mid |P|$. In that case its Sylow
$5$-subgroup is unique since the number divides eight and is one
modulo five. Call it $P_0$, and put $P_0=1$ otherwise. Then
$m=|P/P_0|$ is a power of two at most $2^{j-1}$ by the $2$-part
of $j!$. Use uniform indices on $P/P_0$ and the odd construction
on $P_0$. The kernel $A$ of $H\to P$ is abelian with elementary
$2$-part of rank $a\le j$. Its odd part is covered by the first
construction. For $a\ge3$ distinct field multiples over $\F_{2^a}$
give a difference matrix of index one. At $a=2$ project from
dimension three, giving index two. For $a=0$ omit the matrix.
The multiplicity before lifting through $Y$ is at most
$2\max(2,m)\le2^j$ in these cases.

For $a=1$ change the first step. Modulo the odd part of $A$, the
kernel over $P$ is central of order two. The preimage of $P_0$
there is cyclic with characteristic odd subgroup projecting
isomorphically onto $P_0$. Dividing out this odd subgroup gives
a quotient of $H$ of order $2m$. Use uniform indices on it, then
the odd constructions on $P_0$ and the odd part of $A$ in turn.
This costs $2m\le2^j$ before lifting through $Y$.

Finally let $j=1$. Remove the odd field quotient by the first
construction. At most one frame bit remains. If $Y$ has a complete
mapping, use the original supports or the uniform bit construction
and lift. Otherwise $Y$ has a characteristic odd complement to its
cyclic Sylow $2$-subgroup. Write the cyclic quotient additively
modulo its even order $n$. Without a frame bit put $t,-t+\epsilon$
on the two outward spokes for $t\in\Z/n\Z$, assigning
$\epsilon=0,1$ to the two uses of each base. The base difference
is $\pm(2t-\epsilon)$, so each use covers one parity twice.

With a frame bit choose fixed lifts of the bits and prescribe these
same cyclic quotients between the lifts. Let the apex bit $b$ vary
freely. Properly color the cyclic list at each apex by the three
nonzero linear forms in two binary variables. For a spoke of outward
residual quotient $s$, with representative $0\le s<n$, use the
color of its leaf evaluated at
\[
 (b,\lfloor s/(n/2)\rfloor)
\]
as the leaf bit, flipping the result on the second spoke of each
row. For fixed $b,s$ the two uses of a spoke give both leaf bits.
For a fixed residual base quotient, parity selects one use of the
base. Its two possible $t$ values differ by $n/2$, so the high bits
of both spokes toggle together. As $b$ and this toggle vary the two
different forms give all four base bit pairs. Thus every prescribed
ordered bit pair and residual quotient occurs once in every role.
Lift through the odd complement to finish. Each original quotient
has two possible endpoint bit pairs and occurs twice per role.
\end{proof}

\section{Rank one}\label{r1:section}

We now add the simple groups with a doubly transitive action in which
the stabilizer of two points is a torus: the Suzuki groups, the groups
$\mathrm{PSL}_2(q)$ and $\mathrm{PSU}_3(q)$, and the small Ree groups.
In each of them a point stabilizer $B$ is solvable, so designs over it
are known. The elements outside $B$ form double cosets of a Sylow
subgroup $U$ of $B$, indexed by the torus. The question is therefore
which three torus elements may share a triangle. If the order of the
torus is divisible by three, a design over the torus usually answers it
on five and eight points. The other cases need a second torus or a schedule that
treats the three sides of a triangle differently, and they take most of
the section. For each family we treat the simple groups first and then
the extensions of Proposition~\ref{red:residual}.

\subsection{Suzuki groups}

\begin{lemma}\label{r1:szdata}
For $q=2^{2a+1}$, $a\ge1$, the Suzuki group $\mathrm{Sz}(q)$
acts doubly transitively on $q^2+1$ points. A point stabilizer
is $B=U\rtimes T$, where $|U|=q^2$, $|Z(U)|=q$ and $T$ is the
cyclic stabilizer of two points of order $q-1$.
\end{lemma}
\begin{proof}
These are the action and stabilizer statements of
\cite[Theorem 2.1(1), (3)--(6)]{baarnhielm}.
\end{proof}

\begin{lemma}\label{r1:suzuki}
The simple Suzuki groups have four- and six-point fillings.
\end{lemma}
\begin{proof}
The group $B$ is solvable of order prime to three, since
$q\equiv-1\pmod3$. Its Sylow $2$-subgroup $U$ is noncyclic since
its center is proper. Thus both fillings in $B$ follow from
\cite[Theorem 10(2)(ii)]{nelson}. The subgroup $U$ acts regularly
away from its fixed point since the two-point stabilizer has odd
order. The unordered pair stabilizer has order $2|T|$, so an
involution $w$ in it exchanges the points and normalizes $T$.
The complement of $B$ is $BwB$ and has the decomposition
\[
 \coprod_{a\in T} D_a,\qquad D_a=UawU.
\]
Indeed normalization gives coverage, and the number of expressions
$|U|^2|T|$ equals the size of the complement, giving uniqueness.

Choose $1\ne u\in U$. Then $wuw$ moves the fixed point and belongs
to some $D_d$. The product
\[
 (aw)(uaw)=a(wuw)(waw)\in Uada wU=D_{a^2d}
\]
gives a list of seeds on the cells after inverting the product.
Both factors and the product use every cell once since $T$ is
cyclic of odd order. Take a central involution of $U$ and let $V$
be the subgroup it generates. Refine each seed by a Latin square
on the shifts $U/V$ at the vertices. Freeness of the two $U$
coordinates identifies each resulting $V$ double coset uniquely
by its pair of shift cosets. The right action of $U/V$ on these
four-element cells is free, so an involution of $U/V$ has even
orbits. Lemma~\ref{kit:free} finishes the construction.
\end{proof}

\subsection{The exterior cells of the projective line}

\begin{lemma}\label{r1:linear}
In $\mathrm{SL}_2(q)$ let $U$ be the upper unitriangular group and
$T$ the diagonal torus. The normalizer of $U$ is $B=UT$. The
$U$ double cosets are $Ua$ and $UanU$, $a\in T$, where
$n=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
Every exterior cell $UanU$ has two free $U$ coordinates and any
three exterior cells admit a filling. The same holds in
$\mathrm{PSL}_2(q)$ on replacing the torus by its scalar quotient.
\end{lemma}
\begin{proof}
The unique fixed point of $U$ gives its normalizer. In the complement
of $B$ the lower left entry $c\ne0$ specifies the cell. Left and
right shifts vary the diagonal entries freely and the determinant
fixes the remaining entry. With lower left entries $c,d$ on the
first two matrices the product has lower left entry $cx+dy$, where
$x$ is the second top left entry and $y$ the first bottom right
entry. Prescribe this to be the negative of the desired third entry
and use a Latin square of vertex shifts. Modulo scalars the lower
left entry is read up to sign and the two coordinates remain free.
\end{proof}

\begin{lemma}\label{r1:linearstructure}
For $S=\mathrm{PSL}_2(q)$, $q=p^m\ge4$, the automorphisms are
generated by $\mathrm{PGL}_2(q)$ and field automorphisms.
At even $q$ the latter give a complement to the inner group.
The $2$-part of the Schur multiplier is trivial for even $q>4$,
and has order two for $q=4$ or $q$ odd. At odd $q$ the double
cover is $\mathrm{SL}_2(q)$.
\end{lemma}
\begin{proof}
For the automorphisms see \cite[pp. 1--2]{white}.
For the multipliers see \cite[Theorem 5.1.4 and Table 5.1.D]{kl}, including
$q=4,9$, with full multipliers of orders two and six respectively.
At odd $q$, $\mathrm{SL}_2(q)$ is perfect, since the elementary
unipotent matrices are commutators with diagonal matrices having
two distinct entries and generate the group. Its central kernel of
order two thus realizes the stated $2$-part.
\end{proof}

\subsection{The projective line in characteristic two}

\begin{proposition}\label{r1:binary}
The conjecture holds for all groups with nonabelian composition
factors among the simple Suzuki groups and the groups
$\mathrm{PSL}_2(2^m)$, $m\ge2$.
\end{proposition}
\begin{proof}
First consider $S=\mathrm{SL}_2(q)$ for $q=2^m$. At $q=4$ use
$S\cong A_5$ and \cite[Theorem 31]{nelson}. For $q\ge8$ fill $B$
at four and six by Corollary~\ref{red:soluble}. Each exterior cell
is inverse-closed and has a seed using it in all three positions,
by Lemma~\ref{r1:linear}. Refine to four-element cells as in
Lemma~\ref{r1:suzuki} using any order-two subgroup of $U$.
The nontrivial group $U/V$ acts freely on the right. Thus even
a single exterior cell admits both fillings.

For even $m$ the order of $B$ is divisible by twelve, so at five
and eight fill $B$ separately. Partition the $q-1$ exterior cells
into three equal classes. Apply the five-point and mixed eight-point
templates of Section~\ref{kit:section}. Use the same class throughout
each four-set and the individual four-point fillings just proved.
On every triple match the three equal lists of cells arbitrarily
and use Lemma~\ref{r1:linear}.

For odd $m$ use the quadratic extension $E/F$ of $F=\F_q$.
Every $F$-linear map has form $z\mapsto\alpha z+\beta z^q$.
Indeed these maps have the correct dimension and zero kernel as a
parametrization. After extending scalars the matrix has rows
$(\alpha,\beta)$ and $(\beta^q,\alpha^q)$, with determinant
$N(\alpha)+N(\beta)$ in characteristic two. Write the norm-one
multiplications additively as $u(x)$ for $x$ in a cyclic group $T$
of order $q+1$. Conjugation $j:z\mapsto z^q$ inverts $T$.
The maps in $S$ with $\alpha\beta=0$ form $H=T\rtimes\langle j\rangle$.
Its order $2(q+1)$ is divisible by six, so it has both required
fillings by solvability.

Off $H$ the $T$ double cosets are specified by
$b=N(\beta)\ne0,1$. Left and right multiplications vary the
coefficients by a product and a ratio of norm-one scalars.
These variations are independent and unique since $|T|$ is odd.
Inversion preserves $b$ and multiplication by $j$ interchanges
$b,1+b$. In each pair choose $b$ of absolute trace zero, possible
since $m$ is odd. Write $h(z)=Az+Bz^q$ with $A,B\in F$,
$A^2=1+b$, $B^2=b$. Then $h^2=1$ and $hj=jh$. The labels of
the two cosets have a unique expression
\[
 u(l) h j^e u(-r),\qquad l,r\in T,\quad e\in\F_2 .
\]
Inversion exchanges $l,r$ and preserves $e$.

There is an element $g=u(c)hu(c)$ of order three. The polynomial
$X^2+X+1+b$ is irreducible over $F$ since $1+b$ has absolute
trace one. A root $\alpha$ has norm $1+b$ and relative trace one.
Take $u(c)$ whose square is multiplication by $\alpha/A$.
Then $g$ has coefficients $\alpha,B$, matrix trace one and
determinant one, so $g^3=1$.

Let $\pi:T\to\F_3$ be onto. Assign the displayed label to
\[
 (\pi(l)-(-1)^e\pi(r),e)\in R=\F_3\rtimes C_2,
\]
with inversion action. This assignment respects inversion. To
fill any triangle of classes having point labels $(w_i,s_i)$ in $R$,
use the quotients
\[
 u(x_i)j^{s_i} g j^{s_k}u(-x_k)
\]
on cyclic edges $ik$. They have product one. With
$\epsilon_i=(-1)^{s_i}$ the coordinates are $l=x_i+\epsilon_i c$,
$r=x_k-\epsilon_k c$, $e=s_i+s_k$. Choose $d_i\in\F_3$ with
$d_i-d_k=-2\pi(c)$ on all cyclic edges, possible since the three
right sides sum to zero. Impose
$\pi(x_i)=w_i+\epsilon_i(d_i+a)$ for $a\in\F_3$.
The first component of the class is then $w_i-\epsilon_i\epsilon_k w_k$.
Varying $a$ attains the three possible pairs of residues on each
edge, and a Latin square on $\ker\pi$ supplies every pair of lifts
once. Use a design over $R$ of order six separately on every pair
of exterior cosets. This finishes the simple cases.

Now take a least failure in the claimed class. By
Proposition~\ref{red:paired} and Proposition~\ref{red:residual}
the distinguished simple group must be a binary $S$.
By Lemmas~\ref{kit:components} and~\ref{r1:linearstructure},
$Z=1$ unless $q=4$, when its exponent divides two and cyclicity
gives $|Z|\le2$. Suppose first $K$ is even. For each $k\in K$
choose a lift $p_k$ acting on $S^d$ by field maps and permutations.
The actions give a homomorphism since multiplication defects are
inner and the chosen complement meets the inner group trivially.
Thus $p_{k_i}^{-1}p_{k_i k_j^{-1}}p_{k_j}\in Z$.

Use a template over $R^d\rtimes K$ with $R$ as above for odd $m$
and $R=C_3$ for even $m$, with actions specified below. Its order
is divisible by six and its nonabelian factors are Suzuki groups
by the theorem of Toborg and Waldecker. Corollary~\ref{red:soluble}
applies. In each fixed physical direction a template quotient
$(r,k)$ prescribes all $l p_k$ for which $l\in L$ projects into
the classes $r$ coordinatewise. Remove the lifts $p_{k_i}$ of
the vertex labels on a triangle. Modulo $Z$ this changes the
coordinate vector only by the inverse action of $k_i$ at the
target, by the displayed defect condition. Removing the pure $K$
labels in the template gives the same transport on its classes.

For even $m$ map $B$ onto $C_3$ by the torus modulo cubes,
with the induced field action. Attach to each value an arbitrary
third of the exterior cells, partitioning them. After transport
and reversal the inside parts have compatible quotient values,
so can be filled through the kernel $U\rtimes T^3$, which has
noncyclic Sylow $2$-subgroups. The three exterior lists still have
equal lengths, since the operations permute exterior cells. Match
them arbitrarily using Lemma~\ref{r1:linear}. No equivariance
of their partition is required.

For odd $m$ map $H$ onto $R$ using $\pi$ and $j$, with odd kernel.
Use the six classes already defined on each paired exterior set.
Choose as basis of $E/F$ a basis of $\F_4/\F_2$, possible since
$m$ is odd. Squaring matrix entries is conjugation of maps by
$z\mapsto z^{2^{m+1}}$, which fixes the basis and squares $F$.
This commutes with $j$, sends $b$ to $b^2$, preserves its
trace-zero choice and carries $h$ to the corresponding new $h$.
Its action modulo cubes on $T$ is trivial since $2^{m+1}\equiv1
\pmod3$. Use trivial field action on $R$. Thus the paired sets
are permuted with classes preserved. Combine the inside filling
through the odd kernel with the exterior lists. In both parities
use the same coordinate permutations on $R^d$ as on $S^d$.
Cartesian products of the resulting lists fill the projected
triangle.

It remains to handle $|Z|=2$, $q=4$. Choose inside or exterior
in each coordinate on all three edges, and treat each pattern
separately. In the all-inside pattern the classes are cosets of
$U^d$ since $|T|=3$, so lift by Lemma~\ref{kit:preimage}.
Otherwise select an exterior coordinate, fix a seed there and use
two Latin squares of shifts over the additive $U$,
\[
 (r,t,r+t),\qquad(r,t,r+t+\delta),\qquad 0\ne\delta\in U.
\]
Use identical lists in the other coordinates. Lift the selected
seed with product one and fix lifts of its vertex shifts in its
perfect factor lift. For each row of the other coordinates choose
one product-one lift in their commuting product, identical for both
copies. Equal projected edge labels across copies have the same
actual lift, since the two shift coordinates are determined by
that edge and the other row indices are recovered from their labels.

Match rows across copies at equal projected labels. A component
containing first-copy row $(r,t)$ also contains $(r,t+\delta)$
there with the other indices unchanged, by crossing on the first
two vertices and returning on the first and third. Each component
has an even number of first-copy rows and hence an even edge
count. Apply Lemma~\ref{red:parity} with zero sum at each row and
multiply the indicated incidences by the central involution.
This gives both lifts once. Restore the vertex factors $p_{k_i}$.

If $K=1$ then $d=1$. Only the double cover at $q=4$ remains.
Fill the solvable preimage of $B$ and use the even-$m$ templates
on the exterior with one cell per class. On triples use the two
Latin squares just proved. On a four-set use the construction
of Lemma~\ref{red:four} restricted to the preimage of one cell.
Indeed the inverse-closed cell has bijective lists $x,y,z$ with
$xy=z$ by Lemma~\ref{r1:linear}, giving both transversal requirements
there. This excludes the last failure.
\end{proof}

\subsection{Four and six on the projective line in odd characteristic}

\begin{lemma}\label{r1:odd46}
For odd $q\ge5$, $\mathrm{PSL}_2(q)$ has $F_4$ and $F_6$.
\end{lemma}
\begin{proof}
Choose the split torus for $q\equiv1\pmod4$ and the nonsplit torus
otherwise. Write $T$ for this torus and $H$ for its normalizer.
In both cases $T$ is cyclic of even order and $H$ is dihedral of
order $2|T|$, so $H$ has the required fillings by solvability.
Outside $H$ distinct conjugates of $T$ meet trivially, since the
two eigenlines of any nonidentity element determine the torus over
the splitting field. Thus the two $T$ coordinates are free.

We construct one list using every exterior $T$ double coset once
per position. For the involution subgroup $V\le T$ refine the list
by a Latin square on $T/V$. Apply Lemma~\ref{kit:free} at four.
At six use its proof with lifts of two generators of $H/V$ as the
two right shifts. It suffices to prove directly that the common
inner index set $Y$ in each component has even size. By the
two-pentagon calculation $Y$ is inverse-closed, stable under right
and therefore left multiplication by $H$, and stable under the
permutation $f$ taking the first outgoing cell to the second.
In particular $Y$ is a union of whole $T$ double cosets at the
level of $V$ cells. The refinement takes all cells of the first
$T$ double coset in a seed to all cells of the inverse of the
third under $f$. Each $T$ double coset contains $|T/V|^2$ cells.

\paragraph{Split torus.}
Here $|T|=(q-1)/2$ and $H$ consists of monomial matrices modulo
sign. For determinant-one matrices with rows $(a,b),(c,d)$ outside
$H$ there is at most one zero. For $bcd\ne0$ use the type
$r=1/(bc)$, so $ad=1+1/r$. The type $-1$ has $a=0$.
Use types $X,U,L$ for $d,c,b$ zero respectively.
Each type has $(q-1)^2$ matrices before quotienting by sign,
by freely choosing two nonzero entries with the specified products.
Hence it contains two $T$ double cosets. Conjugating by
$\operatorname{diag}(\nu,1)$ for a nonsquare $\nu$ interchanges
them. Indeed the square class of $b/d$, or of the ratio of an
available off-diagonal and diagonal entry in one row or column,
is preserved by the two torus actions and changed by conjugation.
We need only give a list on types and adjoin its conjugate.

Choose $k=3$ at $q\equiv5\pmod8$, and $k=1$ otherwise. In the
former case the characteristic cannot be three. For each nonzero
$r$ put $s=kr$, $t=-1-r-s$ and use $(r,s,t)$ when $t\ne0$.
For any $x\ne0$ take the first two representatives
\[
 g(r,x),\quad g(s,rx/t),\qquad
 g(r,x)=\begin{pmatrix}1+1/r&x\\1/(rx)&1\end{pmatrix}.
\]
Their product has diagonal entries $1,1+1/t$, so its inverse gives
the required third type. Put $R=-1/(1+k)$ and $D=kR$.
The remaining rows are
\[
 (R,X,U),\quad(X,D,L),\quad(U,L,X),\quad(L,U,-1).
\]
Use $X$ with rows $(1,1),(-1,0)$ and upper and lower unipotents
$U,L$ with parameters $u,l$. For the first row $(XU)^{-1}$ has
diagonal $-u,1$, so take $-u=1+1/R$. For the next row $(LX)^{-1}$
has diagonal $l,1$, so take $l=1+1/D$. Both are nonzero.
For the last two take $ul=-1$ and invert the product.

If $q\equiv1\pmod8$ then $|T/V|$ is even. At $q\equiv5\pmod8$
left multiplication by the Weyl matrix takes $ad$ to $1-ad$.
Only the two double cosets with $ad=1/2$, or $r=-2$, can
contribute odd parity to $Y$. Their images under $f$ have type
$t=7$ by the formula for $k=3$ and inversion. The characteristic
is not seven in this residue class. These images belong to one
$H$ double coset. Conjugation by the Weyl matrix changes $b/d$
to $-c/a$, and the ratio has square class that of $-abcd$,
hence that of $t+1=8$ since $-1$ is square. This is nonsquare
at $q\equiv5\pmod8$. Thus both exceptional double cosets occur
together in $Y$ or both are absent.

\paragraph{Nonsplit torus.}
On $E=\F_{q^2}$ use pairs $(\alpha,\beta)$ acting by
$z\mapsto\alpha z+\beta\bar z$, $\bar z=z^q$, now with
$N(\alpha)-N(\beta)=1$ modulo simultaneous sign. The norm-one
multiplications give $|T|=(q+1)/2$, and $H$ consists of the maps
with a zero coefficient, since these preserve or interchange the
two eigenlines. The type $x=N(\beta)$ off $H$ takes values in
$D=\F_q\setminus\{0,-1\}$. Each type has $(q+1)^2/2$ elements,
giving two double cosets. Multiplying the coefficients by norm-one
scalars $u,v$ preserves the double coset exactly when $u,v$ have the
same square class in the norm-one group, by the product and ratio
description of the two torus actions. Conjugation by multiplication
by a generator of $E^*$ fixes $\alpha$ and multiplies $\beta$ by
a generator of the norm-one group. It exchanges the two cosets.

We seek a permutation $\sigma$ of $D$ with seeds of types
$(x,x,\sigma(x))$. Inversion preserves type. The second coefficient
in a product of two maps of type $x$ is
$\alpha\delta+\beta\bar\gamma$ for second map $(\gamma,\delta)$.
The summands vary independently with norm $x(1+x)$. Their ratio
$u$ has norm one, so type $z$ is possible exactly when
$u+\bar u=z/(x(1+x))-2$ is soluble on the norm-one group.
The monic quadratic of that trace and constant term one must have
nonsquare or zero discriminant. Thus with $\chi$ the quadratic
character, including $\chi(0)=0$, take the bipartite graph
\[
 x\sim z\quad\Longleftrightarrow\quad
 \chi\bigl(z(z-4x(1+x))\bigr)\le0.
\]
Each row has degree at least $(q-1)/2$, and at least $(q+1)/2$
except possibly at $x_0=-1/2$. Indeed $1-4x(1+x)/z$ takes every
value except one as $z$ runs over nonzero elements, and excluding
$z=-1$ costs a neighbor only when $2x+1=0$. Each column also has
degree at least $(q-1)/2$. The quadratic sum on all $x$ is
$-\chi(-4z)$ since its roots are distinct, and excluding $0,-1$
subtracts two. The quadratic sum formula follows by completing
the square and counting $(a-b)(a+b)=c$ for $c\ne0$. Minimum degree
at least half the part size implies Hall's condition.

For $q\equiv3\pmod8$ we require two specified steps in the matching.
Here $q\ge11$. Choose a neighbor $y\ne x_0$ of $x_0$. Then
$\chi(y(y+1))=-1$. There are $(q-1)/2$ such types by the quadratic
sum, so $y$ has a neighbor $w$ with $\chi(w(w+1))=1$.
Prescribe $x_0\mapsto y\mapsto w$. After deleting these two rows
and columns the part size is $q-4$ and minimum row and column
degrees are at least $(q-3)/2$ and $(q-5)/2$, respectively.
A set of at most $(q-3)/2$ rows meets Hall's bound directly and
a larger set meets every column. This extends the prescriptions.

Adjoin the conjugates of the matched seeds. If $q\equiv7\pmod8$
then $|T/V|$ is even. Otherwise left multiplication by a Weyl
element pairs the types $x,-1-x$ except at $x_0$. Over $w$ the
two cosets lie in one $H$ double coset. Conjugate by
$z\mapsto b\bar z$ with $N(b)=-1$. The coefficients become
$\bar\alpha,(b/\bar b)\bar\beta$. The relative multipliers have
square characters in the norm-one group $\chi(1+w)$ and
$\chi(-1)\chi(w)$, since $\bar a/a$ there has character $\chi(N(a))$.
These signs are opposite. As $f$ takes whole double cosets to
double cosets over the next type, $f^2$ takes the exceptional two
to the two over $w$. Invariance of $Y$ again forces even parity.
\end{proof}

\subsection{Partitions of torus types}\label{r1:partitions}

For five and eight with $q$ odd and prime to three choose the torus
whose order is divisible by three. At $q\equiv1\pmod{12}$ its order
$(q-1)/2$ is even. A template over this torus fills the triangular
subgroup by normal composition and simultaneously fills its exterior
by replacing each $a$ separately by $UanU$ in a fixed direction
and using Lemma~\ref{r1:linear}. In the other residues the normalizer
$H$ of the chosen torus has order divisible by six, so fill $H$
by solvability.

For $q\equiv7\pmod{12}$ use split types $x=bc$ on matrices with
all entries nonzero. For $q\equiv5,11\pmod{12}$ use nonsplit
types $x=N(\beta)$ as before. The ordinary type set in either case
is $D=\F_q\setminus\{0,-1\}$. Each type consists of two free
$T$ double cosets simultaneously interchanged by the conjugation
in Lemma~\ref{r1:odd46}. A triple of types is called compatible if
there is a seed of those types. The test is
\[
 \Delta(x,y,z)=(z-x-y-2xy)^2-4xy(1+x)(1+y),
 \qquad
 \begin{cases}
 \chi(\Delta)\ge0&\text{split},\\
 \chi(\Delta)\le0&\text{nonsplit}.
 \end{cases}
\]
Indeed for nonsplit types the two summands in the second coefficient
of a product have norms $A=(1+x)y$ and $B=x(1+y)$. Their ratio
must have norm $A/B$ and trace $(z-A-B)/B$, giving discriminant
$\Delta/B^2$. In the split case take bottom right entries one and
top right entries $1,t$. The product has off-diagonal product
$(1+(1+x)t)(x(1+y)+y/t)$. Its equation with $z$ is quadratic
with nonzero leading and constant terms and discriminant $\Delta$.
This suffices for existence. Conversely the variable cross terms
for general representatives have product $xy(1+x)(1+y)$, giving
the same test.

Pair $x$ with $-1-x$, setting aside $x_0=-1/2$. These pairs are
indexed by the nonzero squares $h=(2x+1)^2\ne1$. For such a pair
the test reduces to the character of $(z+1)(z+h)$. In the bipartite
graph of compatible pairs and singletons any nonempty rectangle
$A\times C$ with no edge satisfies
\begin{equation}\label{r1:rectangle}
 |A|\,|C|\le q .
\end{equation}
Indeed the sum of $\chi(z+1)\chi(z+h)$ over $z\in C$ has absolute
value $|C|$ on $A$. Summing its square over all $h\in\F_q$ gives
$q|C|-(\sum_{z\in C}\chi(z+1))^2$ by the quadratic sum.
This observation works with either sign of compatibility.

\begin{lemma}\label{r1:eleven}
At $q\equiv11\pmod{12}$ the ordinary types partition into compatible
triples of distinct types, and the exterior of $H$ has fillings at
five and eight.
\end{lemma}
\begin{proof}
Write $q=3m+2$. Keep $m$ pairs intact, split $l=(m-1)/2$ others
and match the intact pairs to the $m$ singletons including $x_0$.
For $q<600$ all fields here are prime. The finite check for the
29 primes keeps $x=1,\ldots,m$ and matches them bijectively to
$z=m+1,\ldots,q-m-2$. Check each matched discriminant is zero or
nonsquare and all entries of $D$ occur once. A matching is found
by taking the rows in order and augmenting along available paths.

For $q\ge600$ choose the $l$ split pairs uniformly without replacement.
For each $z$ the sum of the test characters over all pair indices is
$\chi(z+1)(-1-\chi(z))/2-1\le0$, by summing over all nonzero
squares using the quadratic sum for $h(h+z)$ and omitting $1$.
Thus each column retains at least $(3m-1)/4-l=(m+1)/4$ neighbors.
For a row $h$ the sum over $z\in D$ is $-2$, so after removing
$x_0$ at least half the paired points are neighbors. Writing $B$
for the number of neighboring points of a pair, the mean of $B$
is at least one. By convexity the mean of $\exp(-B)$ is at most
$(1+\exp(-2))/2$. The mean product on $l$ different pairs is at
most the $l$th power of this mean, since averaging two entries
cannot decrease the elementary symmetric sum. Hence the chance of
fewer than $m/5$ neighboring split points is at most
\[
 \exp(m/5)\bigl((1+\exp(-2))/2\bigr)^l .
\]
Even multiplied by $(3m-1)/2$ this is below one for $m\ge199$,
since the logarithm of the base is less than $-0.56$.
Choose a split giving all row bounds. A failure of Hall's condition
would give an empty rectangle with $|A|+|C|>m$ and therefore
$|A|>m/5$, $|C|>m/4$, contradicting \eqref{r1:rectangle}.

Color the three types in a matched triple $0,1,2$. On a triangle
using all colors take a seed and its conjugate interchanging both
cells of every color, reversing and inverting or rotating as needed.
Apply Latin squares of vertex shifts in $T$ to each seed.
At five take every triangle once and decompose the cubic bipartite
incidence graph between triangles and pairs into three perfect
matchings. This gives every color once at each triangle and pair.

At eight take four-sets $0123,4567$. Color their pairs by the
bitwise exclusive-or of the two indices minus one. Opposite
edges agree. Add the following triangles, where $ijk/abc$ gives
the colors of $ij,ik,jk$ in that order.
\begin{center}\ttfamily
016/210 017/120 025/201 027/012 035/012 036/120\\
045/021 046/102 047/201 124/021 127/120 134/210\\
136/021 145/012 156/210 157/012 234/201 235/120\\
246/210 256/021 267/012 347/210 357/120 367/201
\end{center}
Each pair receives each color once, counting its four-set if present.

On a four-set orient the faces coherently, for example
$012,031,023,132$. Their cyclic color orders agree up to rotation.
Use the same two seeds on every face. Join equal cells across
physical edges in fixed directions. Each component has equally
many rows per face and an even edge count. Relative to a reference
in each cell take the bit of $lgr^{-1}$ to be the sum of the two
torus exponents modulo two. The torus is even here. Use inverse
references, noting that inversion in a self-inverse cell gives
equal shifts on the reference by freeness.

The seed bit sum in each component is even. In a connected graph
each seed occurs four times. Otherwise there is one row per face
in each component. Across a given color inversion either exchanges
the two seed indices on both edges of that color or preserves them
on both. Those edges form a perfect matching of the faces. If a
color exchanges, each seed occurs twice per component. Otherwise
each occurs zero or four times. Use Lemma~\ref{red:parity} and
realize the changes by the two complementary choices of vertex
shift parities. For each choice use a Latin square of shifts in
the index-two subgroup translated to those parities. Relative to
the seed, each allowed ordered pair of shift parities is thus
covered with all its lifts once. The adjoining row supplies the
other half.
\end{proof}

\subsection{The two odd tori}

\begin{lemma}\label{r1:odd}
At $q\equiv5,7\pmod{12}$ the simple projective line group has
$F_5$ and $F_8$.
\end{lemma}
\begin{proof}
Use $A_5$ at five for the field size $q=5$, and the same known
result there at eight. In either torus description inversion
exchanges the two cells of an ordinary type exactly when
$\chi(1+x)=1$. In the split case the ratio for $b/d$ under
inversion is $-d/a$ of character $-\chi(1+x)$. In the nonsplit
case the coefficient multipliers are $\bar\alpha/\alpha$ and $-1$,
of norm-one characters $\chi(1+x)$ and $-1$ respectively.
Call types with this interchange exchanging, and the others stable.

\paragraph{Finite templates.}
For three distinct compatible types number the exchanging colors
first. Digits $2i,2i+1$ denote the two cells of color $i$.
Choose a seed in order $024$, naming its cells by the even digits.
Conjugating toggles all low bits. At five use the incidence coloring
of Lemma~\ref{r1:eleven}. At eight use the following finite tests,
each followed by the Latin shifts in $T$. On points modulo seven
with $7$ fixed develop each base triangle by all seven translations.
Each row specifies three cyclic edges, a seed, a cyclic rotation and
an optional simultaneous toggle. On converting to increasing pair
directions using the inversion action, require each of the $28$
pairs with each of the six digits exactly once. Thus each test
has eight base rows. For one or three exchanging colors only $024$
and its toggles and rotations are needed.

In the split case there is one special triple $(x,-1-x,x_0)$ with
two exchanges. The discriminants for the first two positions
$x,x$ or $-1-x,-1-x$ equal that for $x,-1-x$ at $z=x_0$,
namely $(2h-1)/4$. If $x_0$ exchanges, name it color one.
Use additional seeds of colors $001$ and $221$ ending in digit
$2$, possible by conjugation. Check all sixteen choices of the
four preceding bits. If $x_0$ is stable name it color two. Use
seeds of colors $002$ and $112$ ending in $4$, with first digit
of the former equal to $1$. Indeed in $024$ multiply the second
representative on the right by a Weyl element and the third on the
left by its inverse. The second type changes to $x$ and the third
remains $x_0$ but changes cell since $b/d$ becomes $-d/b$.
Conjugate to restore digit $4$. The eight choices of the remaining
bits complete the $2+16+8=26$ template tests.

In the split case include also the lower triangular type $L$
with $b=0$ as an exchanging singleton. It is compatible with any
distinct $x,y$ since the inverse of a representative of type $x$
times a lower unipotent of parameter $u$ has type $x-abu$.
For the remaining types $X,M,U$ with $d,a,c$ respectively zero,
take matrices with rows $(1,1),(-1,0)$ and $(0,1),(-1,1)$ for
$X,M$, then the inverse product for $U$. Give these digits $0,2,4$.
Inversion acts on digits $0$ through $5$ by the list $(3,2,1,0,5,4)$
by the square class ratios. Check coverage as above with this
inversion at both sizes, using four base rows modulo five at five
and eight modulo seven at eight. At $q=7$ the remaining five
ordinary types and $L$ are handled by explicit matrices. Check
determinant one, cyclic product one modulo sign and, after development,
each pair with each of the twelve cells once. Here the sign of
$L$ is read by $\chi(c/d)$. This finishes $q=7$.

\paragraph{Choosing the triples.}
Call a complementary pair mixed if exactly one type exchanges,
double if both exchange. At $q=12k+5,12k+7$ respectively there are
$6k+1,6k+2$ pairs. In either case $3k+1$ are mixed, by counting
square $h$ with $\chi(h-1)=-\chi(-1)$ by the quadratic sum.
The center $x_0$ exchanges for odd $k$ in the nonsplit case and
even $k$ in the split case by the quadratic character of two.

In the split case reserve one compatible pair with the center
giving two exchanges. Write $b'$ for the remaining mixed count.
In the nonsplit case put $b'=3k+1$. Split $\lfloor b'/2\rfloor$
mixed pairs and enough double pairs to split $2k$ pairs in total.
Match intact mixed pairs to stable singletons and intact nonmixed
pairs to exchanging singletons, using compatibility in both graphs.
Include the center as a singleton in the nonsplit case and $L$
in the split case. The sizes balance since $b'$ is even in the
split case, and in the nonsplit case it is odd exactly for a stable
center. Each split mixed pair supplies one stable singleton.
All nonreserved triples have one or three exchanges.

Below $1800$, excluding $5,7$, the finite check comprises $72$ split
and $70$ nonsplit fields, including $343$ and $125$ respectively as
the only proper powers. Require a partition of the indicated types
into triples, check distinctness, the discriminant sign for each
ordinary triple and the exchange counts just specified. Check the
reserved triple contains the center and a complementary pair, and
that the two ordinary entries with $L$ are distinct. These tests
use no assumption about how a partition was found.

For $q\ge1800$, prescribing three nonzero signs on three different
linear shifts leaves at least
\[
 M=q/8-\sqrt q-6
\]
choices even after two extra exclusions. Expand the three sign
indicators. The linear sums vanish, the three quadratic sums have
absolute value one and the cubic sum has absolute value at most
$2\sqrt q$ by the multiplicative character bound
\cite[Theorem 5.41]{lidl}. Omit the roots and the exclusions.
Prescribing independent products of the three signs is equivalent.
For the reserved pair prescribe $\chi(x),\chi(1+x)$ and require
$2(2x+1)^2-1$ to be square and nonzero. The quadratic has simple
roots disjoint from $0,-1$. The same expansion, now with degrees
at most four, gives at least $q/8-3\sqrt q-4$ choices before
excluding the center. Two signs alone give at least $q/8-4$
double pairs before reservation. Thus there are enough to split.
Since $b'$ is $3k$ or $3k+1$ and at most $k/2$ doubles are split,
at least $0.49$ of each category can be kept intact, and at least
$0.49$ of mixed pairs are split.

Choose uniformly with these counts within each category, independently
across categories. For each potential row $h$ there are at least
$M$ mixed pairs supplying a compatible singleton of the required
status. Prescribe signs at $z,z+1$ to give opposite statuses for
the pair with the desired status at $z$, then at $z+h$ to give
compatibility. Each choice comes from a different mixed pair.
For any ordinary singleton $z$, including the nonsplit center,
prescribe signs at $h,h-1,h+z$ to obtain at least $M$ compatible
potential rows of the required category. The three shifts in each
test are distinct. The singleton $L$ is compatible with all its
candidate rows.

For one test let $N$ count the marked items selected. Then
\[
 \Pr(N\le\sqrt q)\le
 \exp\bigl(\sqrt q-0.49(1-e^{-1})M\bigr).
\]
Indeed each selected indicator $I$ gives the factor
$e^{-I}=e^{-1}+(1-e^{-1})(1-I)$. Expand the product.
Joint exclusion probabilities are bounded by products of marginal
exclusion probabilities by sampling without replacement. Each
item is selected with probability at least $0.49$, so Markov's
inequality gives the bound. Its product with $2q$ is below one
at $1800$ and decreases thereafter, by differentiation in $\sqrt q$.
Choose the split with all degrees greater than $\sqrt q$. A failure
of Hall's condition would give an empty rectangle with both sides
larger than $\sqrt q$, contrary to \eqref{r1:rectangle}. Such a
rectangle cannot include $L$. This proves the partition and the
lemma.
\end{proof}

\subsection{The projective line in characteristic three}

\begin{lemma}\label{r1:three}
For $q=3^e$, $e\ge2$, $\mathrm{PSL}_2(q)$ has $F_5$ and $F_8$.
\end{lemma}
\begin{proof}
Use $B=U\rtimes T$ from Lemma~\ref{r1:linear} with translations
$u(x)$ in $U$ and exterior cells $D_c$ indexed by $c$ up to sign.
Any two distinct exterior cells together admit both fillings.
Take a design over $C_6$, assigning three quotients per pair to
each of the two cells. Apply Lemma~\ref{kit:trit} with the two
free endpoint coordinates in $U$. Changing origins translates
coordinates and reversal interchanges the ends. The cells are
inverse-closed. If $e$ is even the exterior cells pair off and
$|B|$ is divisible by six, giving the conclusion.

For odd $e$ reserve $D_1$. At five fill $B$ by solvability and
$D_1$ by Lemma~\ref{kit:trit} on the ten triangles. At eight we
must fill $B$ together with $D_1$. First remove the nonidentity
torus values. For each inverse pair in the odd cyclic torus
choose a representative $a$, in additive notation, and use the
three colors with values $a,a,-2a$. The eight-point template for
three exchanging colors uses each color with both signs at every
pair. Since multiplication by $-2$ is bijective, every nonzero
torus value occurs three times. Apply the construction of
Lemma~\ref{red:hyperplane} to these occurrences with kernel $U$.
Its proof works on this partial list since it groups each present
quotient separately and $e\ge3$.

Write $\F_q=W\oplus\F_3$ additively. Use $n$ as in
Lemma~\ref{r1:linear}. In the projective group $n^2=(u(1)n)^3=1$.
The remaining exterior quotients are
\[
 u(r+i)n u(s+j)^{-1},\qquad r,s\in W,\quad i,j\in\F_3 .
\]
Reversal exchanges the two coordinates. The inside elements and
exterior elements with all $W$ entries zero form
$\mathrm{PSL}_2(3)$, of order twelve, and are filled by solvability.

For every line of $W$ choose a generator $X$. Fill its six
translations $u(rX+i)$, $r\in\F_3^*$, and the $72$ exterior
elements with $W$ coordinates $rX,sX$ where $(r,s)\ne(0,0)$.
The certificate uses codes
\[
 72+3(r-1)+i,\qquad 9(3r+s-1)+3i+j
\]
respectively, with digits in $\{0,1,2\}$. Its $104$ rows give
triangles $(0,a,b)$ with the three cyclic codes. Translate modulo
seven fixing $7$. Check that converting to increasing pair directions
gives each of the $28\cdot78=2184$ pair and code combinations once.
For each base row check the following additional assertion, which
ensures validity for every $X$. There exist vertex shifts
$u(cX+d)$ for $c,d\in\F_3$ giving the three codes from one of
two kinds of seed. With no translation edge take $u(t)n$ on all
three edges for a common $t=1$ or $-1$. With one translation edge
take the identity there and $n$ on the others. These are seeds by
trace and determinant or by $n^2=1$. The check compares the two
formal coefficients at each end of an exterior edge and their
difference on a translation edge. It needs only the independence
of $1,X$.

Two distinct lines span a unique plane of $W$. In each plane
identify its four lines with $\F_2^2$ and number the two nonzero
vectors on each line by a bit. Use a design at eight over
$C_2\times C_3$. Take each triangle three times, giving its edges
the three distinct nonzero binary two-vectors in cyclic rotations.
These sum to zero. Assign lines to vertices with these differences
and take the four common translations. For the binary component
of the design use vertex bits with the indicated differences and
both common shifts. For the ternary component choose vertex trits
$b_i$ giving the cyclic quotients as $1+b_i-b_j$, and use all
three common shifts. Apply the resulting vertex translations
to the seed $u(1)n$ on all three edges.
An ordered pair of different lines determines the rotation for
the given edge and the common translation. The two bits determine
their difference and common shift, and the two trits likewise.
On reversal the coordinates interchange and the recorded differences
negate. Hence every remaining label occurs once.
\end{proof}

\subsection{Transfer through root group normalizers}

\begin{lemma}\label{r1:unipotent}
In the setting of Proposition~\ref{red:residual} let $L$ be a central
quotient of $\mathrm{SL}_2(q)^d$ for odd $q$ with $3\mid q-1$ or
$3\mid q$, or let $L=\mathrm{PSU}_3(q)^d$, $q>2$, with
$3\mid (q^2-1)/\gcd(3,q+1)$. Exclude $K=1$ with $L$ simple.
Then $F_5(G)$ and $F_8(G)$ hold.
\end{lemma}
\begin{proof}
First record the unitary counterpart of Lemma~\ref{r1:linear}.
Use the antidiagonal hermitian form and write $\bar x=x^q$.
The upper unitriangular group $U$ has entries
$(a,-\bar a,b)$ at positions $(12,23,13)$ with
$b+\bar b=-a\bar a$. The diagonal torus $T$ consists of
$\operatorname{diag}(r,\bar r/r,1/\bar r)$ modulo scalars,
of order $(q^2-1)/\gcd(3,q+1)$. The isotropic points other than
the first line have unique vectors $(b,-\bar a,1)$, so $U$ acts
regularly on them. Its normalizer is their complementary point's
stabilizer $UT$ by the unitary equations. The negative antidiagonal
permutation matrix $n$ exchanges the first and last lines.
Thus $|U|=q^3$, the index of $UT$ is $q^3+1$ and $U$ is Sylow
in defining characteristic. By counting there is one free exterior
cell $UanU$ for each $a\in T$. Its lower left entry runs through
the nonzero scalars of $\F_{q^2}$ modulo the scalar center.
In $a_1 n u a_2 n$ with fixed diagonal $a_i$ this entry is a
nonzero constant times the upper right entry of $u$. Every such
entry is possible by surjectivity of the norm. Thus any three
exterior cells have a seed and a Latin filling, also in even
characteristic. Compare \cite[Lemmas 19--21]{wilcox}.

In either family let $W$ be the product of the $d$ root groups
in $L$, $P=N_G(W)$, $R=P/W$. The central quotient on the linear
side has kernel of order prime to the defining characteristic.
Thus $W$ is a direct product and a Sylow subgroup of $L$.
Sylow conjugacy gives $G=LP$. The kernel over $K$ in $R$ is the
product $T_0$ of the tori modulo the central kernel. Indeed in
the covering product the preimage of $W$ is the product of the
root groups times the central kernel with that unique Sylow
subgroup, so normalizers lift. The order of $R$ is even since
$K$ is even or $L$ is the single linear double cover. Its only
nonabelian factors are Suzuki groups.

For a subset $I$ of the coordinates put $n_I=n$ on $I$ and the
identity elsewhere. The $W$ double cosets of $L$ are precisely
$Wa n_I W$ for $a\in T_0$. In the covering product multiplication
by the kernel just changes the torus parameters by that kernel.
For $k\in K$ choose $p_k\in P$ above it. For a physical template
quotient $a p_k W$ associate the cells
\[
 Wa n_I W p_k
\]
over the indicated subsets $I$. This partitions all quotients if
all subsets are used. Remove lifts in $P$ of the template vertex
labels. Each cell becomes a $W$ double coset in $L$. The subsets
are permuted bijectively since conjugation permutes the perfect
factor lifts, preserving their corresponding root groups, and
elements of $P\cap L$ preserve the interior and exterior distinction.
Reversal has the same property.

More precisely the chosen representatives $a$ and $a n_I$ before
transport differ by $n_I$ on the right. After transport the first
lies in $W$ and the second differs from it by a conjugate of $n_I$
by the right endpoint factor in $P$. This conjugate can be lifted
in the product with support confined to the transported subset,
by Lemma~\ref{kit:components}. The same comparison on the left
works after inversion. Hence the inside coordinates can all be
taken in $U$ simultaneously, without central signs. Each chosen
product cell projects bijectively since a central kernel element
stabilizing it must fix every torus parameter.

If $3\mid |T_0|$ use a multiplicity-one template on $R$ by
Corollary~\ref{red:soluble}. Match the three transported lists by
the same subset. On its inside coordinates use complete mappings
of $U$, which is odd or has noncyclic Sylow $2$-subgroups. In even
unitary characteristic the central subgroup with $a=0$ has order
$q\ge4$ and is elementary abelian. On exterior coordinates use
the arbitrary three-cell fillings. Multiply the lists independently,
project and restore the vertex lifts.

In the remaining linear case $q=3^e$, $e\ge2$, fill $P$ separately
by Corollary~\ref{red:soluble}, since its order is divisible by six.
Use a multiplicity-three template over $R$ on the nonempty subsets.
For each physical pair, template quotient and subset choose one
exterior factor for all three occurrences. Divide by the sum of two
ternary forms on its endpoint coordinates. Transport permutes factors
and acts by invertible affine maps on the root coordinates. Choose
the forms as in Lemma~\ref{kit:trit}. When two selected factors
differ their readings are already independent, and otherwise at most
three directions are forbidden. The lemma on the product of exterior
coordinates and complete mappings on the inside coordinates fill
every prescribed third.
\end{proof}

\subsection{Nonsplit tori in extensions}

\begin{lemma}\label{r1:signed}
Let $q=p^f>5$ be odd and congruent to $-1$ modulo three. Put $h$
equal to the largest divisor of $f$ prime to three. For the nonsplit
torus there is a partition of $D$ into compatible triples with
colors $A,B,C$, one of each color per triple. The color classes
are invariant under the field subgroup of order $h$. Within a
triple the signs $\chi(x(1+x))$ at $A,B$ agree and that at $C$
is opposite.
\end{lemma}
\begin{proof}
Use complementary pairs as in Section~\ref{r1:partitions}. Give
the entries of intact pairs colors $A,B$ and singletons color $C$.
The exponent $f$ is odd, so a field element stabilizing a pair
fixes its entries. We need only make the set of split pairs invariant.
For $q<1250$, $h=1$ since otherwise $q\ge5^5$. Check the partitions
for the 50 fields of residue $11$ and the 53 of residue $5$ modulo
twelve, the only proper power being $125$. The checks are disjoint
coverage of $D$, complementary first two entries, the three signs
above and $\chi(\Delta)\le0$ for every triple.

Suppose $q\ge1250$. Call the sign of a pair the common sign of
its two entries. The quadratic sum for $x(1+x)$ gives the following
counts. Split the indicated numbers of pairs.
\[
\begin{array}{c|rr|c|rr}
 q&+&-&\text{sign of center}&\text{split }+&\text{split }-\\\hline
12k+5&3k&3k+1&+&k&k\\
12k+11&3k+2&3k+2&-&k+1&k
\end{array}
\]
Thus the number of intact pairs of each sign equals the number
of opposite-sign singletons. Apply the same table within the fixed
field of order $q_0=q^{1/h}$. For each nontrivial orbit length and
sign split one third of the orbits. Indeed all intermediate fields
have the same residue modulo twelve by oddness of the degrees and
the signs restrict unchanged. The pair counts of each sign differ
by multiples of three between nested fields. Subtracting counts
for proper divisor lengths inductively gives divisibility by three
at each exact nontrivial length, which is itself prime to three.
The split counts therefore add to the required totals.

For a column $z$ there are at least $q/8-\sqrt q/4-4$ compatible
potential rows of either prescribed sign. Prescribe the signs at
$b,b-1,b+z$, where $b=(2x+1)^2$. The row sign is $\chi(b-1)$.
Expand the indicators as in Lemma~\ref{r1:odd}. Removing at most
$q/12+1$ split rows of that sign leaves more than $\sqrt q$
neighbors since $q/24-\sqrt q/4-5>\sqrt q$.

For each potential row $b$ there are at least $q/4-3$ compatible
values $z$ of the required sign. Expand the two sign conditions
on $z(z+1)$ and $(z+1)(z+b)$. The separate sums are $-1$ and the
product sum is $-1-\chi(1-b)$ after accounting for $z=-1$.
Omit $0,-1,-b$. Dropping the center leaves at least $q/4-4$.
Select split orbits uniformly without replacement for each length
and sign independently. Weight an orbit by its number of eligible
values $z$. For $h>1$ ignore fixed-field points. Put $Q=q/4-4$
for $h=1$ and $Q=q/4-4-q_0$ otherwise. Each candidate counted has
selection probability at least $0.32$ by the table, and each
orbit weight is at most $2h$.

For the selected weight $N$ the exclusion-indicator expansion used
in Lemma~\ref{r1:odd}, now on $\exp(-N/(2h))$, gives
\[
 \Pr(N\le\sqrt q)\le
 \exp\left(\frac{\sqrt q-0.32(1-e^{-1})Q}{2h}\right)<1/q .
\]
Here $1-e^{-u}\ge(1-e^{-1})u$ on $[0,1]$. For the last inequality
compare $0.32(1-e^{-1})Q/q$ with $1/\sqrt q+2h\log(q)/q$.
For $h=1$ check at $1250$. Otherwise $q\ge3125$,
$q_0\le q^{1/5}$ and $h\le\log(q)/\log(5)$. Substitute these
bounds and check at $3125$. In either case the lower bound on the
left increases and the upper bound on the right decreases.
There are fewer than $q$ row tests. Thus all degrees can exceed
$\sqrt q$, and \eqref{r1:rectangle} gives both matchings.
\end{proof}

\begin{lemma}\label{r1:cover}
For each triple from Lemma~\ref{r1:signed}, the full preimages
of its three types in $\mathrm{SL}_2(q)$ admit a filling in any order.
Moreover this double cover has $F_5$ and $F_8$.
\end{lemma}
\begin{proof}
In each type write the two projected cells as bits, choosing a seed
$000$ in order $A,B,C$. Diagonal conjugation by multiplication by
a generator of $\F_{q^2}^*$ toggles all bits. Weyl conjugation
exchanges cells exactly when $\chi(-x(1+x))=-1$, by the coefficient
calculation of Lemma~\ref{r1:odd46}. Thus it toggles either $C$
alone or $A,B$ together. All four triples with equal $A,B$ bits
and arbitrary $C$ bit are available.

If $|T|$ is even, each such triple of cells can be filled in the
full preimage separately. Use two Latin squares of vertex shifts
$(r,s,rs)$ and $(r,s,rs\delta)$, with $\delta$ the involution of
$T$. Lift the seed with product one and shifts by fixed sections.
As in Proposition~\ref{r1:binary}, equal projected labels have
identical lifts, and crossing on $12$ and returning on $13$ changes
$s$ to $s\delta$. The parity correction supplies both lifts. For a
full triple of types use $000$ and $111$.

If $|T|$ is odd, its preimage splits into its odd lift and the
central involution. Each projected cell lifts to two cells for
that odd lift, distinguished by a further bit. Choose references
equivariantly under the diagonal conjugation above. Its square
acts by norm-one multiplication up to a scalar, hence fixes the
lifted cells. Inversion changes the further bit by a constant
depending only on the type, since it commutes with diagonal
conjugation and central negation.

Choose lifted product-one representatives of the four projected
triples in conjugate pairs. The sum of their further bits depends
only on the difference of the $A,C$ bits. Every assignment with
that sum is possible by central shifts. Join the two occurrences of
each projected cell among the four rows. The graph is connected
since either free bit can vary. It has six edges and each of the
two prescribed sums occurs twice. Lemma~\ref{red:parity} therefore
supplies opposite further bits at each pair of occurrences. Latin
shifts in the odd lift exhaust the corresponding cells. Rotation
and reversal with inversion give all orders.

Fill the preimage of $H$ by solvability, then work one triple of
types at a time. At five use the incidence coloring in
Lemma~\ref{r1:eleven}. At eight use the eight finite templates,
one for each possible inversion pattern of the three projected
cell bits. For each pattern check eight base rows developed modulo
seven with $7$ fixed. The permitted digit seeds are $024,025$,
their simultaneous toggles and cyclic rotations. Require each of
the $168$ pair and digit combinations exactly once after reversal
to increasing directions. For $|T|$ even use the individual fills.

For $|T|$ odd copy the entire template, toggling just the $C$ bit.
Join equal projected cells across the two copies. At $A,B$ a row
meets its copy, and at $C$ it meets the copy of the other original
row of that color on the same pair. Each component has four rows
and six edges. For a row and its copy the prescribed sums of the
further bits together contribute the two possible values of the
function of the $A,C$ difference. The adjustments to physical
directions cancel, since inversion offsets are independent of
the projected bits. This happens twice per component, so the total
is zero. Apply Lemma~\ref{red:parity} and Latin shifts in the odd
lift once more.
\end{proof}

\begin{proposition}\label{r1:lineextension}
The conjecture holds when the nonabelian composition factors are
Suzuki groups or simple groups $\mathrm{PSL}_2(q)$.
\end{proposition}
\begin{proof}
The simple inputs are proved above. In a least failure use
Propositions~\ref{red:paired} and~\ref{red:residual}.
By Proposition~\ref{r1:binary} the new $S$ is odd-characteristic,
and we may exclude $q=5$ since $\mathrm{PSL}_2(5)\cong A_5$.
By Lemmas~\ref{kit:components} and~\ref{r1:linearstructure}, $L$
is a central quotient of $\mathrm{SL}_2(q)^d$ and $|Z|\le2$.
If $K=1$ with $L$ simple we are done. Apply Lemma~\ref{r1:unipotent}
when $q\not\equiv-1\pmod3$. Otherwise Lemma~\ref{r1:cover}
also settles $K=1$.

Suppose $K$ is even and $q\equiv-1\pmod3$. In $G$ take $P$ to
be the preimage of the normalizer of the product of the nonsplit
tori in the action on $S^d$. Then $G=LP$ and $P\cap L$ is the
preimage of $H^d$. Indeed all chosen tori are conjugate under
the simple group, since a linear conjugator can be corrected in
determinant by a multiplication of prescribed norm. The field and
diagonal actions described below preserve these tori.
Fill $P$ by Corollary~\ref{red:soluble}, since its order is divisible
by six and its quotient over the solvable normalizers has order
prime to three.

Choose component identifications as in Lemma~\ref{kit:components}.
All field parts have order dividing $h$ since they come from
stabilizers in $K$. In the quadratic model use a basis from
$\F_{p^2}$ over $\F_p$, possible since $f$ is odd. A field exponent
modulo $f$ has a unique even lift modulo $2f$, giving a Frobenius
power fixing the basis. Multiplication by a multiplicative generator
of the quadratic extension has nonsquare norm and realizes the
diagonal outer class by conjugation. Call transports given by these
field powers and conjugation by multiplications oriented. They
compose and invert, preserve types up to field action and realize
all required outer classes, so lifts in $P$ can be chosen oriented
by inner correction. An oriented inner action is induced by $T$,
since the field part vanishes and multiplication by a scalar of
square norm is equivalent modulo base scalars to a norm-one
multiplication.

For $l p$ with $l\in L$ and $p$ oriented over $k\in K$, let $I$
be the target coordinates of $l$ outside $H$. This is independent
of the oriented lift. Its source subset is $J=k^{-1}I$.
Work on an orbit of nonempty subsets, with base $I_0$ and size $m$.
Let $L_I$ be generated by the perfect factor lifts at $I$.
Absorb the complementary inside entries into $p$, leaving a
representative oriented on $I$ alone. The sector from $J$ to $I$
is then partitioned by cosets $L_I p$, keeping in each only
$l p$ with $l\in L_I$ exterior at every position in $I$.
Indeed two representatives differ on the left by $P\cap L_I$,
and when oriented on $I$ their relative actions there are torus
actions. The full kernel retained in such a coset is $Z(L_I)$,
including any central sign shared with the complement. Identify
the three colors with $\F_3$. Their sum over $I$ is well defined
and unchanged by reversal since types are inverse-stable and
oriented transports preserve colors.

Choose $p_I\in P$ taking $I_0$ to $I$ oriented on those coordinates.
Put $R=P_{I_0}/(P\cap L_{I_0})$, where the subscript denotes the
setwise stabilizer. The parameter of a coset above is the class of
$p_I^{-1}p p_J$ in $R$. This is bijective on the cosets for fixed
ends, by conjugacy of $L_{I_0}$ and $L_I$. The group $R$ extends
a solvable group from the complementary normalizers by the stabilizer
in $K$. Thus $m|R|$ is even, being divisible by $|K|$, and a
multiplicity-three template over $R\times C_m$ exists by
Corollary~\ref{red:soluble}.

Apply Lemma~\ref{kit:orbit}. Give the three occurrences of each
pair, ordered endpoints and parameter distinct trits, also distinct
in every triangle, by decomposing the cubic bipartite incidence
graph into three perfect matchings. Prescribe the corresponding
color sum on each occurrence. Lift the $R$ point labels to
$P_{I_0}$ oriented on $I_0$ and premultiply by the appropriate
$p_I$. Removing these vertex lifts leaves all exterior tuples
in $L_{I_0}$ of the prescribed sum. Indeed the remaining relative
factor in $P\cap L_{I_0}$ acts by tori and all transports otherwise
permute coordinates and preserve colors. This is why only the
color classes need field invariance.

For cyclic trits $a,b,c$ choose a vector $\epsilon$ of $|I_0|$
entries $\pm1$ in $\F_3$ summing to $b-a$, possible for every
positive length since $b-a\ne0$. For all vectors $x$ of sum $a$
take $x,x+\epsilon,x-\epsilon$. The three projections exhaust the
required sums and every coordinate uses all colors. Match the
types in each coordinate by Lemma~\ref{r1:signed} and take Cartesian
products. If $Z(L_{I_0})$ is trivial use simple lists. Otherwise
choose one factor whose involution survives and use the full
double-cover lists of Lemma~\ref{r1:cover} there. In every other
factor lift each simple row arbitrarily with product one. The
commuting product exhausts both lifts of each projected tuple
since the chosen factor supplies both signs. Restore the vertex
lifts. This fills every nonempty pattern.
\end{proof}

\subsection{The unitary plane stabilizer}

\begin{lemma}\label{r1:unitarydata}
For $q=p^f>2$ the Schur multiplier of $S=\mathrm{PSU}_3(q)$
has odd order. At $q\equiv2,5\pmod9$ its outer automorphism group
has a normal diagonal subgroup of order three with complement
the field powers of order $2f$, including conjugation. The pure
field powers lift with trivial intersection with the inner group.
\end{lemma}
\begin{proof}
See \cite[Theorem 5.1.4 and Table 5.1.D]{kl} and
\cite[Theorem 2.5.12(a),(c)]{gls3}.
\end{proof}

Write $B=UT$ as in Lemma~\ref{r1:unipotent}, let $p_0$ be the
first coordinate line and let $M$ stabilize the plane on the first
and last coordinates. Call an element fixed if it fixes $p_0$,
and crossing otherwise. Write $W=\F_{q^2}$ and
\[
 u(x,b)u(y,d)=u(x+y,b+d-x\bar y),\qquad
 b+\bar b=-N(x),\quad d+\bar d=-N(y).
\]
Put $U_0=\{u(0,b)\}$, and $h_c(x)=u(x,cN(x))$ with
$c+\bar c=-1$. Then $U_0=Z(U)$ by the product law, and
$B\cap M=U_0T$. Each crossing element has a unique expression
\begin{equation}\label{r1:cross}
 h_c(x)m h_c(y)^{-1},\qquad m\in M\text{ crossing},\quad x,y\in W.
\end{equation}
Indeed the representatives $an$ of the exterior $U$ cells are
in $M$. Both $U$ coordinates are free and their $U_0$ parts give
exactly the crossing elements in $M$.

Before the scalar quotient $M$ is a unitary group on the plane,
the middle entry being determined by determinant. It contains
$J=\mathrm{SU}_2(q)$ faithfully since the middle entry of $J$
is one. On the plane $J$ is isomorphic to $\mathrm{SL}_2(q)$.
Indeed in a hyperbolic basis, rescaling the second vector by a
nonzero trace-zero element converts the form to a scalar times
the alternating matrix. The determinant-one matrices preserving
this hermitian form then have entries fixed by conjugation, by
comparison with preservation of the alternating matrix. Thus
$M/J$ is cyclic of order $(q+1)/\gcd(3,q+1)$ by determinant.
Each element of this quotient has a representative fixing $p_0$
by transitivity of $J$ on the plane's isotropic lines. Its crossing
part has $q-1$ cells with free $U_0$ coordinates. On a triangle of
quotient elements any three such cells have a filling. Remove
point-fixing lifts of the vertex labels, which normalize $U_0$,
apply Lemma~\ref{r1:linear} inside $J$ and restore the lifts.

\begin{lemma}\label{r1:unitarybasic}
Every simple $\mathrm{PSU}_3(q)$ has $F_4,F_6$. If
$q\not\equiv2,5\pmod9$, it also has $F_5,F_8$.
\end{lemma}
\begin{proof}
In odd characteristic $|T|$ is divisible by four. Use a template
over $T$ at four and six and, if $3\mid|T|$, also five and eight.
For each quotient $a$ use separately $Ua$ and $UanU$, taking the
inside and outside lists as in Lemma~\ref{r1:unipotent}.
In even characteristic $B$ has noncyclic Sylow $2$-subgroups.
At four and six fill it by solvability and the exterior by
Lemma~\ref{kit:free}, refining an arbitrary matching of three
copies of the exterior cell list by a Latin square modulo a
central involution of $U$. The right action of that quotient
of $U$ is free. If $3\mid|T|$, fill $B$ separately at five and
eight and use the three equal classes of exterior cells on the
mixed templates. On each four-set assign the same class in
increasing order to all pairs. On $123$ and $134$ match the three
prescribed cell lists independently, inverting reversed positions,
then refine to four-element cells. Copy to $124$ and $234$ by the
order-preserving substitutions $3\mapsto4$ and $1\mapsto2$.
Thus the parity proof at four applies even when the chosen class
is not inverse-closed.

If $3\mid q$, fill $B$ at five and eight by solvability.
For the exterior use a template over
$(M/J)\times C_{q-1}\times C_{q^2}$. Its order is divisible by six.
Assign the $q-1$ cells over each $M/J$ element by the corresponding
cyclic quotient on the physical pair. Use the last cyclic vertex
labels with all common translations to index $x,y$ in
\eqref{r1:cross}. The plane fillings and the vertex changes
$h_c(x)$ exhaust all exterior elements. These cases leave exactly
the indicated residues.
\end{proof}

\subsection{Directed schedules for missing pairs}

\begin{lemma}\label{r1:directed}
Let $q>2$, $q\equiv-1\pmod3$. On $W=\F_{q^2}$ take $\rho=-1$
in odd characteristic and a primitive cube root in even characteristic.
For $j\ge1$ there is a relation $B_*$ on $W^j$ such that for every
coordinatewise multiplication $\sigma$ by powers of $\rho$ the
ordered pairs outside $x=\sigma y$ partition into
$B_*,B_*^{\mathsf t},A_\sigma$. There are triples $(x,y,z)$
exhausting $A_\sigma$ on $(x,y)$ and $B_*$ on each of $(z,x),(z,y)$
once.
\end{lemma}
\begin{proof}
Give each $z$ an out-neighborhood $B_z$ and a permutation $\pi_z$
of it. Use triples $(x,\pi_z x,z)$. For the identity require that
the pairs $(x,\pi_z x)$ together with $B_*$ and its transpose
partition the off-diagonal pairs. For any requested $\sigma$ we
will be able to choose the permutations for the identity with
marked cycles realizing every nontrivial cycle of $\sigma^{-1}$
on the symbols, each within one neighborhood. Changing each marked
cycle into fixed points removes exactly the newly excluded pairs
and inserts precisely the required loops.

For one coordinate in odd characteristic divide the nonzero
elements into orbits of the sixth roots of unity. In each choose
$u$ and $v=\eta u$ for a primitive sixth root $\eta$.
The orbit is $\{\pm u,\pm v,\pm(u-v)\}$. Choose the differences
to span $W$ over the prime field. Indeed on each basis line over
$\F_{p^2}$ choose two differences independent over $\F_p$ from
different orbits. There is room since $p\ge5$, and the difference
can be any element of its orbit. Put $z+u,z+v$ in $B_z$ and
transpose them. The three pairs of differences give the asserted
coverage. Among the differences choose a prime-field basis.
In each line parallel to the first basis vector match consecutive
nonzero coordinates leaving coordinate zero, then repeat on the
remaining hyperplane with the next vector. This selects disjoint
transpositions leaving just zero. Relabel to identify them with
multiplication by $-1$.

In even characteristic we first give two finite schedules on
$3r+1$ symbols. Use three consecutive layers of length $r$ starting
at zero and $\infty=3r$. Each row below lists $B_z$ and its images
for $z=0,r,2r$ in turn. Translate within every layer by the same
residue modulo $r$, fixing $\infty$. At $\infty$ use the first
layer and shift by one.
\[
\begin{array}{c|l|l}
r&B_z&\pi_z(B_z)\text{ in order}\\\hline
5&2,6,7,8,12&12,8,2,6,7\\
 &1,6,11,12,15&6,11,15,1,12\\
 &1,2,7,11,12&12,1,11,7,2\\\hline
7&2,3,8,9,10,11,16&16,2,11,10,9,8,3\\
 &1,2,9,16,18,19,21&18,9,16,2,21,1,19\\
 &2,6,11,13,17,19,20&20,19,17,6,11,2,13
\end{array}
\]
Check the three pair lists give every off-diagonal pair once.
The translates of $(2,12,7)$ and $(2,9,16)$ respectively are
cycles covering all symbols except $\infty$. For size $64$ combine
three schedules of size $22$ sharing only $\infty$. Split all
edges between their three $21$-sets into triangles by a Latin
square. For each triangle choose a vertex $z$ and transpose the
two others as new neighbors in $B_z$. This adds exactly its six
directed pairs and keeps the marked cycles.

Now $\dim_{\F_4}W=f$ is odd and at least three. Partition the
nonzero vectors by subspaces of dimensions two or three over $\F_4$.
For dimensions two and three take the whole space. Otherwise split
off a two-space $E$ and identify the rest with $\F_{4^{f-2}}$.
Embed $E$ linearly in this field and use all graphs $x\mapsto ax$
on $E$, recursing on the remaining subspace. Each vector with first
coordinate nonzero belongs to exactly one graph. Take all affine
cosets of the resulting subspaces. Every pair of distinct points
is in exactly one coset by its difference. On cosets through zero
identify the marked cycles with those of $\rho^{-1}$ and the
remaining symbol with zero. Elsewhere use unmarked schedules.
Their neighborhoods and permutations combine by disjoint union.
Inverting every permutation transposes its pairs and supplies the
opposite cycles with the same neighborhoods.

For a product $X\times Y$ put
\[
 B_{(z,t)}=(B_z\times Y)\ \cup\ (\{z\}\times B_t).
\]
In the second part use the neighborhood permutation for $Y$.
In the first take the fiber at $x$ to that at $\pi_z x$ by a
bijection of $Y$ depending on $t$, forming a Latin square as
$t$ varies. The identity schedule follows by considering equal
and unequal first coordinates separately.
For a desired $\tau\times\nu$ the orders of both factors divide
the same prime $p_0=2$ or $3$. For a marked cycle
$x_0,\ldots,x_{p_0-1}$ of $\tau^{-1}$ in $\pi_z$, prescribe
\[
 (x_i,\nu^{-i}y)\longmapsto(x_{i+1},\nu^{-i-1}y)
 \quad\text{at }t=y
\]
for every $y$. At each step this prescribes a transversal of the
Latin square. Such a transversal extends by relabeling field
addition on $|Y|>2$ elements with the transversal
$(x,bx,(1+b)x)$ for $b\ne0,-1$. The choices for distinct steps
are independent. Over each fixed $x$ use the marked cycles of
$\nu^{-1}$ in the second part at $z=x$. This establishes the
inductive assertion and hence the lemma.
\end{proof}

\subsection{Unitary extensions}

\begin{proposition}\label{r1:unitary}
One may add all simple $\mathrm{PSU}_3(q)$ to the composition
factors in Proposition~\ref{r1:lineextension}.
\end{proposition}
\begin{proof}
Apply the joint reduction using Lemma~\ref{r1:unitarybasic}.
In a least failure the new simple group is $S=\mathrm{PSU}_3(q)$
and $L=S^d$ by Lemmas~\ref{kit:components} and~\ref{r1:unitarydata}.
If $3\mid|T|$ use Lemma~\ref{r1:unipotent} or the known simple case.
For $3\mid q$ the simple case is also known, so $K$ is even.
With $V=U^d$ put $P=N_G(V)$. Its kernel over $K$ is $B^d$ and
it maps onto $K$ by Sylow conjugacy. Fill $P$ separately and use
a multiplicity-three template over $P/V$, even since $K$ is even.
The nonempty subset construction in Lemma~\ref{r1:unipotent}
applies with $U/U_0$ in place of the linear translation group.
Indeed the center $U_0$ is characteristic, the quotient has ternary
dimension $2f\ge2$, and the remaining central shifts are free at
both ends of every exterior cell. Use Latin squares on these shifts.
The inside positions use complete mappings of $U$.

It remains to treat $q=p^f\equiv2,5\pmod9$, including $K=1$.
Here $p\equiv-1\pmod3$, $f$ is prime to six and for $p=2$
we have $f\ge5$. In the outer wreath product the image of $K$
is a complement to the diagonal $3$-group over its projection to
field powers and permutations. The complements are conjugate by
Schur--Zassenhaus. More explicitly, in additive notation the
diagonal parts form a cocycle $b(xy)=b(x)+x b(y)$ on the projected
group. Averaging $b(y)$ over $y$ is possible modulo three and gives
$u$ with $b(x)=u-xu$. Change frames accordingly. Each $k$ then
has a unique lift acting by the prescribed pure field powers and
permutation, by inner correction and triviality of the center of
$L$. These form a subgroup, so $G=S^d\rtimes K$ even if the
action has a kernel.

\paragraph{A first filling.}
Take $c=-1/2$ in odd characteristic and $c\in\F_4$ of trace one
over $\F_2$ otherwise. Use $h=h_c$ and $\rho$ as in
Lemma~\ref{r1:directed}. Use a template over $M^d\rtimes K$ by
Proposition~\ref{r1:lineextension}. Its order is divisible by six,
and the only possible new nonabelian factor from $M$ is
$\mathrm{PSL}_2(q)$. A fixed element $m\in M$ scales $U/U_0$
by $a=r^2/\bar r$ for the torus parameter $r$ and scales $U_0$
by $N(a)$. The first multiplier is faithful on $T$ since
$\gcd(q-2,q^2-1)=3$. In particular $a=1$ means $m\in U_0$.

Read every physical pair in increasing order. In a crossing coordinate
of a quotient over $k$ write the label in target coordinates as
\[
 h_c(x)\,m\,h_{F(c)}(y)^{-1},
\]
where $F$ is the field map from the source coordinate and $y$
is the transported source index. This is the actual right section
since $F(h_c(w))=h_{F(c)}(F(w))$. For fixed $k$, crossing subset,
crossing middle labels $m$ and full fixed labels on its complement,
we first cover just one graph $x=\sigma y$ in each crossing
coordinate, with $\sigma$ a power of $\rho$ possibly depending on
these data and the pair. With no crossings all labels will be covered.

Remove the pure $K$ vertex labels from a template triangle to align
the coordinates. In one such coordinate each vertex has a section
$h_i=h_{c_i}$ and root $\rho_i$, transported back from its own frame.
For a fixed edge $ij$ with $i<j$ use the list
\[
 h_i(x)m h_j(x)^{-1}\quad(a\ne1),\qquad
 h_i(\rho_i x)m h_j(x)^{-1}\quad(a=1).
\]
Each is of the form $D_e(w)m$ with $D_e(w)=u(w,eN(w))$,
$e+\bar e=-1$. Indeed the first coordinate before $m$ is
$(1-a)x$ or $(\rho_i-1)x$, and the second is a constant times
$N(x)$ by multiplication. In particular $e\ne0,-1$. Reversal
again gives a section times the inverse element. On restoring
frames the two constants are $c,F(c)$ and the exceptional root
is $\rho$ at the first end. Thus the assignment depends only on
the physical quotient, with $e$ independent of its $U_0$ part.
For each torus multiplier these $U_0$ translates partition all
fixed labels.

If just one edge is fixed use its prescribed shifts and $h_k(x)$
at the third vertex. If all cross use $h_i(x)$ at every vertex.
A single crossing is impossible by the point action. In both
constructions the crossing coordinates have the required graph
form since all multipliers of $x$ are powers of $\rho$.

If all are fixed, read $m_1m_2=m_3$ on the increasing pairs.
To obtain
\[
 D_e(w)m_1D_{e'}(v)m_2=D_g(w+av)m_3
\]
with $a$ the multiplier of $m_1$, put $av=\lambda w$.
The product law gives the equation
\[
 (e-g)+(e'-g)N(\lambda)-g\lambda-(1+g)\bar\lambda=0 .
\]
It takes values in the trace-zero line. For $e'=g$ this is a
nonconstant affine linear equation with $q$ solutions. Otherwise
complete the norm square with center $-\bar g/(e'-g)$.
There is one solution or there are $q+1$ by norm surjectivity.
In the singleton case the center is neither zero nor $-1$,
since $g\ne0$ and $e'-g=\bar g$ would give $e'=-1$.
Thus take $\lambda\notin\{0,-1\}$, exhausting all three sections.
Taking products over coordinates and restoring frames proves the
claimed first filling. In particular the fixed labels determine
their template labels uniquely by the section partition.

\paragraph{The remaining middle labels.}
Use Lemma~\ref{kit:orbit} on each orbit of nonempty crossing subsets.
Choose pure transports to the subsets from a base subset $I$ of
size $j$, with stabilizer $K_I$. Use Latin squares for the orbit
indices. At this point transport only the middle labels on crossings,
the full $B$ elements elsewhere and the $K$ component. The sections
$h$ will be applied last in the physical coordinates.
Take
\[
 R=\big((M^I\times B^{I^c})\rtimes K_I\big)/J^I ,
 \qquad J=\mathrm{SU}_2(q),
\]
and map $R$ to the image of its action by field maps and permutations
on the $j$ coordinates. This image is a subgroup of
$C_{2f}\wr\operatorname{Sym}(j)$ of order prime to three.
For odd $q$ and $j\ge2$ the kernel contains a product of $j$ cyclic
groups of even order $(q+1)/3$, so has a complete mapping.
Use Lemma~\ref{kit:schedule}, writing the role count as $2^e$.
Thus $e\le j$ at odd $q$.

Over each quotient of $R$ the crossing requirement leaves
$(q-1)^j$ cells with free $U_0^j$ coordinates at both ends.
The noncrossing coordinates are already specified. The plane
calculation above gives a seed for any three such cells over a
compatible triangle, by removing point-fixing lifts of the vertex
labels. Frame changes on endpoint shifts are invertible prime-field
linear maps followed by translations.

For each physical pair and $R$ quotient match the $2^e$ occurrences
across the three roles by their equal ordered frame pairs. Call
the resulting triples of occurrences slots. At odd $q$ divide
the cells equally among slots since $2^e\mid(q-1)^j$. Match the
assigned cells bijectively on each row and use Latin shifts.
Each middle label and ordered subset pair now has the same frame
pair in all three roles.

At even $q$ use every cell in every slot, matching arbitrarily
on each row, and include the Latin rows on orbit indices. With
the endpoint subsets fixed divide a cell into $2^e$ parts by sums
of $e$ binary linear readings at the two ends in dimension $n=fj$.
Give the parts bijectively to slots in the same way for all roles.
Require the two systems at each vertex to be jointly independent
after transport. Each endpoint system has at most $3\cdot2^e$
conflicts. A random $e$-space in the dual meets one fixed $e$-space
nontrivially with probability at most
$(2^e-1)^2/(2^n-1)$, by counting nonzero vectors.
The product of this bound with the conflict count is below one
for $j=1,e\le1$, for $j\ge2,e\le j$, and for $j\ge3,e=j+1$,
since $n\ge5j$. Choose systems successively.

For $j=2,e=3$ the last doubling in Lemma~\ref{kit:schedule}
comes from the kernel and has equal frames. Pair slots accordingly.
Use two common readings to distinguish the four slot pairs.
The same bound works with $24$ conflicts and numerator nine.
Within each part and each role separately use one more reading
per end to distinguish the two slots. Both have the same frames.
The new form has only two affected rows. In each avoid the span
of both coarse systems and the other new form if chosen, of
dimension at most five in dimension at least ten.
Now take the two incident systems as the first $2e$ coordinates
at each vertex. Each edge sum leaves $e$ free bits. Each pair
recovers the three groups of free bits as in Lemma~\ref{kit:trit}.
Latin completion on the other $n-2e$ coordinates exhausts exactly
the assigned part. This proves the same frame assertion at even $q$.

\paragraph{Restoring the indices.}
Compose each vertex frame on the left with its pure orbit transport,
giving a map $F_i$ of $W^j$ to the physical index spaces. The
transport on $ik$ is $F_iF_k^{-1}$. Both maps for each middle label
are identical across its three roles. The excluded graph in these
common coordinates has the form $x=\sigma y$ for coordinatewise
powers of $\rho$, since the frame maps only permute and apply field
powers to the multipliers. For each middle triangle apply
Lemma~\ref{r1:directed} for the excluded graph of the base in
increasing order, using $z$ at the apex. Map the indices through
the vertex frames and shift the middle point labels on the left
by the physical $h$ sections on the crossing coordinates.
The semidirect product applies the transported source section
automatically. For any fixed middle label the three roles exhaust
$A_\sigma,B_*,B_*^{\mathsf t}$ in the same frame, since the spoke
relation is independent of the graph excluded on the base.
This completes the missing pairs and the proof.
\end{proof}

\subsection{The small Ree groups}

\begin{lemma}\label{r1:reeinput}
For $q=3^{2a+1}\ge27$ let $S={}^2G_2(q)$. Its multiplier is
trivial and its automorphisms are inner times field powers.
In the doubly transitive action the point stabilizer is
$B=U\rtimes T$ where $U$ is Sylow of order $q^3$ and $T$ is
cyclic of order $q-1$. There is an involution $n$ exchanging the
two marked points and inverting $T$. The exterior consists of
free cells $UtnU$, $t\in T$, and every three have a seed.
There are three successive field coordinates on $U$ with addition
at each layer up to functions of earlier coordinates, on which
$T$ acts by nonzero scalars.
\end{lemma}
\begin{proof}
For the outer group and multiplier use
\cite[Table 5.1.A and Theorem 5.1.4]{kl}. The other facts are in
\cite[Section 2.2]{baarnhielm}. The order, the doubly transitive
action and the two-point stabilizer are Propositions 2.15 and 2.16
there. The elements of $U$ are written $S(a,b,c)$ with coordinates
in $\F_q$, and the product (2.36) is addition in each coordinate up
to functions of the earlier ones. The torus acts by nonzero scalars
in (2.39). The torus is diagonal and the additional generator is an
antidiagonal involution, which inverts it. For the cells use
\cite[Lemmas 19 and 21]{wilcox}, inverting the third cell to get
the cyclic convention.
\end{proof}

\begin{proposition}\label{r1:ree}
The result of Proposition~\ref{r1:unitary} remains true on adding
all simple small Ree groups.
\end{proposition}
\begin{proof}
First consider the simple group at four. Fill the solvable $B$
separately. Take all four faces, assigning to each pair the two
halves of the exterior torus parameters on its two occurrences.
Match the lists on each face arbitrarily and fill by seeds and
Latin shifts. At six, $|T|=2m$ with $m$ odd. Write each parameter
as a bit and a residue modulo $m$. Inversion preserves each
exterior cell since $n$ inverts $T$.

On the six points take four cyclically ordered triangles
\[
 012,\quad034,\quad153,\quad245 .
\]
Their pairs are the cross pairs between the three parts
$05,14,23$. Add the six triangles consisting of one whole part
and a member of the next part cyclically. Every pair occurs twice.
Assign opposite parameter bits to its two uses. The bits on the
first four triangles may be chosen freely. Expand each triangle
into $m$ copies indexed by $r$ modulo $m$. In the first four
give a directed edge leaving $i$ residue $c_i r$, choosing signs
$c_i$ so the two predecessors of any vertex have opposite signs.
The predecessor pairs at $0,\ldots,5$ are $24,03,15,05,23,14$,
forming the cycle $(2,4,1,5,0,3)$. In the other six triangles
use residue $r$ on each edge. Thus every exterior parameter is
used once on every pair. Take a seed for each triangle and use
a Latin square of vertex shifts in $U$.

We specify a transversal of $|U|$ rows in each of the first four
triangles at every $r$ and remove it. For each $r$ and common
transversal index $x\in U$ regroup the twelve removed edges in
pairs with common destination $j$. Write them as
$a_i t n b_j^{-1}$ and $a_k t' n b_j^{-1}$, arranging the same
$b_j$ at the two occurrences. Their quotient is
$a_i t(t')^{-1}a_k^{-1}$ on the predecessor pair. This closes
a triangle with both former edges retained. Its torus residue runs
through all values since $\pm2$ is a unit modulo $m$.
Choose the differences of the incoming bits at destinations
$0,\ldots,5$ to be $0,0,0,0,0,1$, respectively. These choices
involve disjoint edge occurrences.

To achieve this, choose $b_j(x)$ by multiplying the three successive
field coordinates of $x$ by nonzero scalars depending on $j$ and
$r$. Every vertex of each directed triangle has just one incoming
edge. Thus the vertex shift realizing $b_j(x)$ is $b_j(x)$ times
a fixed element, and $a_i$ is likewise $b_i(x)$ times a fixed
element. In each layer the new $U$ component on the predecessor
pair has coefficient
$\lambda_i-\chi_t\lambda_k$ on the current coordinate, plus a
function of earlier coordinates. Here $\chi_t$ denotes the nonzero
scalar for the action of $t(t')^{-1}$ in that layer. Choose the
six nonzero scalars successively, avoiding one forbidden ratio per
incident predecessor pair. Degree two and $q\ge27$ suffice.
The triangular map is now bijective, so each new inside coset is
exhausted once. Each vertex shift is itself a permutation of $x$.
The required transversal therefore extends to a Latin square by
independently relabeling the three projections of the transversal
$(x,x,2x)$ of the additive coordinate space.

The remaining inside rows are as follows. A token $ijk$ gives
the increasing pair $ij$ and bit $k$.
\[
\begin{array}{lll@{\qquad}lll}
011&120&021&010&131&031\\
040&451&051&020&241&041\\
130&340&140&121&250&151\\
231&350&251&341&450&351
\end{array}
\]
Each horizontal group of three is a triangle of even bit sum.
Together with $240,030,150,050,230,141$ from the regrouping,
the tokens give every pair and bit once. Lift these eight bit rows
through the odd normal subgroup of index two in $B$ by Hall--Paige.
This completes the simple six-point input.

Now apply Propositions~\ref{red:paired} and~\ref{red:residual}.
In a least failure the new $S$ gives $L=S^d$. Put $V=U^d$ and
$P=N_G(V)$. This maps onto $K$ by Sylow conjugacy with kernel
$B^d$. Both $P$ and $P/V$ have only cyclic or Suzuki composition
factors. The first has order divisible by six and the second is
even. Fill $P$ at five and eight, and take a multiplicity-three
template over $P/V$ for the rest.

As in Lemma~\ref{r1:unipotent}, attach the cells $V r n_I V$ for
all nonempty subsets $I$ to each representative $r$ in $P$ of
a template quotient, with $I$ indexed at the source. Removing
vertex lifts in $P$ permutes the subsets and leaves products of
inside $U$ and exterior cells with possibly adjusted torus values.
Match the three lists by the same transported subset. For each
pair, template quotient and original subset choose a single
exterior coordinate for its three occurrences. Use two endpoint
readings on $U/\Phi(U)$, where $\Phi(U)$ is the Frattini subgroup.
This quotient is characteristic and its dimension is at least
$2a+1\ge3$ since the first field parameter is additive and onto.
Transport is therefore invertible linear up to translation on
the quotient. Apply Lemma~\ref{kit:trit} as in the characteristic
three case, with Latin completion on the remaining exterior shifts
and complete mappings on the inside coordinates. This also works
for $d=1$, $K=1$ and finishes the proof.
\end{proof}

\section{Alternating factors}\label{alt:section}

We add all alternating composition factors to the class of
Proposition~\ref{r1:ree}. The cases $A_5,A_6$ occur already on
the projective line. We give the four and six point constructions
for the other simple groups and the five and eight point
constructions for the sections of Proposition~\ref{red:residual}.
The latter include a single simple group and its double cover.
For seven to thirteen letters we mark triples of letters and use
finite lists, which are checked by computer. For fourteen letters or
more we mark six letters. A counting argument then gives the lists for
eighteen letters or more, and the four degrees between are treated
one at a time.

\begin{lemma}\label{alt:structure}
For $n\ge7$, $\operatorname{Aut}(A_n)=S_n$ and the $2$-part of
the Schur multiplier has order two.
\end{lemma}
\begin{proof}
For the automorphisms see \cite[Theorem 2.3]{wilson}. Schur
\cite{schur} proved that the multiplier has order six at degree
seven and order two at every larger degree.
\end{proof}

Thus for a new distinguished factor $S=A_n$, the group $L$
is generated by commuting perfect lifts, each either simple or a
double cover, with $|Z|\le2$ by cyclicity. We use the following
convention. A fixed odd involution on the alphabet represents
the outer automorphism. Prescribing one at each component in a
common numbering gives representatives of field-free transports
by permutations of factors and conjugation by this involution.
They form a complement to the inner actions. By
Lemma~\ref{kit:components} we can lift each $k\in K$ to $p_k$
with the chosen action. Multiplication errors lie in $Z$.
For a base pattern stabilized by a subgroup of $K$ one can use
different such choices on its different orbits of coordinates.

\subsection{Degrees seven to thirteen}

Mark the $k=\lfloor n/3\rfloor$ consecutive triples of letters
starting at zero. A permutation has position $t$ if it maps
exactly $t$ marked triples onto marked triples as sets. Write
$H=(S_3\wr S_k\times S_{n-3k})\cap A_n$ for the stabilizer of
the collection, with the wreath product acting on the triples.
This is the full position $t=k$.

\begin{lemma}[Finite cell lists]\label{alt:lists}
On $b$ letters with the same marking, $4\le b\le13$, let $Y_b$
be the even permutations of position zero and $V$ the product of
the cyclic rotations of the marked triples. There is a list of
seeds exhausting the $V$ double cosets in $Y_b$ once at each
position. For $b\ge6$ there is a partition of the cells into two
equal halves preserved by inversion and by multiplication at either
end by $z=(01)(34)$. Each of the eight prescriptions of a half
at each position admits such a list exhausting the prescribed
halves. At $6\le b\le9$ a split with these properties can be taken
invariant also under conjugation by $(01)$.
\end{lemma}
\begin{proof}
A nontrivial intersection of the two endpoint groups would have
a three-cycle on a marked triple at both ends. Thus all cells
have $9^k$ elements, here $k=\lfloor b/3\rfloor$. Inclusion-exclusion
on whole matches gives
\[
 |Y_b|=\frac12\sum_{i=0}^k(-6)^i\binom ki^2 i!(b-3i)! .
\]
Indeed choose the matched blocks on both sides, their matching
and their internal permutations. Transposing within a marked
source triple interchanges the two signs. The successive numbers
of cells are
\[
 1,\ 6,\ 4,\ 28,\ 232,\ 224,\ 2312,\ 25936,\ 33984,\ 448960 .
\]
The first two numbers here refer to the single marked triple.
The finite checks use permutations in image order. For each
representative $x$ check bijectivity, even sign, no whole match,
and distinct cells up to the count just given. At small degrees
one can equally enumerate the two-sided orbits directly.
At larger degrees rotate each source triple to minimize the word
of target block numbers lexicographically, giving the tail a
separate number. The rotation is unique since no word is constant.
Then rotate each target triple so its first occurrence has offset
zero, leaving the tail letters alone. This normal form is unchanged
by either action and reached by them, so identifies the cell.

Check the two half sizes and the stated invariances, using a
separate split for the extra conjugation when necessary.
Each witness row $(x,h,y)$ prescribes $xh,y,xhy$, $h\in V$.
Check all three cell projections exhaust their specified parts
without duplication. Invert the last entry to obtain cyclic seeds.
Number the eight masks by their bits in order of positions, low
bit first. Combining the constant masks gives the full list.
For $b=4,5$ only a full list is required. The packed lists at
$b=10,\ldots,13$ use one even permutation per cell, encoded by
its zero-based lexicographic rank divided by two rounded down.
Exactly one choice of the last two images is even. After the
membership bits each list is sorted by first projection, so
only the right index within its half and the rotation index are
needed. The latter uses base-three digits, most significant first,
giving the successive left rotations of the marked triples.
Recompute the product projection. The cell counts and all these
tests are checked by the accompanying verification programs.
\end{proof}

\begin{lemma}\label{alt:smallsimple}
The groups $A_n$ for $7\le n\le13$ have the four required fillings.
\end{lemma}
\begin{proof}
The full position $H$ is solvable of order divisible by twelve.
In position zero at four and six use all faces or the two pentagons.
Give the two occurrences of each pair opposite halves of the cell
set. Fill by Lemma~\ref{alt:lists} and Latin vertex shifts.
At five use all ten triangles with the full list. At eight develop
the following eight supports by translations modulo seven fixing
$\infty$:
\[
 012,\ 012,\ 015,\ 015,\ 024,\ 03\infty,\ 03\infty,\ 03\infty .
\]
Each pair occurs six times, by the three cyclic distances and the
pairs at infinity. Give three occurrences to each half.
Thus at five and eight each pair and cell occurs three times.
Use Lemma~\ref{kit:trit} on the free rotations. Choose the forms
on the first two marked triples, uniformly within the prescribed
half or full list per support occurrence. Each has just three
constraints since the neighboring incidence group on a triangle
is determined by the support and prescription.

For $0<t<k$ choose the matched $t$-subsets at the ends and a
bijection with internal permutations in $T_t=S_3\wr S_t$,
ordering the blocks of each subset increasingly. The remaining
alphabet has size $b=n-3t$. If $b=3$ a further match is forced,
so this position is absent. Otherwise $b\ge4$. At each end choose
a transporter in $H$ from the standard subset, correcting parity
by $(01)$ on a residual triple when needed. On the standard subset
embed $T_t$ in $A_n$ by correcting its total sign with the same
residual transposition. This is a homomorphism. After removing
the vertex transporters and lifts of compatible $T_t$ point labels
the remaining sets are $Y_b$. Indeed the parity is now even, the
matching is removed and the changes on the residual alphabet
preserve its marking. Use the full lists and Latin shifts there.

For $t\ge2$ take a template on $T_t$, of order divisible by twelve,
with independent Latin indices on the subsets. For $t=1$ and
$k=2,4$ use $S_3\times C_k$ with common translations for the
subset indices. For $t=1,k=3$ use $S_3$ with Latin indices except
at six points. There use $S_3\times C_2$ with Latin indices and
the bit quotient specifying a half of $Y_b$, $b=6,7,8$.
The corrections of given relative parity differ at most by
simultaneous $(01)$ at both ends. Conjugation invariance ensures
the half is a prescription on the physical edge independently of
which corrections were used. Each required half occurs once.
\end{proof}

\begin{lemma}[Lifting free rotation lists]\label{alt:sign}
Suppose a single list of Lemma~\ref{alt:lists} in degree at least
six, or a full list at degree five, is to be filled in a double
cover. In degree five regard the alphabet as part of a larger
even permutation group. One may also prescribe one third per cell
in degree at least six as in Lemma~\ref{alt:smallsimple}.
In either case the full preimages of the prescribed sets have
a filling.
\end{lemma}
\begin{proof}
Take two copies of the seed list, shifting one vertex of the second
by $z=(01)(34)$. This preserves the required sets and normalizes
$V$, acting by negation on the first two rotation coordinates
when present. At degree five it preserves the marking. A shift
at one end fixes no $V$ cell, since otherwise the involution
would act trivially on an odd set of labels as a set, impossible
for its fixed-point-free multiplication action. Apply the Latin
shifts or ternary restrictions on both lists with the same parts
assigned in physical coordinates. The independence conditions are
unchanged by negation and translations.

Lift each original seed with product one and use the same chosen
lift of $z$ at the shifted vertex. Lift the $V$ shifts by their
unique odd copy. Join rows across copies at equal projected labels.
At seed level the matchings by equality of cells are the identity
opposite the shift and fixed-point-free involutions on the two
incident sides. Each component of the expanded graph projects
onto a seed component with constant fiber size there, since every
matched pair of seed rows covers exactly the same set on that edge,
inducing a bijection. There are evenly many first-copy seed rows
in the component by following the identity and one involution.
The expanded edge count is therefore even.

Record on each matched edge the bit by which the two original
lifts differ. On the opposite side it vanishes. On either incident
side it is constant over each cell, because the seed defines a
section equivariant for both odd rotation groups by freeness,
and the lift of $z$ normalizes the odd lift. For two seed indices
exchanged by the involution the two discrepancy bits sum to the
bit of the square of the lift of $z$, by transporting the section
twice at the same end. This bit is unchanged by inversion.
The two incident sides contribute the same number of such pairs
with the same fiber multiplicity. The total discrepancy in each
component is zero. To obtain opposite lifts require changes summing
on each edge to one plus its discrepancy. The prescribed edge sums
total zero. Start with any such changes and flip both ends along
paths pairing rows of odd sum as in Lemma~\ref{red:parity}.
The corrected lifts have product one and exhaust both signs.
\end{proof}

\begin{proposition}\label{alt:small}
One may add the factors $A_n$, $7\le n\le13$, to
Proposition~\ref{r1:ree}.
\end{proposition}
\begin{proof}
By Lemma~\ref{alt:smallsimple} and the two reductions it remains
to give $F_5,F_8$ in a residual group with new factor $A_n$.
Work first modulo $Z$. Use the actual permutations between
component alphabets, including the chosen outer representatives.
A tuple of positions $t$ at the target is carried to the source
by the inverse permutation of components upon reversal. Strip the
orbit transports of Lemma~\ref{kit:orbit}, choosing them to preserve
the marking. In the base pattern choose a standard $t$-subset at
each partial position $0<t<k$. Use the even transporters from
Lemma~\ref{alt:smallsimple} for its alternatives. The actual
permutation recovers both subsets, so the secondary endpoint
decomposition is disjoint. Restore them by independent Latin
squares.

In the base stabilizer $K_T$ choose the lifts of odd transports
to use the first transposition on the residual alphabet at a
partial position and on the whole alphabet otherwise. These
preserve the standard subsets, normalize the rotations at zero
positions and act trivially on the matched letters in partial
positions. Take $H$ on every full position, the parity-corrected
$T_t$ on every partial position and the identity on zero positions.
Together with $K_T$ these form the auxiliary group modulo $Z$.
Indeed the chosen transports normalize these products and their
multiplication defects vanish modulo $Z$.

Use also $C_m$ for the orbit of size $m$. The order is even when
$K$ is even and has a factor three if there is any positive position.
The auxiliary group has only previously allowed factors. Use
multiplicity one when all positions are positive, and three in the
presence of a zero if $K$ is even. At $K=1$ the sole positive
position uses the same rule at multiplicity one. A sole zero uses
the supports at five and eight from Lemma~\ref{alt:smallsimple}.

Remove lifts of the auxiliary vertex labels. Every full position
becomes the identity and every partial one gives $Y_{n-3t}$.
Indeed the action of the parity-corrected permutation on its
matched letters is prescribed, leaving exactly an even residual
permutation with no further match. The intervening corrections
preserve the residual marking. A zero position gives $Y_n$.
Use the full lists in all residual alphabets. At multiplicity
three choose one zero position per physical pair and auxiliary
quotient, at the target, for all three occurrences. Divide its
rotation cells by one ternary sum. The forms are independent of
the actual cells and secondary indices. They transform by signs
and permutations on the first two rotation coordinates, or move
to another component, so each form has at most three forbidden
directions as in Lemma~\ref{kit:trit}. Use that lemma on the
whole product of the zero-position shifts. If two restrictions
fall in different components they are already independent.
Restore the vertex labels and both sets of indices. This gives
each prescribed quotient once modulo $Z$.

If the central involution survives in a zero position or a partial
position with residual degree at least five, apply
Lemma~\ref{alt:sign} there. For a zero position do this on the
product of zero-position lists with $z$ acting in just that
coordinate. On the two incident sides it still induces fixed-point-free
involutions on the tuples of cells. The third prescribed on an
edge is the same on both copies, even if different coordinates
are restricted on different edges. Thus the graph and equivariant
section argument applies to that product. For a partial position
the free list there needs no restriction to thirds. In the other
factors choose product-one lifts of the same rows in both copies.
The selected factor supplies both signs in the commuting product.

For $n=7,8$ in a partial position there is also the following
way to supply the central involution. The two subset indices
use Latin squares $(a,b,a+b)$ and $(a,b,a+b+1)$ modulo two,
with an $S_3$ template at five and eight. Use the same even
transporters, the same residual row and the same lifts in both
copies. Matching equal projected labels on $12$ and returning
on $13$ changes $b$ by one. As in Proposition~\ref{r1:binary},
the component has an even edge count and the identical lifts
admit the parity correction.

If only full positions supply $Z$, retain their full preimages
in the corresponding perfect factors along with the chosen lifts
of $K_T$ in the auxiliary group. This is closed since multiplication
errors lie in $Z$. Let it act through $K_T$ on the partial matching
groups. The other factor lifts are centerless and meet the retained
group trivially. Thus the actual central signs are counted already
in the template, with the same multiplicity rule.

It remains possible that a four-letter residual alphabet supplies
the sign and no other nonfull position can do so. If there is a
zero or another nonfull position whose factor lift is simple,
note that conjugation by $G$ is transitive on the $d$ factors of
$L/Z$. Their perfect lifts are therefore isomorphic. Consequently
if any factor supplies the central involution then all of them
do. We are reduced to full positions and four-letter residual
alphabets alone. Retain the full preimage $R$ in $G$ of the base
auxiliary group. On the four letters $Y_4$ is the single double
coset of $V=\langle(012)\rangle$ represented by $s=(01)(23)$.
Take the product of these $V,s$ over the four-letter alphabets.
The auxiliary group normalizes $V$ modulo $Z$ and $s$ normalizes
that group, since it commutes with the residual $(01)$ and is
unchanged under component permutations. The three cells indexed by
$s,s,s^{-1}$ have a seed by Lemma~\ref{alt:lists}. Lift as in
Lemma~\ref{kit:odd}. The cells $VrsV$, $r\in R$, exhaust the
base sector disjointly by the free coordinates and the two lifts
of each auxiliary index. Apply Lemmas~\ref{kit:twist}
and~\ref{kit:matching} with a template over $R\times C_m$,
whose order is divisible by six. This supplies both signs.
\end{proof}

\subsection{Marking six letters}\label{alt:sixletters}

For $n\ge14$ mark a set $\Lambda$ of six letters. Put
$t=|\Lambda\cap g\Lambda|$, $V=A_6$ on $\Lambda$, and
$N=A_{n-6}$ fixing $\Lambda$ pointwise. Treat as one set $X$
the positions $t\le2$ at $n=14,15$, $t\le1$ at $n=16,17$,
and $t=0$ thereafter. The two endpoint $V$ actions on $X$ are
free, since an even permutation on at most two letters is trivial.

\begin{lemma}\label{alt:positive}
For each position outside $X$ in $A_n$ there are fillings at
four, five, six and eight.
\end{lemma}
\begin{proof}
The prescribed bijection between two $t$-subsets of $\Lambda$
defines one $N$ double coset. In the symmetric group this follows
by reordering the unused letters at both ends. If both adjusting
permutations are odd correct them by a common transposition on two
letters off the union of the two marked sets. There are at least
two such letters. The setwise stabilizer induces the full symmetric
group on $\Lambda$ and normalizes $N$, giving equal cell sizes.

Place three marked lists in a common alphabet sharing the same
$t$ letters with prescribed compatible identifications, otherwise
disjoint. This uses $18-2t\le n$ letters. Extend each list to an
even permutation by correcting parity on unmarked letters. The
vertex quotients give a seed. Fill by Lemma~\ref{kit:matching},
since $N$ has a complete mapping. With $l=\binom6t$ use a template
on $S_t\times C_l$ and all common translations of the cyclic
point labels. The subset indices and the compatible bijections
are then exhausted exactly once. The group orders for $t=1,\ldots,6$
are $6,30,120,360,720,720$. Their only nonabelian factors are
$A_5,A_6$. The only missing admissibilities are at six for $t=1,2$.

For $t=1$ develop $014,027$ modulo thirteen, a Steiner triple
system by the six unsigned differences. Delete one point and
group the rest by the six pairs through it. Inflate each remaining
point by three using a Latin square on each remaining block.
The six groups of size six now cover each cross pair once.
Use groups as physical points and entries as singleton subsets.

For $t=2$ take the two pentagons and assign the two bijections
between ordered two-sets once each on every physical pair.
On every triangle use a Latin square of order fifteen on the
two-subsets. At each vertex use its symbol on one edge and a
fixed permutation taking each subset to a disjoint subset on the
other. Such a permutation exists by regular bipartite matching.
All subset pairs occur. The incident subsets at each vertex are
disjoint, so realize any three prescribed bijections by separate
letters for the three overlaps, then private letters. This uses
twelve letters. Apply the same matching lemma.
\end{proof}

\begin{lemma}\label{alt:large}
For $n\ge18$ there is a list of seeds exhausting the $V$ double
cosets in $X$ once per position.
\end{lemma}
\begin{proof}
Let $H$ stabilize $\Lambda$ setwise. The disjoint position is one
$H$ double coset. Choose a seed using three disjoint lists and
shift its vertices by $H$. Modulo $V$ the vertex choices are
$Q=H/V\cong S_{n-6}$. On any edge two choices of the pair give
the same $V$ cell precisely when they differ by right multiplication
by the image in $Q\times Q$ of its edge stabilizer. Indeed equality
of the original labels is the stabilizer condition, and equality
of cells also permits left multiplication at the two ends by $V$.

Before projection the stabilizer consists of permutations of three
blocks of sizes $6,6,n-12$ with even total parity. Each projection
remembers the other six-block and the remainder, with image
$B=S_6\times S_{n-12}$. Elements acting at that end alone form
$D=A_6$ on the other six-block. Modulo the two copies of $D$ the
stabilizer is the graph of an isomorphism between the two copies
of $J=C_2\times S_{n-12}$, since the omitted sign is determined.
This group has a complete mapping by its noncyclic Sylow
$2$-subgroups.

At each vertex choose simultaneous representatives for the left
cosets of the two incident copies of $D$ by the transversal argument
of Lemma~\ref{kit:matching}. Each incident edge partitions them into
$r=[Q:B]$ batches according to $B$ cosets. Within each batch
choose an origin and index by $J$. On edge $31$ for each pair of
batches take bijective lists $x,y$ of $J$ with $yx^{-1}$ also
bijective, identifying the copies by the graph isomorphism.
This ratio is exactly the invariant modulo simultaneous right
multiplication. Thus every cell occurs once and the list is an
$r$-regular bipartite graph on the representative sets. Assign its
$r$ perfect matchings to simultaneous representatives of the two
$B$ coset partitions at vertex two, one per matching. On $12,23$
each batch there sees all representatives at the other end once,
exhausting those cells too. Lift the vertex choices to $H$.
\end{proof}

\subsection{Four intermediate degrees}

\begin{lemma}\label{alt:bridge}
The conclusion of Lemma~\ref{alt:large} holds also for
$14\le n\le17$ with $X$ as defined in Section~\ref{alt:sixletters}.
\end{lemma}
\begin{proof}
We construct a list on a single triangle with vertices $0,1,2$.
Write $m=n-6$. On the unmarked letters a permutation induces a
partial bijection of rank $r=m-6+t$, between its source and target
subsets. For a fixed partial bijection the two symmetric endpoint
actions on the six marked letters are transitive, with simultaneous
stabilizer $S_t$. Restricting to even permutations therefore gives
two $V$ cells if $t=0,1$, and one if $t=2$. Indeed the endpoint
signs must agree and a simultaneous odd pair occurs in the stabilizer
exactly when $t=2$. Call a reservation of one bijection a paired
slot in the first case and a single slot in the second.

Embed three copies of the $m$ unmarked letters into one $n$-letter
alphabet. When the incident subsets are disjoint at each vertex
identify only the prescribed pairs, requiring $3m-\sum r\le n$.
For one letter common to all three require each incident intersection
to be exactly its specified letter and each bijection to match
the specified letters. The required union size increases by one.
In both cases extend each injection to an even bijection and take
the quotients of the maps from the common alphabet to the local
ones. This gives a seed.

A common odd relabeling followed by a local marked transposition
at each vertex toggles all paired cells. Thus an all-paired row
gives both rows needed. With one paired side reserve two distinct
bijections on each single side and choose the toggle separately
to realize both cells on the paired side. With two paired sides
reserve two bijections of equal parity in fixed endpoint orders on
the single side. We use this only with disjoint incident subsets.
Changing the single bijection is then an even permutation on its
unmarked endpoint subset at one vertex. On the incident paired
side it pushes across as an even permutation of marked letters,
leaving that cell unchanged. Toggle both paired cells together.

The counts below are per edge and per ordered pair of endpoint
subsets. A Latin layer on $a$ symbols is the array $(x,y,x+y)$
modulo $a$. An equal-color layer uses one such array separately
on each color class. A vertex symbol can have different bijective
readings at its two incidences. An edge with $d$ slots per subset
pair on $a$ subsets gives $da$ perfect matchings by cyclic shifts.
Allocating a matching to a symbol at the third vertex uses each
subset once at both ends. The choices at these ends can then be
made independently. All finite matching tests below use copies
as distinct vertices. Check the proposed mates form a bijection
and satisfy every specified incidence.

\paragraph{Degree fourteen.}
Here $m=8$. Types $A,X_1,B$ use subsets of sizes $2,3,4$, numbering
$28,56,70$, with $2,6$ paired slots and $24$ single slots respectively.
Use complementary readings of the four-subsets at each vertex.
Take a complement-closed set $P$ of $28$ four-subsets given by masks
\[
 58,53,86,46,101,114,113,77,83,57,99,116,15,27
\]
and their complements on eight bits, the least significant bit
representing letter zero. Check the $28$ two-subsets match bijectively
to disjoint members of $P$.

For each choice of one small edge $A$ or $X_1$ the other two are
$B$. All incident subsets are disjoint, and the sum of ranks is at
least ten. Allocate the $56$ matchings of $A$ and $336$ of $X_1$
to the opposite $B$ symbol $T$. For $T\in P$ use one $A$ and five
$X_1$. For fourteen further $T$ use two $A$ and four $X_1$.
For the rest use five $X_1$. At either end of the small edge we
want four copies of each $B$ symbol and a fifth if both it and
$T$ lie in $P$. For five $X_1$ use all five disjoint four-subsets
once per three-subset, giving four copies of each four-subset.
For the extra $A$ use the matching to $P$. With four $X_1$ and
two $A$, match three-subsets bijectively to two copies of contained
two-subsets by regularity. Omit one disjoint four-subset at every
three-subset and give it to the corresponding copy of its two-subset.

Doubling the paired side and counting the two mixed placements uses
$16$ single slots per $B$ pair, or $20$ on $P\times P$.
Supply the remaining eight or four by four Latin layers and four
more omitting a common subsquare on $P$. For that subsquare start
the first $28$ rows with a Latin square on $P$ beside $28$ cyclic
rows on the other $42$ symbols. Complete the rectangle by perfect
matchings of the regular graph of missing symbols at columns.
The pure $B$ rows pass the same union test.

\paragraph{Degree fifteen.}
Here $m=9$. Types $A,X_1,B$ have ranks $3,4,5$, with $84,126,126$
subsets and $6,24$ paired slots and $120$ single slots respectively.
For $X_1$ read the four-subsets in lexicographic order on one side
and in an order of disjoint partners on the other. Give both readings
color equal to the zero-based index modulo three. At a $B$ incidence
give its complementary four-subset the color used at the other
$X_1$ incidence of the same vertex. Thus a disjoint $X_1,B$ pair
agrees in color. Reversing the $X_1$ pairing gives a distinguished
matching of disjoint complementary four-subsets of the same color
at the two $B$ incidences.

Use one $A$, one $X_1$ and one $B$. For each placement of $A$
give three of its six paired slots to each order of the others.
The opposite vertex reads $T$ on $X_1$ and its complement on $B$.
Assign the $3\cdot84$ matchings to the $126$ symbols $T$, two each.
At each end of $A$ distribute the two copies of every three-subset
to one copy of each four-subset plus a second if its color is the
successor of the color of $T$ modulo three. Require disjointness
at the $X_1$ end and containment at the $B$ end. The finite test
finds one disjoint partner ordering for which all twelve matchings
exist, using both readings, both requirements and all three extra
colors. The ranks sum to twelve and the union size is fifteen.

An $X_1$ pair has now used two paired slots for equal colors and
three otherwise. The two placements exchange the ends defining
$T$, and the two successor tests contribute once precisely for
different colors. Complete with $21$ Latin layers and one equal-color
layer. A $B$ pair has used four single slots for equal colors and
six otherwise, needed in pairs of equal parity.

For the pure $B$ rows take five disjoint perfect matchings on the
degree-five bipartite graph of disjoint complementary four-subsets,
starting with the distinguished matching numbered zero. Each five-subset
then sees each of its possible common letters exactly once. For
every triple of matching numbers used, take a Latin layer on its
$126$ symbols. Use four Latin layers on the five numbers themselves,
two copies of each of
\[
 111,\quad222,\quad333,\quad444,\quad123,\quad234,\quad341
\]
and two copies of $000$ using only equal-color layers on the symbols
for these last two copies. Thus per pair of five-subsets there are
$100+14=114$ assignments plus two at equal colors. These rows
have one common letter with union size $27-15+1=13$.

Number the possible common letters by the matching numbers at
each end. Assign distinct permutations of five letters to these
slots by matching each prescribed pair $(i,j)$ to a permutation
taking $i$ to $j$. Check for each edge projection and both color
cases that four copies of every pair, two copies of the seven
displayed projections and, at equal colors, two copies of $(0,0)$,
together with the reservations below, match the $120$ permutations.
The reservations are two slots of each parity plus two extra even
ones for different colors. Relabeling may interchange parity names,
which preserves the required pairing. This supplies the mixed rows.

\paragraph{Degree sixteen.}
Here $m=10$. Types $A,B$ have ranks four and five with $210,252$
subsets and $24,120$ paired slots. Use complementary readings at
$B$, both colored by the index of the first reading in lexicographic
order modulo three starting at zero. For each placement of $A$
take the two other sides $B$ and distribute the $24\cdot210$
matchings over the $252$ opposite symbols $T$, twenty each.
For eighteen copies of each four-subset use each disjoint five-subset
three times, giving fifteen copies of each five-subset. Assign
the other two copies per four-subset to one copy of each five-subset
plus another if its color differs from that of $T$. Check these
six disjointness matchings for either reading and each color of $T$.
Thus each $B$ pair uses $32$ paired slots at equal colors and $34$
otherwise. Complete by $86$ Latin layers and two equal-color layers.
All incident subsets are disjoint and the union size is at most
$30-14=16$.

\paragraph{Degree seventeen.}
Here $m=11$. Types $A,B$ have ranks five and six with $462$
subsets each and $120,720$ paired slots. Take every placement of
$A,A,B$ with $60$ Latin layers of order $462$. At the ends of
$B$ use complementary readings and at the third vertex pair disjoint
five-subsets by regular matching. The union size is $33-16=17$.
This exhausts $A$, leaving $660$ uses per $B$ pair.

Pair six-subsets meeting in one letter by six perfect matchings
of the degree-six graph. Each common letter occurs at one matching
number. Take $18$ Latin layers on the six numbers and add
$(i,i,i),(i,i+1,i+2)$ for $i$ modulo six. For every triple take
a Latin layer on the $462$ symbols. The twelve extra triples have
distinct projections in each two positions. This gives $660$ uses
with each pair of common letters used at most $19$ times. One may
assign twenty distinct bijections simultaneously to every ordered
letter pair without duplication. The bipartite incidence graph
between ordered pairs and bijections has degrees $120$ and six,
so cloning the pairs twenty times gives a regular graph. Retain
the required assignments and give the remaining sixty bijections
to the mixed rows. The pure rows have union size $33-18+1=16$.
This finishes all four constructions.
\end{proof}

\subsection{Filling the free six-letter lists}

\begin{lemma}\label{alt:fill}
For $n\ge14$ the set $X$ has fillings at four, five, six and
eight. Its full preimage in the double cover has fillings at five
and eight.
\end{lemma}
\begin{proof}
Use Lemma~\ref{alt:large} or~\ref{alt:bridge}. Any $U\le V$
refines the list to $U$ double cosets by a Latin square on
representatives of $U\backslash V$ at the vertices. Both endpoint
coordinates are free. At four and six take $U$ a Klein four and
use the four faces or the two pentagons. At five take $U$ generated
by two disjoint three-cycles and use all ten triangles. Put the
refined list on each support and use the binary or ternary reading
rule of Lemma~\ref{kit:trit}, since each pair occurs twice or
three times respectively.

At eight use the sixfold supports of Lemma~\ref{alt:smallsimple}.
Use $U$ of order $36$ generated by $(123),(456)$ and
$(14)(25)(36)(12)$ on the six letters numbered from one.
It is $\F_3^2\rtimes C_4$. In coordinates $(x,s)$ right
multiplication adds a constant to $s$ and translates $x$ by a
vector depending on $s$. We divide each $U$ cell first in two,
then each half in three.

At a vertex form a graph on its neighbors, joining two whenever
they occur together with that vertex. At zero mark $\{1,3,4\}$
and translate these marks at each other finite vertex. At infinity
mark just zero. The marked set is independent. At zero the only
edges on unmarked neighbors are $56,25$. At infinity the graph
before removing the mark is the cycle of step three. Thus the
unmarked graph is a forest at every vertex.

Fix a reference per physical pair and $V$ cell, and separate
endpoint representatives for the $U$ cosets. In each row of
the $V$ list an endpoint coordinate is the vertex shift times
a fixed right multiplier. Thus the two incident endpoint cosets
determine one another bijectively, independently of the other
vertices. Relative to the subcell origins the $U$ coordinates
change by right multiplication by constants determined by the
seed row and the vertex coset.

On the two binary digits of $s$ use the low bit at marked neighbors,
and the high bit or the sum of both bits at unmarked ones.
Choose the reading per incidence, $V$ cell and own endpoint coset.
Addition of a constant modulo four is affine on the two digits,
fixing the low direction and permuting the other two.
Along an edge of the neighbor graph the pairing of $V$ cells
is bijective by the seed list and the pairing of endpoint cosets
is bijective as just proved. Use identical cyclic orders and lists
on repeated supports. Root each unmarked tree and choose readings
outwards. Each child need avoid only the one direction imposed by
the corresponding parent. A marked end already gives independence.
Thus the two readings at each vertex are independent in every row.

Use the sum of the endpoint bits to divide each cell. Assign
the halves to three occurrences each uniformly over the subcells
of a $V$ cell. Further divide each half by the sum of two nonzero
linear readings of the ternary coordinates $x$. Choose these
forms per incidence, $V$ cell, binary part and own endpoint coset.
At each of its three occurrences a form has at most one conflict,
because the other cell, part and corresponding own coset are fixed
by the list and incidence. Thus four directions suffice. Once the
$s$ coordinates are fixed the translations of $x$ do not change
directions. Solve the three binary sums with one free bit per edge.
Each pair recovers all three free bits and gives all eight allowed
pairs of $C_4$ coordinates. Then solve the ternary sums in the same
way. This exhausts each assigned sixth.

For the double cover at five and eight the index $l=[V:U]$
is respectively $40$ or $10$. Refine each seed twice by Latin
rows $(a,b,a+b)$ and $(a,b,a+b+l/2)$ modulo $l$. Use the same
assigned parts in the copies. Choose forms at five by the same
own-coset convention used at eight. Even across both copies a
physical endpoint coset has only one corresponding incident coset
per occurrence, so the conflict bounds are unchanged.

Lift the seed with product one and choose fixed lifts of the total
vertex shifts in $V$. Equal projected labels across copies have
identical lifts by freeness. Joining the rows at equal labels gives
a graph projecting to the graph of the two Latin squares. Every
projected adjacency is a bijection on the fibers because both rows
cover exactly the same prescribed part of that subcell. Hence in
a component the fiber sizes over its projected component are
constant. Going out on $12$ and back on $13$ changes $b$ by
$l/2$. The number of first-copy rows and hence the edge count are
even. Apply Lemma~\ref{red:parity} with zero row sums and multiply
by the indicated central signs.
\end{proof}

\begin{proposition}\label{alt:all}
One may add every alternating composition factor to
Proposition~\ref{r1:ree}.
\end{proposition}
\begin{proof}
Use Proposition~\ref{alt:small} and the simple constructions in
Lemmas~\ref{alt:positive} and~\ref{alt:fill}. In a least failure
the new distinguished factor is $A_n$ with $n\ge14$.
For $K=1$ use the same lemmas, lifting positive cells through
the full preimage of $N$ by Lemma~\ref{kit:preimage} when necessary.

For even $K$ choose the outer transposition off $\Lambda$.
In a tuple of positions at the target, give the whole set $X$
one symbol, leaving the other positions indexed by their positive
intersection numbers. Work over one orbit of size $m$, with base
tuple $T$ and stabilizer $K_T$. For the ordinary positive positions
define
\[
 D_T=\prod_{i:T_i\ne X}
 \left(S_{T_i}\times C_{\binom6{T_i}}\right).
\]
Take a template over $(D_T\rtimes K_T)\times C_m$, where $K_T$
permutes the coordinates. Its nonabelian factors are already
covered, its order is even since $m|K_T|=|K|$, and any ordinary
positive position supplies a factor three. Use multiplicity one
for an all-positive pattern and three if $X$ occurs.

Use the common shifts of Lemma~\ref{kit:orbit}. Write $k_I$ for
the chosen transport to a tuple $I$. For vertex data $(w_a,r_a)$
in $D_T\rtimes K_T$ with object $I_a$ put $h_a=k_{I_a}r_a$.
On $ab$ the $K$ quotient is $h_a h_b^{-1}$. The base tuple of
auxiliary quotients is
$w_a((r_a r_b^{-1})\cdot w_b)^{-1}$, relabeled at the target by
$k_{I_a}$. To recover the two subset indices, permute each vertex
tuple back by $r_a^{-1}$ and take all common offsets of the cyclic
point labels separately in each positive base coordinate. Then
use the compatible symmetric identifications of
Lemma~\ref{alt:positive}. Restoring the component permutations
gives the stated edge data. For a given occurrence the target
subsets recover the offset vector uniquely. Each actual tuple of
partial bijections therefore has exactly the prescribed multiplicity.

Remove the lifted $p_{h_a}$ at the vertices. On ordinary positive
positions fill the prescribed partial bijections by the $N$ lists.
At each $X$ position take the free $V$ list and refine to
$U=C_3^2$. For a physical pair with fixed arrow and positive partial
bijections, choose one $X$ position at the target for its three
occurrences. For each tuple of $V$ cells assign the three trits
to those occurrences. Apply the reading rule on the selected
$U$ subcell. The outer transposition centralizes $V$, so transports
permute factors and change origins by fixed right multipliers,
with endpoint exchange on reversal. For each tuple of $V$ cells
the corresponding tuple of seed rows is unique at an occurrence.
A reading depends on the physical data, the tuple of $V$ cells
and its own endpoint coset in the chosen factor. If two incident
readings concern different factors they are independent. Otherwise
the own coset determines the other incidence coset as in
Lemma~\ref{alt:fill}, so there are still at most three conflicts.
Use the two readings as the first two vertex coordinates on the
product of the ternary groups and Latin completion on the rest.

If a central sign survives, use the full lifted $N$ matching in
one positive factor supplying it if possible. Otherwise use the
two Latin copies in one $X$ factor supplying it, fixing the other
seed rows and retaining identical Latin indices in all other factors.
For a paired incidence the two endpoint indices determine the
entire Latin row in each of those factors. Thus the component
projection proof of Lemma~\ref{alt:fill} is unchanged. The other
factors use arbitrary product-one lifts identical on the two copies.
The selected factor supplies both signs over each tuple in the
commuting product. Restore the $K$ vertex lifts. This exhausts all
required fibers.
\end{proof}

\section{Classical factors}\label{cl:section}

We add the remaining classical groups in three steps: the linear groups,
then the symplectic and unitary groups, then the orthogonal groups. Each
step is an induction on the dimension. The subgroup that takes the place
of $B$ is the stabilizer of a point or of a larger subspace, and its
double cosets are described by the relative position of two such
subspaces. The auxiliary designs are over classical groups of smaller
dimension, so earlier steps supply them. The symplectic groups of
dimension four in characteristic two have an automorphism that exchanges
points and lines, and they need an argument of their own.

\subsection{A point and the planes through it}

We first construct designs on the simple groups. In the linear,
symplectic and unitary calculations it is convenient to allow a
central quotient and abelian parameters. We use vector dimensions,
so that a point is a one-space and a plane has dimension two.
Write $\mathrm U_n(q)$ for the full isometry group over $\F_{q^2}$.

\begin{lemma}[Classical group data]\label{cl:input}
We use $\mathrm{GL}_3(2)\simeq\mathrm{PSL}_2(7)$,
$\mathrm{Sp}_4(2)\simeq S_6$, solvability of $\mathrm{SU}_3(2)$,
and the action of $\mathrm{SU}_2(q)\simeq\mathrm{SL}_2(q)$ on the
$q+1$ isotropic points as the usual projective line action. We use
Witt extension for nonsingular alternating and hermitian spaces.

For the simple linear groups of dimension $n\ge3$ the automorphisms
are generated by projective semilinear maps and inverse transpose.
For $n,q$ odd the multiplier is odd, as it is for $n=3$,
$q>2$, $q\equiv-1\bmod 3$. For simple projective symplectic and
unitary groups in dimensions at least four, automorphisms come from
semilinear similarities, allowing also the exceptional graph map
for $\mathrm{Sp}_4(q)$ in even characteristic. In even characteristic
the only possible even multipliers in these two families are at
$\mathrm{Sp}_6(2),\mathrm{PSU}_4(2),\mathrm{PSU}_6(2)$.
Here $\mathrm{PSU}_4(2)\simeq\mathrm{PSp}_4(3)$ has multiplier two.
\end{lemma}
For automorphisms and multipliers see
\cite[Theorem 2.5.12]{gls3} and
\cite[Theorem 5.1.4 and Table 5.1.D]{kl}.
The small isomorphisms are listed in \cite[Proposition 2.9.1]{kl}.
Witt extension is \cite[Theorem 7.4]{taylor}.

Fix a point $p$ and a type of plane spanned by $p$ and a second
point in its orbit. Suppose the stabilizer of $p$ acts transitively
on the $l$ such planes through $p$. Let $t_i$ in this stabilizer
take a reference plane to plane $i$. Write $X$ for the elements of
the reference plane stabilizer moving $p$. The sets
$t_iXt_j^{-1}$ partition the elements of this type. Indeed $p,gp$
and $p,g^{-1}p$ determine the two planes, and $g$ takes the second
to the first. Use either Latin squares of plane indices or a factor
$C_l$ of the template as in Lemma~\ref{kit:orbit}.

\begin{lemma}[Moving a point in a plane]\label{cl:move}
Suppose that after removing a normal kernel $W$ acting trivially
on the plane, the plane stabilizer has a normal subgroup
$J=\mathrm{SL}_2(Q)/Z_0$, with $Z_0$ scalar of order $z$, acting
naturally on the marked projective line. Suppose representatives
of the quotient $R$ by $J$ fixing $p$ normalize the upper
unitriangular group $U$ of $J$. In each fiber of $R$ there are
$r=(Q-1)/z$ moving $U$ double cosets with free endpoint coordinates.
Any choice of three of them over a product-one triple in $R$ has
a filling.
\end{lemma}
\begin{proof}
Move the representatives to fix $p$ by transitivity of $J$. They
transport the double cosets from $J$. There a nonzero lower left
entry specifies a cell up to the scalar kernel. The two diagonal
entries vary freely by upper unitriangular shifts and determine
the remaining entry. Remove lifts of the three $R$ vertex labels
fixing $p$. In $J$ the lower left entry of a product is arbitrary
for any two prescribed nonzero lower left entries, by varying the
diagonal entries. Inversion negates that entry. This gives a seed,
and Latin squares of vertex shifts in $U$ fill the three cells.
Restore the lifts.
\end{proof}

Thus over a template on $R$ we can match the $r$ cells in any
order on each row. Alternatively use $R\times C_r$, allocating the
cells to the last quotient bijectively in a fixed physical direction
and inverting on reversal. Both rules work for products of moving
planes with permutations and semilinear actions normalizing the
product of the $U$'s. The shifts then use the product of the
coordinate groups. Lift through $W$ whenever it has a complete
mapping, by Lemma~\ref{red:composition} applied to the rows in the
quotient. We record three variants.

\begin{enumerate}
\item When $Q=2$ and the quotient by $W$ is $J\times R$, use
$R\times C_2$. Write the single moving cell in $J$ as
$u(x)nu(y)^{-1}$, with $n$ interchanging the two axes and
$u$ the upper unitriangular parametrization. Give it bit $x-y-1$.
The seed with all entries $u(1)n$ has product one and all bits
zero. Vertex shifts by $u(b_i)$ add the differences $b_i-b_j$.
Both solutions for the prescribed bits together exhaust each
half, and inversion preserves the bit.
\item For $Q$ even, $Q\ge4$, a template of multiplicity two
can be used. For each physical pair and cell use a sum of two
nonzero binary linear readings on its endpoint coordinates,
requiring different values at its two occurrences. Choose the
forms successively to be independent at each triangle vertex.
Each form occurs twice and so forbids at most two choices among
at least three. In seed coordinates changes are invertible affine
at each endpoint, with reversal exchanging ends. Use the two
readings as the first two coordinates of the vertex shift. The
three prescribed sums leave one free bit per edge. Each pair of
vertices sees all three bits and thus all its permitted pairs
exactly once. Use a Latin square on the remaining coordinates.
\item For a product of $j>0$ moving planes in dimension three
over $\F_q$ in characteristic three, suppose $J$ on each plane
is the full $\mathrm{SL}_2(q)$ and $W$ there consists of the
two-dimensional columns above the last diagonal entry. Suppose
the action on these columns is the plane action times a scalar,
allowing field maps and permutations of the moving positions.
Use multiplicity three with a factor $C_{(q-1)^j/2}$ in place
of $C_{(q-1)^j}$. Take both cyclic orientations of each row.
Allocate cells by the last quotient read in fixed direction
together with the flag of agreement of the traversal with this
direction. Each moving label after filling the cells occurs
three times in a common cyclic direction.

In that direction write its lifts as $w$ times a fixed lift.
Partition $W$ by a sum of prime-field functionals, one nonzero
functional killing $p$ on each moving column, zero on any other
summands. Use each of the three values once. Upon removing
vertex lifts the directions of the three affine hyperplanes
are pairwise distinct. Indeed the three inverse vertex maps
transport $p$ to distinct lines in each moving position, as
the pair maps move $p$. Two such lines span the column space,
so the transported component functionals cannot be proportional.
The list argument of Lemma~\ref{red:hyperplane} applies even in
dimension two once distinctness holds. Restore all lifts.
\end{enumerate}

\begin{lemma}\label{cl:linearbase}
Let $n\ge2$, $A$ finite abelian and
$\mathrm{SL}_n(q)\times1\le Y\le\mathrm{GL}_n(q)\times A$.
If $Z\le Y$ consists of scalar matrices with auxiliary entries,
then $Y/Z$ satisfies the conjecture.
\end{lemma}
\begin{proof}
Induct on $n$. Dimension two and $(n,q)=(3,2)$ follow from
Proposition~\ref{r1:lineextension}. Otherwise the image of the
special group gives order divisible by twelve and noncyclic
Sylow $2$-subgroups, using a proper special linear block of
size two for $q>2$ and three for $q=2$. We construct the four
fillings at $v=4,5,6,8$.

The point stabilizer has translation kernel of dimension $n-1$
with a complete mapping. The diagonal quotient has the indicated
form in dimension $n-1$ with the first scalar included in the
auxiliary data. It still contains the smaller special group
modulo at most scalars, giving the required divisibilities
and Sylow condition, even for dimension two since then $q>2$.
Use induction and lift.

All planes through $p$ form one orbit under the point stabilizer
by adapted bases with a determinant correction. In the plane
stabilizer $W$ is the additive group of $2$ by $n-2$ upper
right blocks, with a complete mapping. The diagonal quotient
contains $J=\mathrm{SL}_2(q)$ faithfully since the complement
is nonempty. Factoring out $J$ leaves the complementary block,
the first determinant and the auxiliary entry modulo projected
scalars. Membership in $Y$ depends only on the total determinant
and auxiliary entry. Thus $R$ has the inductive form or is abelian
for $n=3$. Upper triangular plane representatives normalize $U$.

For $n\ge4$ use Lemma~\ref{cl:move} with all cells over $R$
and Latin plane indices. The smaller special group supplies
the order and Sylow conditions except at $(4,2)$. There the
diagonal group splits as $J\times R$ with $R$ the product of
$\mathrm{GL}_2(2)$ and an abelian group. Use variant 1 and
Corollary~\ref{red:soluble} for $R\times C_2$.

For $n=3$ put $r=q-1$ and $l=q+1$. In odd characteristic
$R$ has even order since the complementary scalar ranges over
$\F_q^*$ in the special group and loses at most a divisor of
three. Outside characteristic three use $R\times C_r\times C_l$,
whose order is divisible by three. In odd characteristic it is
divisible by four as well, so use multiplicity one. In even
characteristic use multiplicity two and variant 2. In characteristic
three use $R\times C_r$ at four and six, and variant 3 with $j=1$
at five and eight. Here $R$ is even and multiplicity three is
admissible at these last two sizes. Use Latin plane indices in
characteristic three. Lifting as above completes the proof.
\end{proof}

\begin{lemma}\label{cl:symbase}
Every central quotient of $\mathrm{Sp}_{2j}(q)\times A$ with
$j\ge1$ and $A$ finite abelian satisfies the conjecture.
\end{lemma}
\begin{proof}
Use induction on $j$, starting with $\mathrm{SL}_2(q)$ and treating
$\mathrm{Sp}_4(2)$ by Proposition~\ref{alt:all}. In the remaining
cases a proper nondegenerate summand of dimension two ($q>2$)
or four ($q=2$) gives the order and Sylow conditions for the four
fillings.

In a basis beginning with $p$ and ending with its hyperbolic
partner, the diagonal blocks of the point stabilizer are
$a,B,a^{-1}$ with $B\in\mathrm{Sp}_{2j-2}(q)$. The unitriangular
kernel has order $q^{2j-1}$. The last vector has arbitrary middle
and first coordinates, and pairing with it determines the top
entries on the middle space. The kernel surjects onto the additive
middle space, hence has a complete mapping. The central subgroup
is in the diagonal blocks. Absorb $a$ into the abelian group,
use induction and lift. The smaller symplectic group embeds and
supplies the four fillings' order conditions.

Two points span a nondegenerate or a totally isotropic plane.
Symplectic basis extension gives one orbit through $p$ for each
type. In the first case the stabilizer is a central quotient of
$\mathrm{SL}_2(q)\times\mathrm{Sp}_{2j-2}(q)\times A$ with the
first factor embedded. The second factor modulo at most scalars
supplies the required order and Sylow conditions in $R$. Use
induction, Lemma~\ref{cl:move} with $Q=q$ and Latin plane indices.

For an isotropic plane the diagonal blocks are $C,B,C^{-t}$ with
$C\in\mathrm{GL}_2(q)$ and $B\in\mathrm{Sp}_{2j-4}(q)$, taking
$\mathrm{Sp}_0=1$. The kernel $W$ is unitriangular and contains
all symmetric two by two top right blocks, by the form equation.
It has a complete mapping and at $j=2$ is precisely this additive
group. The first special linear group loses a scalar subgroup of
order $z\mid(2,q-1)$, trivial for $j\ge3$. Apply Lemma~\ref{cl:move}
with $Q=q$. Here $R$ is a central quotient of the middle symplectic
group times $A$ and the determinant group. For $j\ge3$ use induction,
lifting through $W$ and Latin plane indices. At $j=3,q=2$ the
middle group has order six, and we use the direct product and
variant 1 as in Lemma~\ref{cl:linearbase}.

For $j=2$ the number of these planes is $l=q+1$, by the points
of $p^\perp/p$. The abelian group $R$ has order divisible by
$q-1$, since central scalars have first determinant one. Take
\[
 R\times C_{(q-1)/z}\times C_l .
\]
At even $q\ge4$ use multiplicity two and variant 2. At odd $q$
the order is divisible by four, and by three unless the
characteristic is three. Use multiplicity one except at five
and eight in characteristic three. There use multiplicity three.
For each physical pair and ordered plane indices every required
moving label now occurs three times. Lift by the proof of
Lemma~\ref{red:hyperplane} through the symmetric matrices,
of prime-field dimension at least three, grouping occurrences
with the same indices before restoring the plane representatives.
\end{proof}

\begin{lemma}\label{cl:unitbase}
Let $n\ge2$, $A$ finite abelian and
$\mathrm{SU}_n(q)\times1\le Y\le\mathrm U_n(q)\times A$.
For $Z\le Y$ consisting of scalars with auxiliary entries,
$Y/Z$ satisfies the conjecture.
\end{lemma}
\begin{proof}
Induct on $n$. Dimensions two and three follow from the rank
one results, including Proposition~\ref{r1:unitary}. At $n\ge4$
use a nondegenerate special block of size two, or at $q=2$ of
size three, to give the four filling conditions. Indeed
$\mathrm{SU}_3(2)$ has order $216$ and its unitriangular
subgroup of order eight maps onto the additive group of $\F_4$.

Take $p$ isotropic. Again the planes to treat are nondegenerate
and totally isotropic. Witt extension gives transitivity of
isometries on flags of each kind. Correct determinants on the
nonempty perpendicular in the first case. In the second, scale
a plane vector and its dual by $a,\bar a^{-1}$ respectively,
where $\bar a=a^q$. The values $a/\bar a$ exhaust the norm-one
group.

For an isotropic subspace of dimension $i=1,2$ use the subspace,
a nonsingular middle space and the dual subspace in this order.
The diagonal blocks are $C,B,C^{-*}$, with $C$ invertible,
$B$ unitary and total determinant
$\det(B)\det(C)/\overline{\det(C)}$ subject to the condition
in $Y$. The unitriangular kernel $W$ has central subgroup $W_0$
of skew hermitian top right blocks of order $q^{i^2}$. Modulo it
the middle right block is arbitrary and additive. Pairing specifies
the top middle block and prescribes the sum of the top right
block and its conjugate transpose, soluble by trace surjectivity.
Thus $W$ has a complete mapping, since in even characteristic
one of these additive groups has order at least four. Scalars
remain diagonal.

At $i=1$ the middle special group embeds. Induction on the diagonal
quotient and lifting suffice except at $n=4,q=2$. There the point
stabilizer is solvable with order divisible by twelve and noncyclic
Sylow $2$-subgroups by $W$ and the middle special group of order six.

For a nondegenerate plane the stabilizer before $Z$ is the permitted
subgroup of $\mathrm U_2(q)\times\mathrm U_{n-2}(q)\times A$.
The first special group embeds. The plane acts on the isotropic
subline by projectivities over $\F_q$ by uniqueness on three points.
The translations lift to the unique Sylow subgroup in defining
characteristic of the special point stabilizer. Thus the plane
representatives fixing $p$ normalize them. Use Lemma~\ref{cl:move}
with $Q=q$. In $R$ retain the first determinant as auxiliary data.
The complementary special group loses at most scalars of square
one by this determinant. Induction gives the templates except at
$n=4,q=2$, where the first unitary group splits as the special
group times the scalar three since squaring permutes the scalars.
Here $R$ is solvable of order divisible by six and variant 1 applies.

For an isotropic plane take $i=2$ above. In Lemma~\ref{cl:move}
use $Q=q^2$, $z\mid(2,q^2-1)$ and $r=(q^2-1)/z$. Retaining
$\det C$ leaves $R$ of the inductive form with the middle special
group losing at most scalar two. At $n\ge6$ except $n=6,q=2$
this supplies all templates. In the exception the middle special
group has order six, and at $n=4,5$ the group $R$ is abelian.
For these remaining cases use $R\times C_r$. At even $q$ use
multiplicity two and variant 2, since $3\mid r$ and $Q\ge4$.
At odd $q$ we have $4\mid r$. Use multiplicity one except at
five and eight in characteristic three, where we take multiplicity
three. In this last case first lift through $W/W_0$ by normal
composition and then through $W_0$ by Lemma~\ref{red:hyperplane}.
Indeed $W_0$ is normal in the stabilizer and has prime-field
dimension at least four. In all other cases lift directly through
$W$. Use Latin plane indices for both types.
\end{proof}

\subsection{Extensions of linear groups}

\begin{proposition}\label{cl:linear}
One may add every simple projective special linear group to
Proposition~\ref{alt:all}.
\end{proposition}

We prove Proposition~\ref{cl:linear} in increasing dimension $n\ge3$.
Lemma~\ref{cl:linearbase} and Proposition~\ref{red:paired} supply
four and six. By Proposition~\ref{red:residual} a least failure
has $L/Z=S^d$ with $Z=Z(L)$ a cyclic $2$-group,
$S=\mathrm{PSL}_n(q)$ a new factor and $K=G/L$ of order prime
to three, even or trivial. It suffices to construct $F_5,F_8$.
Use the description of $\overline G=G/Z$ by $K$ and automorphisms
of $S^d$ in Lemma~\ref{kit:components}. In particular all independent
inner corrections are available. A template at these two sizes
is admissible at multiplicity one for order divisible by six,
at multiplicity two for order divisible by three and at multiplicity
three for even order. In the constructions below all template
groups have earlier factors. Indeed the image in $K$ has order
prime to three, the new blocks have smaller dimension and the
remaining parameters are solvable. This argument uses the factors
of the actual block groups modulo scalars, with special groups
as normal subgroups and determinant parameters abelian.

If $K=1$ then $d=1$. When $Z=1$ use the simple case. If $q$
is even we can repeat the point proof of Lemma~\ref{cl:linearbase}
for $S$ and lift the point kernel and each plane kernel $W$
to their full preimages. Both kernels have noncyclic Sylow
$2$-subgroups, so all lifts work by Lemma~\ref{kit:preimage},
including after the binary restrictions which precede the
$W$ lift. For odd $q$ and odd $n$, $Z=1$ by Lemma~\ref{cl:input}.
Thus we can assume $K$ even except for even $n$ and odd $q$.

\subsubsection{Even dimension}

Put $n=2k$, $k\ge2$. Use the stabilizer $P=V\rtimes H$ of
the first half in $S$. Here $V$ is the additive upper right
block and $H$ consists of block diagonals of total determinant
one modulo scalars. The position $i$ means intersection dimension
$k-i$ with the first half, $0\le i\le k$. It is invariant under
duality. Choose duality as inverse transpose with the two halves
exchanged. By bases adapted to an intersection and a determinant
correction the position is $PsP$, where $s$ interchanges the
middle blocks in a subdivision $A,B,C,D$ of sizes $k-i,i,i,k-i$
using determinant-one Weyl matrices on the exchanged pairs.
Take $s=1$ at $i=0$. Use matched duality $A\leftrightarrow D$,
$B\leftrightarrow C$ in this subdivision.

Let $H_0$ be the four diagonal blocks of total determinant one
modulo scalars. We have $s^2\in H_0$ and $s$ normalizes $H_0$.
In additive block notation
\[
 V_0=V\cap sVs^{-1}=\mathrm{Hom}(D,A),\qquad
 U=H\cap sVs^{-1}=\mathrm{Hom}(B,A)\times\mathrm{Hom}(D,C).
\]
We have $H\cap sPs^{-1}=UH_0$. Entries of $P\cap sPs^{-1}$
are weakly upper in both orders $A,B,C,D$ and $A,C,B,D$, giving
order $|V_0||U|^2|H_0|$. For representatives $t_a$ for the left
cosets of $UH_0$ in $H$ this gives
\begin{equation}\label{cl:decomp}
 PsP=\coprod_{a,b,\ h\in H_0}t_a Vh sVt_b^{-1}.
\end{equation}
Indeed absorb $U$ through $s$ into $V$ on both sides. Each cell
has size $|V|^2/|V_0|$ and the sum is $|P|^2/|P\cap sPs^{-1}|$.
The transversal size is the square of the number of $i$-spaces
in a $k$-space, by fixing $A$ and $C$ independently.

Use tuples of positions in Lemma~\ref{kit:orbit}, with orbit size
$m$, base tuple $T$ and product transversal size $l$. Lifts taking
one tuple to another can preserve the standard halves, with the
chosen duality when required. Position is recorded at the target,
so inversion transports the tuple by the inverse permutation.
Use product notation for $V,H_0,s$ and the other data at $T$.
Extend $H_0$ to $R$ over $K_T$ using block diagonal semilinear
transports with the specified dualities and permutations. This is
a subgroup with kernel $H_0$. An arbitrary projective determinant
class can be prescribed with a diagonal entry, giving surjectivity.
It normalizes $V,V_0$ and is normalized by $s$ since the matched
interchange commutes with the middle swap up to diagonal corrections.
Formula~\eqref{cl:decomp} holds over $K_T$ with $h$ replaced by
$r\in R$. Indeed multiply the inner formula on the right by a lift
in $R$, choosing the right transversal so it becomes the desired
one after conjugation. This is possible since the lift preserves
the subgroup defining the transversal. Move the lift past $V$
and $s$.

In each exchanged pair the lower left entry argument of
Lemma~\ref{cl:move} gives a seed for $VsV,VsV,Vs^{-1}V$, since
the upper shifts on these pairs lie in $V$. Combine independently,
using the identity on untouched coordinates. For odd $q$ lift by
Lemma~\ref{kit:odd}, retaining the full preimage in $R$. For even
$q$ use Lemma~\ref{kit:preimage} at the final matching. Use
\[
 R\times C_m\times C_l
\]
with Lemmas~\ref{kit:orbit} and~\ref{kit:twist}, appending $s$
in increasing direction. At multiplicity one Lemma~\ref{kit:matching}
finishes. The order is even by $m|K_T|=|K|$ or the retained
nontrivial $Z$. A block of dimension at least two supplies a
factor three. Otherwise $k=2$ and every $i=1$. Then each transversal
has size $(q+1)^2$ and each torus has order $(q-1)^3/(4,q-1)$.
Only characteristic three needs another argument.

There use multiplicity three, grouping occurrences after both
endpoint indices have been fixed. The two endpoint coordinates
modulo $V_0$ are well defined and independent since $R,s$
normalize $V_0$ and the cell stabilizer projects to $V_0$ on
both sides. The prime-field dimension of $V/V_0$ is at least
three. Apply Lemma~\ref{kit:trit}. After the endpoint shifts
the remaining fibers are cosets of $V_0$ in its normalizer
and have a filling by odd order. This completes even dimension.

\subsubsection{A two-dimensional list}

\begin{lemma}\label{cl:offdiag}
Let $q>2$, $q\equiv-1\bmod 3$. The matrices in
$\mathrm{GL}_2(q)$ with both off-diagonal entries nonzero
admit a list of product-one triples exhausting them once at
each position.
\end{lemma}
\begin{proof}
For shifts by $\mathrm{diag}(t,1)$, $t\ne0$, at the two ends,
the cells are free, indexed by
\[
 (x,X)=(g_{22},(g^{-1})_{22}),\qquad xX\ne1 .
\]
Scale both off-diagonal entries to one. The upper left entry $a$
is then determined by $X=a/(ax-1)$. Three pairs $(x,X),(y,Y),(z,Z)$
admit a seed if
\begin{equation}\label{cl:det}
 1-xX-yY-zZ+xyz+XYZ=0 .
\end{equation}
This is the determinant of the matrix with diagonal ones, cyclic
entries $x,y,z$ and reverse entries $X,Y,Z$. Its principal two-row
minors are nonzero. Factor the rank-two matrix as evaluations of
three functionals on three vectors in dimension two. At each
vertex choose a basis with its vector second and its functional
second dual. Changes of basis give the seed. Latin endpoint shifts
then fill the cells.

Use cyclic labels $(u_i,-1-u_{i+1})$, $i$ modulo three, giving
row sums zero. The forbidden successor of nonzero $u$ is
$h(u)=-1-1/u$. This map has order three on the projective line,
with orbit $\{\infty,0,-1\}$. Remove exceptional sets $E_i$,
all $\{0,-1,1,-2,-1/2\}$ in odd characteristic and
$\{0,1,a_i\}$ in even characteristic, where $a_0\ne0,1$ and
$a_{i+1}=h(a_i)$. Align the remaining symbols by $h$, so their
forbidden successive pairs are equal symbols. All mixed pairs
are allowed.

Write $e=|E_i|$, $b=q-e$. If $b>0$ then $b\ge e+1$, since the
next odd size after five is at least eleven and the even sizes
start at eight. Identify regular symbols with residues modulo $b$.
Choose $b-1-e$ triples of nonzero successive differences summing
to zero and distinct in each position. For odd $b$ take
$(i,i,-2i)$ with distinct nonzero $i$. For $b=2a$ take first
two entries $(i,i)$ for $0\le i<a$ and $(i,i+1)$ for
$a\le i\le2a-2$, with third entry minus their sum. These columns
are injective. Delete rows containing zero and trim to size.
Develop by all translations of the starting symbol. On each
edge assign the $e$ unused nonzero differences bijectively to
exceptional symbols at the opposite vertex and take every pair
of each such difference with that symbol. This exhausts regular
and mixed pairs once. If $b=0$ this step is empty.

For odd characteristic the following rows give $(x,X,y,Y,z,Z)$
after division of every entry by two.
\[
\begin{array}{rr|rr|rr@{\qquad}rr|rr|rr@{\qquad}rr|rr|rr}
2&-4&0&-4&2&-2&0&2&-1&-2&-1&2&-4&-2&0&2&0&-2\\
0&-1&2&-4&-4&-2&-2&2&-4&-2&0&0&-1&2&2&0&-2&-4\\
0&-4&2&-2&2&-4&2&-2&-4&-4&0&2&-4&0&2&-1&2&-1\\
0&0&-2&-4&-2&2&2&-1&-1&2&-4&-4&2&0&-2&0&2&0\\
-4&-4&0&-1&-4&2&-1&-1&-1&-1&0&-4&-2&0&-1&0&-2&-1\\
-4&2&-2&2&-4&0&-1&-2&0&-2&0&-1&-2&-1&0&0&-1&-2\\
-2&-4&-4&2&-1&0&0&-2&-2&-1&-1&-1&-1&0&-4&0&-2&0
\end{array}
\]
Read each group of six columns separately. Direct substitution
gives \eqref{cl:det} over the rationals. Each projection has the
21 pairs with product different from one, since $-1-E_i=E_i$
and inversion preserves the four nonzero entries. These identities
and distinctness persist in every characteristic here.

In characteristic two the remaining pairs at $i$ are in
$\{0,1,a_i\}\times\{0,1,1/a_i\}$ with product different from one.
Take the three cyclic rows with $(0,0)$ at $i$,
$(1,1/a_{i+1})$ at $i+1$ and $(a_{i+2},1)$ at $i+2$.
The two nonzero products sum to one. Take four more rows whose
entries at $i$ are respectively
$(1,0),(a_i,0),(0,1),(0,1/a_i)$. Since $\prod_i a_i=1$ these
also satisfy \eqref{cl:det} and exhaust the remaining pairs.
\end{proof}

\subsubsection{Dimension three with \texorpdfstring{$q\equiv-1\bmod 3$}{q congruent to -1 modulo 3}}

Here $q>2$, $Z=1$ and $S=\mathrm{PGL}_3(q)$. Use a decomposition
$p\oplus W$ into a point and a plane and its projector $P$ onto
$p$. For the second decomposition write its projector as
\[
 P'=\binom a b\begin{pmatrix}c&d'\end{pmatrix},\qquad
 ac+d'(b)=1 ,
\]
where $b\in W$ and $d'\in W^*$. There are three types. The
decomposition is fixed if $P'=P$, generic if $d'(b)\ne0$ and
degenerate otherwise. They are symmetric since $ac$ is the trace
of $PP'$. Duality transposes projectors, preserving the types.

In the fixed type use the stabilizer $\mathrm{GL}_2(q)$.
In the generic type the splitting of $W$ into $\langle b\rangle$
and $\ker d'$ is intrinsic at this end. Use the reverse comparison
at the other end. There are $q(q+1)$ possible ordered splittings.
The span of the two points and the intersection of the two planes
are intrinsic. Thus after normalizing both splittings the maps
are block diagonal up to field and dual actions. Normalize the
last scalar to one. On the first two-space both off-diagonal
entries must be nonzero, precisely the condition $d'(b)\ne0$
by conjugating the projector. Duality uses the dual splitting
in the same order and inverse transpose preserves this condition.

In the degenerate type the nonzero data among $b,d'$ determine
a unique line in $W$ by $\langle b\rangle$ or $\ker d'$,
agreeing when both are defined. It is the line in both planes
whose sum with $p$ contains the other point. This gives $q+1$
indices at each end and an intrinsic flag. With coordinates this
line, $p$, last line, the remaining maps are upper triangular.
The two first superdiagonal parameters must not both vanish,
exactly the condition that the decomposition moves. Use inverse
transpose with the outer coordinates exchanged to preserve the
flag. The condition survives field, diagonal and these dual maps.

Use Lemma~\ref{kit:orbit} with the three types and product
endpoint count $l$. At the base tuple the specified outer
transports give a subgroup lifting $K_T$, since no outer
diagonal classes occur. Use the product of the fixed
$\mathrm{GL}_2(q)$ groups and the degenerate diagonal tori
extended by $K_T$, times $C_m\times C_l$. Its order is even
by $K$, and divisible by three by an index if any coordinate
moves and by $\mathrm{GL}_2(q)$ otherwise. Remove its vertex
potentials. Generic positions now use Lemma~\ref{cl:offdiag}.
Degenerate positions require the upper unitriangular group
with its center deleted. Modulo the center use
$(x,\lambda x,-(1+\lambda)x)$ over all nonzero vectors with
$\lambda\ne0,-1$, then lift by a complete mapping of the
additive center, odd or elementary abelian of order at least
eight. Restore the potentials and endpoint indices.

\subsubsection{The other odd dimensions}

Use the point inside a hyperplane, with $P=V\rtimes H$ on blocks
$1,n-2,1$. Here $V$ is block unitriangular, with a central top
right field and quotient the two middle row and column spaces.
The group $H$ is block diagonal of total determinant one modulo
scalars. A common adapted basis for two flags, with determinant
corrected by scaling, gives the seven signed positions below.
Use $a,b$ for distinguished middle axes, distinct when used together.
Cross incidence means that a point lies in the other hyperplane.
\[
\begin{array}{c|l|c}
 I &\text{same flag}&1\\
 A_1&\text{same hyperplane only}&(1\,a)\\
 A_2&\text{same point only}&(b\,n)\\
 B&\text{both cross incidences only}&(1\,a)(b\,n)\\
 C&\text{neither cross incidence}&(1\,n)\\
 D_\pm&\text{one cross incidence only}&(1\,a\,n)^{\pm1}
\end{array}
\]
In the last three lines both points and both hyperplanes differ.
Position $B$ is absent for $n=3$. The permutations realize the
distinct intersection tables. Use determinant-one Weyl matrices
for transpositions and ordinary matrices for three-cycles.

Split off each indicated middle axis separately in $H$ to form
the common diagonal part $H_0$. Put
$U=H\cap sVs^{-1}$, $U'=H\cap s^{-1}Vs$, $V_0=V\cap sVs^{-1}$.
Formula~\eqref{cl:decomp} holds with left cosets of $UH_0$ at
one end and $U'H_0$ at the other. Indeed entries weakly upper
in both block orders are diagonal in the refinement, strict in
both, or strict in just one. These give respectively $H_0,V_0$
and the two groups $U,sU's^{-1}$. Order the refinement
lexicographically to see the determinant depends only on the
diagonal blocks. The intersection order is
$|H_0||V_0||U||U'|$, so absorption and counting apply as before.
The transversal sizes agree. In $D$ the two middle parabolics
are opposite point and hyperplane stabilizers. Use a common
transversal for both coset partitions by matching their parts
in the regular bipartite multigraph of intersections.

Forget the signs of $D$ and distinguish $A_1,A_2$. Duality
interchanges the latter, and $K$ also permutes positions.
Again use Lemma~\ref{kit:orbit}. At the base extend the product
of the $H_0$ to $R$ over $K_T$ by block semilinear maps and
dualities. For duality exchange the outer axes, also exchanging
$a,b$ in $B$ and matching the distinguished axis in $A,D$.
Every diagonal class is possible. These transports normalize $V$
and preserve the pairs of transversal subgroups up to permutation
or reversal. The product $s_0$ of the non-$D$ representatives,
identity elsewhere, normalizes $R$ since the transpositions are
carried to their counterparts up to diagonal changes. As in even
dimension the sector has cells with formal indices
\[
 r s_0 w,\qquad r\in R ,
\]
where $w$ ranges over independent choices of the two three-cycles
on the $D$ positions. The two outer axes interchange the cycles
by conjugation and diagonal changes affect only diagonal factors.

Let $E$ be the product over $D$ of the images of the determinant-one
diagonal tori on the three distinguished axes, identity elsewhere.
It is normal in $R$ and normalized by the cycles. Permuting three
scalars leaves their product fixed, so the cycles act trivially
on the ordinary diagonal parameters modulo $E$. Each factor
of $E$ is a product of two equal cyclic groups modulo at most
an odd scalar three, hence has a complete mapping.

For $n=3$, $3\mid q-1$, refine $E$ on each $D$ to the kernel of
\[
 \mathrm{diag}(u,v,w)\longmapsto
 \log(u)-\log(v)\pmod 3
\]
in the determinant-one torus, using a common primitive element.
This descends through scalars. The three cyclic log differences
agree modulo three, so this index-three kernel is invariant under
permutation, inversion and field maps. The cycles act trivially
on the quotient and the Sylow $2$-subgroups are unchanged.
Here choose frames with zero outer diagonal class. Indeed field
and graph actions complement the outer diagonal group $C_3$,
so the diagonal classes define an affine action of $K$ on
$\F_3^d$. Averaging the orbit of zero gives a fixed point since
$3\nmid|K|$. Change frames by the corresponding diagonal
projectivities. Even the duality swap can now use a permutation
matrix scaled to determinant one. Thus the remaining diagonal
parameters in a $D$ position are determinant one modulo scalars,
as required for the refined kernel.

Use $(R/E)\times C_m\times C_l$ with $l$ the product of
transversal sizes. Append $s_0$ in increasing physical direction,
keeping the $E$ fibers and both signs per $D$ position. Reverse
by inversion. Conjugating cycles by transports permutes or reverses
the signs with diagonal corrections in $E$, by the preceding
calculation. To see the filling, lift the vertex potentials to
$p_1,p_2,p_3\in R$ and remove them on a triangle in increasing
order closed by the decreasing edge. Off $D$ the remaining
indices, using lifts $p_i p_j^{-1}$ before the twist, are
\[
 p_2^{-1}s_0p_2,\qquad p_3^{-1}s_0p_3,\qquad p_3^{-1}s_0^{-1}p_3 .
\]
Their product is the first. Conjugate the seed for $s_0,s_0,s_0^{-1}$
by $p_2^{-1}$, then use ordinary block vertex shifts as in
Lemma~\ref{kit:twist}. The seed is obtained on each exchanged
pair from Lemma~\ref{cl:move}, using two independent pairs in
$B$ and the identity in $I$.

On $D$ match equal cyclic signs in transported coordinates, using
all choices independently. Each $w,w,w$ has product one. If
$\theta$ denotes conjugation by $w$ on $E$, take vertex shifts
$a,\theta^{-1}(b),\theta^{-2}(c)$ where $ab^{-1},bc^{-1},ca^{-1}$
each run through $E$ once by a complete mapping. This exhausts
$Ew$ at each position. Cell sizes agree since the two signs have
equal sizes. Apply Lemma~\ref{kit:matching} or in even characteristic
Lemma~\ref{kit:preimage} using the noncyclic Sylow $2$-subgroups
of $V$. This proves the multiplicity-one construction.

\subsubsection{Three occurrences in odd dimension}

The template order is even by $K$. A remaining middle block of
dimension at least two supplies a factor three. For $n\ge5$ this
leaves $n=5$ with all positions $B$. Each torus then has order
$(q-1)^4/(5,q-1)$ and its transversal has size
$(q^2+q+1)(q+1)$ by counting middle flags. For $n=3$ and
$3\mid q-1$ the ordinary tori have order $(q-1)^2/3$ and
each refined $D$ quotient has order three. Thus only characteristic
three remains. Use multiplicity three if the order lacks a three.

First take $n=5$ with all $B$, or $n=3$ with some $C$. In $B$
the intersection $V\cap sVs^{-1}$ consists of entries at
$(1,b),(a,n)$ by the two block orders. In $C$ it is trivial.
On these positions factor $V$ by the top right group and the
intersection images, using the trivial quotient elsewhere.
The product quotient is elementary abelian of prime-field
dimension at least two, since $B$ starts with six middle entries
and loses two and $C$ starts with two. The kernel $N$ is preserved
by $R$ including duality and contains both projections of each
edge stabilizer. Lemma~\ref{kit:trit} applies to the two endpoint
coordinates modulo $N$. The remaining fibers are $N$ double
cosets with seeds and equal sizes, since $N$ is normal in $V$
and contains those projections. Use Lemma~\ref{kit:matching}
for odd $N$.

At $n=3$ if an $I$ occurs, include the whole flag stabilizer
there in $R$, removing that coordinate from $V$. This adds a
factor three from the unipotent group, preserving all normalizations
since there is no twist on $I$. Use the ordinary template, filling
only the remaining coordinates by shifts.

Suppose next that only $D$ and $A$ positions occur, with at
least one $D$. Write $U$ for one upper unitriangular group of
size $q^3$, $U_c$ for its top right center. On a $D$ cell the
stabilizer of the two endpoint $U$ actions projects to lines in
$U/U_c$ and identifies the two lines by an invertible prime-field
linear map. For the ordinary three-cycle these are the two
different simple root groups of order $q$, by intersecting the
upper patterns. Inner $U$ shifts act trivially modulo $U_c$.
Diagonal, dual and field actions transport the two axes up to
interchange. At each triangle vertex the two incident lines
are distinct in every aligned $D$ position. Indeed the directed
cycle is the same on all three edges after transport, with
diagonal vertex shifts, so one line is incoming and one outgoing.

Work first modulo both central shifts. For each physical cell
in fixed direction, with indices fixed, choose one $D$ position
and a nonzero prime-field functional on its stabilizer line.
Use the negative corresponding functional on the paired line,
extending each by zero on the other axis. Their sum descends
through the graph of the identification and partitions the
cell into thirds. Use that partition at all three occurrences.

At each vertex each axis is now assigned to one incident edge.
The variables on the two assigned axes of an edge are visible
there only by their difference $c$ after identification, while
its other two axes are individually visible. Changing the seed
translates these data. Over all $D$ positions let $M$ be the
additive space of assigned variables at one end. Each $c$ ranges
over a prescribed affine third of $M$. Match the three sets of
differences by arbitrary bijections. At each matched triple take
a Latin square of order $|M|$ on the first assigned variables
of the three edges, recovering the second from the difference.
Each edge sees the free choices on the other two edges bijectively,
exhausting its two other visible variables independently.
Lift by Latin shifts in the centers since the stabilizer intersects
their product trivially. Use unrestricted local matching on $A$
after removing the vertex transports.

Finally suppose there are only $A$ positions. Change frames by
duality at the $A_2$ positions to obtain $A_1$ throughout the
base tuple. Its stabilizer now uses no duality. In each component
the plane is fixed and the marked point moves within it.
Over $K_T$ take the plane stabilizer, factor out the product
$W$ of the two-dimensional column radicals and then the product
of the special linear plane groups, leaving $R'$. Each special
plane group embeds by the nonempty complement. The remaining
parameters over $K_T$ are abelian, and flag-preserving lifts
exist by the plane groups. Use
$R'\times C_m\times C_{(q-1)^d/2}$ at multiplicity three,
admissible since $m|K_T|=|K|$ is even. No plane indices are
needed. Variant 3 of Lemma~\ref{cl:move} applies since each
column action is the semilinear plane action times an inverse
scalar, up to factor permutations. This completes the proof of
Proposition~\ref{cl:linear}.\hfill$\square$

\subsection{Symplectic and unitary extensions}

\begin{proposition}\label{cl:polar}
One may add all simple projective symplectic and unitary factors
to Proposition~\ref{cl:linear}.
\end{proposition}

Use increasing dimension $n\ge4$, with $\mathrm{PSp}_4(3)$
represented as $\mathrm{PSU}_4(2)$. At each step
Lemmas~\ref{cl:symbase} and~\ref{cl:unitbase} give the simple
inputs. As in Proposition~\ref{cl:linear} it remains to construct
$F_5,F_8$ for the new residual sections. The trivial $K$ case
with $Z=1$ is already known. At $\mathrm{PSU}_4(2)$ with
$K=1$ the only other possibility is the perfect double cover
$\mathrm{Sp}_4(3)$ by Lemma~\ref{cl:input}, treated in
Lemma~\ref{cl:symbase}. First take semilinear similarities
on the components. The additional actions in symplectic
dimension four in even characteristic are handled below at
the same induction step.

\subsubsection{Point positions}

Put $Q=q$ in symplectic type and $Q=q^2$ in unitary type.
Choose a hyperbolic pair $e,f$ with perpendicular space $D$.
Use the stabilizer $P=V\rtimes H$ of the isotropic point
$\langle e\rangle$ in the simple group. Its diagonal group
$H$ has scalar $a$ on $e$, an isometry on $D$ and inverse
dual scalar on $f$, with total determinant one modulo scalars.
The map from $V$ to $D$ reading the middle component of the
image of $f$ is onto and additive. Its kernel has order $q$
by the form calculations above. Thus $|V|=qQ^{n-2}$, with
noncyclic Sylow $2$-subgroups in even characteristic.

There are three positions by basis extension, with determinant
corrected in the unitary case by scaling a hyperbolic pair.
For the fixed point use $s=1$. For a nonperpendicular point
use the rank-one Weyl matrix on $e,f$ in the special group.
Both have $H_0=H$ and transversal size one in
\eqref{cl:decomp}. In the second case $P\cap sPs^{-1}=H$
since both lines and their common perpendicular are preserved.

For a different perpendicular point choose a second hyperbolic
pair $e',f'$ in $D$. Use the Weyl matrix on $e,e'$ and its
dual on $f,f'$ as $s$. Let $H_0$ fix the four lines in order,
with isometry block of size $n-4$. If $U$ is the radical for
$e'$ in the middle group, then $H\cap sPs^{-1}=UH_0$ and
$U\subseteq sVs^{-1}$. Also $V_0=V\cap sVs^{-1}$ has order
$Q$. Indeed $f$ is middle for the second decomposition so
its image must be $f$ plus a multiple of $e'$. Every such
choice works with the corresponding dual addition to $f'$.
To fix $\langle e'\rangle$ in $P$ one first imposes the
condition on $H$ by projection modulo $e$, then requires the
middle parameter in $V$ to be perpendicular to $e'$. Thus
\[
 |P\cap sPs^{-1}|=|V||U||H_0|/Q=|V_0||U|^2|H_0|,
 \qquad |U|=qQ^{n-4}.
\]
The index $[H:UH_0]$ counts isotropic points in $D$, since the
scalar $a$ absorbs the unitary determinant. Absorb $U$ through
$s$ and count as in \eqref{cl:decomp}.

In all positions $s$ normalizes $H_0$, $s^2\in H_0$, and
$VsV,VsV,Vs^{-1}V$ have a seed. Use the lower left entry
calculation in $\mathrm{SL}_2(q)$ on the first pair or in
$\mathrm{SL}_2(Q)$ on $e,e'$ with its dual action. The upper
shifts lie in $V$.

For each orbit of tuples extend the product of $H_0$ over $K_T$
to $R$ with semilinear similarities matching the ordered lines
and middle spaces. Correct transports by the special group via
basis extension as above, scaling paired lines separately for
the similarity factor. These transports normalize $V$ and
preserve the transversal subgroups, and $s$ normalizes $R$
by permutation of the marked lines. The right-transversal
argument for \eqref{cl:decomp} applies. Use
$R\times C_m\times C_l$ with product transversal size $l$,
Lemma~\ref{kit:orbit} and the twist of Lemma~\ref{kit:twist}.
In odd characteristic use Lemma~\ref{kit:odd} and in even
characteristic take full preimages at the matching stage.

The auxiliary factors are earlier ones from the smaller middle
blocks, including all three-dimensional unitary groups, solvable
parameters and $K_T$. Evenness follows from $K$ or the retained
$Z$ in odd characteristic. At $K=1$ in even characteristic the
remaining nontrivial centers are in dimension six at $q=2$,
where the smallest middle special group contains
$\mathrm{SL}_2(2)$. Every middle special group of dimension at
least two embeds by fixing the distinguished pairs pointwise
and supplies a factor three. The remaining patterns are entirely
perpendicular with the following torus orders per position:
\[
\begin{array}{c|c}
 \mathrm{PSp}_4(q)&(q-1)^2/(2,q-1)\\
 \mathrm{PSU}_4(q)&(q^2-1)^2/((q+1)(4,q+1))\\
 \mathrm{PSU}_5(q)&(q^2-1)^2/(5,q+1).
\end{array}
\]
These follow by counting the two scalars with the determinant
condition, which determines the last unitary entry in dimension
five. In symplectic dimension four the transversal size is $q+1$.
Thus multiplicity one suffices outside characteristic three.

If multiplicity three is needed, map each $V$ onto
$D/\langle e'\rangle$ and let $N$ be the product kernel.
The prime-field dimension of the image is at least two by
the quadratic field in unitary type and by the separate treatment
of $\mathrm{PSp}_4(3)$ in symplectic type. The two endpoint
coordinates modulo $N$ are well defined because both stabilizer
projections are $V_0$ in each component, preserved by $R,s$.
Apply Lemma~\ref{kit:trit}. After shifts the fibers are $N$
double cosets with seeds and equal sizes $|N|^2/|V_0|$ in
product notation by normality in $V$ and containment of the
projections. Use Lemma~\ref{kit:matching} for odd $N$.

\subsubsection{The symplectic quadrangle}

\begin{lemma}\label{cl:quadinput}
For $S=\mathrm{Sp}_4(q)$, $q=2^f\ge4$, the multiplier is
trivial and the automorphisms are inner times powers of a
graph-field map $\tau$ whose square is squaring on parameters.
In a split Borel $B=UT$ the map preserves $T$, interchanges
the simple root groups and interchanges the two nonsimple
positive root groups. It acts by squaring on one length and
by identity on the other. The four positive root groups have
additive parameters in $\F_q$. Only the two simple groups
can have a nontrivial commutator, with the central cross terms
bilinear over $\F_2$. A simple reflection $r$ fixes a nonsimple
root $C_r$ and exchanges the other simple root $h$ with $C_h$.
Weyl lifts permute root groups and $T$ acts by scalars.
\end{lemma}
For the graph-field map see \cite[p.~242]{nikolovsegal}, \cite[Chapter 12]{carter} and
\cite[Theorem 2.5.12]{gls3}. For the commutator, torus and Bruhat
formulas see \cite[Theorem 5.2.2, Section 7.1 and Corollary 8.4.4]{carter}. The multiplier is
also covered by Lemma~\ref{cl:input}.

Now $G=S^d\rtimes K$, with $K$ even of order prime to three,
acting by permutations and powers of $\tau$. Indeed the standard
outer representatives form a subgroup, so the description by
pairs in Lemma~\ref{kit:components} gives this splitting.
For each physical quotient and each coordinate choose at one
end an orientation, meaning an omitted simple root $r$. Carry
it to the other end by the actual diagram transport. Write $E$
for the product of the nonsimple groups and $V_r$ for $E$
times root group $r$, elementary abelian of order $q^3$.
Retain both orientations provisionally. Each will receive half
of its labels.

In the parabolic omitting $r$ use the point calculation or its
image under $\tau$. The fixed, intermediate and opposite positions
have representatives $1,r,rhr$ in reflection notation. The
shift group is $V_r$ even after the transversal and Levi choices,
which normalize it. Its two-end stabilizer graph has binary
dimension $3f,f,0$ respectively by intersection with the Weyl
conjugate. In the intermediate position the $q+1$ indices at
each end are the retained projective line. One is the distinguished
Borel point. The Bruhat word starts at that end with $r$ for
this point, with $h$ otherwise, since multiplication by the
other retained Bruhat cell adds a letter there. The intermediate
words are $r,hr,rh,hrh$. The opposite words are $rhr$ and the
longest word.

For even $f$ remove $B$ from the fixed positions and keep it
once without orientation. The remaining fixed word $h$ uses
shifts $V_h$ and cells $V_h t h V_h=U t h U$, $t\in T$.
The other simple group can be pushed through $h$ into $V_h$,
and each side has size $q^5$. Use the torus without a transversal
and the rank-one seed on $h$. The stabilizer graph has dimension
$f$. Here $3\mid q-1$.

\paragraph{Choosing halves.}
On a physical pair with fixed direction and fixed $K$ label,
one bit on each oriented component assigns one orientation or
the other at the first end, determining both ends. We construct
one function affine on cells for both choices. A nonzero reading
on a field parameter means $\mathrm{Tr}(bx)$ over $\F_2$ with
$b\ne0$.

On $UtwU$ with $w\ne1$ write the two $U$ multipliers with the
second inverted. At each end order the root starting the word
first, the central parameters next and the other simple root
last. The stabilizer projections use the positive roots remaining
positive across $w$ and omit the first root. Right multiplication
by this stabilizer therefore adds the parameters in this order.
A sum of readings descends if readings on matched roots agree
through their torus and Weyl transport. Shifts from either
radical change the parameters affinely since only one simple
parameter varies and the cross terms are binary bilinear.
The first simple reading is free and is its actual shift
coefficient for the radical of that letter. The $E$ coefficients
are unchanged for either radical.

For length at least two, applying the two reflection permutations
shows no root of $E$ is matched to $E$. Prescribe both $E$
coefficients freely at both ends. On a single letter $r$ only
$C_r$ is matched within $E$, while $C_h$ matches the other simple
root across the edge. Give $C_r$ coefficient zero and $C_h$ an
independent nonzero coefficient at each end. Set forced simple
readings accordingly.

For odd $f\ge3$ at each vertex number distinct nonzero readings
by its at most seven neighbors. Use that neighbor's reading on
$C_h$ for a single $r$, and on both $E$ coordinates for longer
words. For even $f$ give distinct pairs of nonzero $E$ readings
to neighbors on longer words, possible since $(q-1)^2\ge9$.
For single $r$ distinguish neighbors by the pair of coefficients
on $C_h$ and $r$, possible since $q(q-1)\ge12$. In this case
a single letter always uses the radical of that letter, including
the modified fixed position.

For odd $f$ the identity word remains. On $ut\in B$ at fixed $t$
read the root parameters of $u$ linearly. This is affine in
shifts at both ends since the varying simple parameters belong
to the same root after transport. Partition the physical points
into at most four classes of size at most two. Within a class
use zero $E$ readings and nonzero readings on both simple roots.
Between classes use the following nonzero $E$ coefficients.

Take logarithms of both coefficients modulo $N=q-1$. Transport
between ends is affine, with linear part a common power of two
times the identity or an off-diagonal matrix with entries $1,2$
in fixed length order, up to common scaling. Torus factors translate
logarithms, and field powers induce inverse powers on trace
coefficients. The off-diagonal matrix squares to twice the identity.
Every prime $p\mid N$ is at least seven for odd $f$, so its projective
action on row directions modulo $p$ has at least four orbits.
Choose a row per class in distinct orbits at every prime, lifting
modulo $N$ by the Chinese remainder theorem. At each endpoint
prescribe the dot product of the class row with its coefficient
logarithms to be a residue distinct for each neighbor. This is
possible simultaneously since after transport the two rows are
independent modulo every prime divisor of $N$.

Thus the incident forms are independent in every matched triangle.
For a fixed position at odd $f$ only identity and a single letter
can occur, the latter determined by the orientation. Their
$E$ supports distinguish the kinds, including zero support which
can occur at most once at the vertex and still gives a nonzero
simple reading. Elsewhere the identity is absent. Longer words
and single letters are separated by support, and neighbors of
the same kind by the choices above. These comparisons are on
the actual physical subgroup at the vertex and survive its
common frame change.

\paragraph{Restoring the orientations.}
Use tuples of oriented positions and the unoriented symbol when
available in Lemma~\ref{kit:orbit}. Choose pure transports to
each tuple. Over $K_T$ use standard data on the second orientation
obtained by applying $\tau$ to the first, consistent since $\tau^2$
is a field map. Use the entire $B$ as template factor without
shifts at unoriented coordinates. Elsewhere use the common Levi
and transversal of the point calculation, with the modification
above, extending their product by $K_T$. The Weyl representatives
normalize this extension since the words agree after transport.
The intermediate position uses $T$ and $q+1$ indices, the opposite
and unchanged fixed positions a Levi containing $\mathrm{SL}_2(q)$,
and the modified fixed position $T$. Thus the template including
both index groups has order divisible by three and even by $K$.
It has earlier factors. Use the twist and orbit rules at
multiplicity one.

At a vertex both incidences use the same transversal. Removing
the vertex transports aligns the coordinates with identical cell
dimensions on the three edges. Use Lemma~\ref{kit:affine} with
$n=3f\ge6$ independently on each oriented coordinate, retaining
the given seed on unoriented ones. Restore the frames. Each
oriented cell occurred once before halving, and the common bit
retains each actual label in exactly one copy. This completes
Proposition~\ref{cl:polar}.\hfill$\square$

\subsection{Orthogonal factors}

\begin{lemma}[Orthogonal group data]\label{cl:orthdata}
In the ambient dimensions $n\ge7$ for odd $q$ and even $n\ge8$
for even $q$, $\Omega$ is the commutator subgroup of the full
isometry group. Its cosets are detected by determinant and
spinor norm in odd characteristic (index four), and Dickson
invariant in even characteristic (index two). Automorphisms of
the projective simple group come from semilinear similarities
except for plus type in dimension eight. There the similarity
subgroup is the preimage of a point stabilizer in the diagram
action on three terminal nodes.

Odd dimension in even characteristic gives symplectic groups.
In odd characteristic dimensions three and five give projective
groups $\mathrm{PSL}_2(q)$ and $\mathrm{PSp}_4(q)$ respectively.
In dimension four the split and nonsplit groups have the two
rank-one factors over $\F_q$ and the rank-one factor over
$\F_{q^2}$ respectively, up to scalars and solvable layers.
Dimension six gives $\mathrm{PSL}_4(q)$ or $\mathrm{PSU}_4(q)$.
\end{lemma}
For the isometry quotients see \cite[Theorems 11.43, 11.45, 11.50 and
11.51]{taylor} and the statement on finite fields that follows them, for the low
dimensions \cite[Proposition 2.9.1]{kl}, and for the automorphisms
\cite[Theorem 2.1.4]{kl} and \cite[Theorem 2.5.12]{gls3}.

\begin{proposition}\label{cl:orth}
One may add all simple orthogonal composition factors to
Proposition~\ref{cl:polar}.
\end{proposition}
\begin{proof}
Induct on the natural dimension, treating both signs in even
dimension. First construct the four fillings on each new simple
group. Work in $\Omega$ modulo its scalar center. Let $e,f$ be
a hyperbolic pair with polar pairing one, $D$ its perpendicular,
$Q$ the form and $\beta$ its polar form. The stabilizer of
$\langle e\rangle$ is $P=V\rtimes H$, with $H$ preserving the
two lines individually. Directly from the form, $V$ is additive
on $D$ with $u_x$ fixing $e$ and acting by
\[
 f\mapsto f+x-Q(x)e,\qquad
 y\mapsto y-\beta(x,y)e\quad(y\in D).
\]
Indeed these translations lie in $\Omega$. The abelian quotient
kills translations by differences of isometric vectors in $D$.
Their span is all of $D$, since a functional annihilating the
differences is constant on nonzero singular vectors by transitivity.
The constant vanishes by adding two independent perpendicular
singular vectors. Such vectors exist by Witt index at least two
in $D$, and the singular vectors span $D$ by completing hyperbolic
pairs. In even characteristic the span assertion also holds over
the prime field since the set of differences is stable by scalar
multiplication. The second-pair translations with restricted
parameter are obtained by conjugacy.

The three positions of a second singular point are fixed,
nonperpendicular and different perpendicular. Witt extension
can be corrected into $\Omega$ on the complement of one or
two hyperbolic pairs. Its dimension is at least three and it
contains a hyperbolic pair. Reflections of either norm class
in odd characteristic, or a symmetry of Dickson invariant one
in even characteristic, realize all required cosets. This also
gives transitivity on ordered hyperbolic line frames.

At the fixed point use $s=1$. For the nonperpendicular position
choose $x\in D$ with $a=Q(x)\ne0$. Let $u=u_x$ and let $v$
be the opposite translation of parameter $x/a$, reversing
$e,f$ in the formula. Substitution gives $s=uvu$ with
\[
 e\mapsto-f/a,\qquad f\mapsto-ae,\qquad
 y\mapsto y-\beta(x,y)x/a\quad(y\in D).
\]
Thus $s^2=1$, $sus=v$ and $v\in VsV$. The triple $s,us,v^{-1}$
is a seed. Here $P\cap sPs^{-1}=H$. In both positions take
$H_0=H$ with one transversal index.

At a perpendicular point choose a second pair $e',f'$ in $D$.
Use the Weyl matrix on $e,e'$ and its inverse transpose on
$f,f'$. The upper group lies in $V$ by taking $x$ a multiple
of $f'$. The opposite is in $\Omega$ by conjugacy. Together
they supply the rank-one seed by Lemma~\ref{cl:move}. Let $H_0$
fix the four lines individually. Then $H\cap sPs^{-1}=UH_0$
with $U$ the translations at $e'$ in $D$, of order $q^{n-4}$
and contained in $sVs^{-1}$. We have $|V_0|=q$ for
$V_0=V\cap sVs^{-1}$ since inspection of $f$ requires exactly
$x\in\langle e'\rangle$. Projection modulo $e$ first forces
the condition on $H$ and then $\beta(x,e')=0$, giving
\[
 |P\cap sPs^{-1}|=(|V|/q)|U||H_0|=|V_0||U|^2|H_0|.
\]
In all positions $s$ normalizes $H_0$ with $s^2\in H_0$.
Formula~\eqref{cl:decomp} follows by absorption and counting.

The residual space of dimension $n-2$ or $n-4$ contributes
its $\Omega$ acting trivially on the displayed pairs, so
no further scalar is lost. In dimension three use
$\mathrm{PSL}_2(q)$ including $A_4$ at three. In larger
dimensions take a nonsingular four-space. Split type supplies
two $\mathrm{SL}_2(q)$ groups modulo at most a shared scalar
two, and nonsplit type supplies $\mathrm{PSL}_2(q^2)$ up to
central lift. In the split binary case use the order $36$
subgroup $\mathrm{SL}_2(2)\times\mathrm{SL}_2(2)$ acting by
rows and columns on two by two matrices with determinant form.
The generating row and column additions are root translations
at singular basis vectors as above, hence lie in the ambient
$\Omega$. This inclusion is important since the commutator of
the four-dimensional split binary isometry group alone has
order $18$. Thus every $H_0$ has order divisible by twelve
and noncyclic Sylow $2$-subgroups. Its composition factors are
earlier by Lemma~\ref{cl:orthdata} and induction. Take its four
fillings with Latin transversal indices and the twist of
Lemma~\ref{kit:twist}. The shifts in $V$ admit matching since
$V$ is odd or elementary abelian of dimension at least five.
This proves the simple inputs.

Apply Propositions~\ref{red:paired} and~\ref{red:residual}.
In dimension eight plus type the component stabilizer induces
a diagram group of order prime to three since it factors
through a subgroup of $K$. It fixes a terminal node. Choose
a frame taking that node to the polar point node and propagate
the frame along the components. Hence all transports may be
taken to be semilinear similarities.

On a base tuple extend the product $H_0$ by $K_T$ preserving
the distinguished lines in order. The lifts exist by frame
transitivity. The product $s$ normalizes this group $R$ since
it permutes the lines identically on like positions. Also $R$
normalizes $V$ and preserves the endpoint partitions. Thus
the right-transversal argument of \eqref{cl:decomp} and
Lemmas~\ref{kit:orbit} and~\ref{kit:twist} apply with
$R\times C_m\times C_l$. Use Lemma~\ref{kit:odd} in odd
characteristic and Lemma~\ref{kit:preimage} in even
characteristic. The order and Sylow conditions follow from
the middle groups, and $K_T$ adds only factors of order prime
to three. This gives the remaining two fillings.
\end{proof}

\section{Exceptional factors}\label{exc:section}

The groups that remain are the exceptional groups of Lie type and the
Tits group. We again use double cosets of a parabolic subgroup. There are
only four or five of them, and each contains a product of commuting root
reflections that supplies the triples. We first treat $F_4$, $E_6$,
${}^2E_6$, $E_7$ and $E_8$ together, then $G_2$ and ${}^3D_4$, then the
large Ree groups, and last the Tits group. For $F_4$ in characteristic
two and $G_2$ in characteristic three some automorphisms exchange two
classes of parabolic subgroups. There we use both classes and divide
the elements between them.

\subsection{A parabolic calculation}

We use simple central quotients of groups of Lie type and their
relative Weyl groups. For comparison with the choice of double
cosets for complete mappings see \cite[Lemma 18]{wilcox}.

\begin{lemma}[Root group data]\label{exc:input}
Use the relative Bruhat decomposition with standard parabolics
$P=V\rtimes H$ consisting of unipotent radical and Levi subgroup
and with Weyl representatives normalizing the torus.
Positive root groups have unique ordered product coordinates,
with positive closed sets giving the corresponding unipotent
subgroups. Standard Levis are generated by the torus and the
root groups of their subsystems. The rank-one groups for split
roots are images of $\mathrm{SL}_2$ over the root field. For
a diagram orbit of mutually commuting absolute rank-one groups
the fixed diagonal uses the corresponding extension field.
Root groups for nonopposite roots commute when no positive
integral combination involving both is a root. For the ordinary
actions we use inner, diagonal, field and ordinary diagram
automorphisms, representing diagonal classes by the adjoint
torus. Additional graph actions are specified separately below.
\end{lemma}
See \cite[Theorem 2.5.12]{gls3} for automorphisms. For the
commutator formula see \cite[Theorem 5.2.2]{carter}, for the torus
\cite[Section 7.1]{carter}, and for the normal form
\cite[Corollary 8.4.4]{carter}. The twisted groups are treated in
\cite[Propositions 13.5.3, 13.6.1 and 13.6.3, Theorems 13.7.2 and
13.7.4]{carter}.

\begin{lemma}\label{exc:parabolic}
Let $s$ lift a relative Weyl involution or the identity, with
$s^2$ in the torus. Put
\[
 H_0=H\cap sHs^{-1},\qquad A=H\cap sVs^{-1},\qquad
 V_0=V\cap sVs^{-1}.
\]
Then $H\cap sPs^{-1}=AH_0$ and
\[
 |P\cap sPs^{-1}|=|H_0||A|^2|V_0|.
\]
For representatives $t_i$ of left cosets of $AH_0$ in $H$
one has
\[
 PsP=\coprod_{i,j,\ h\in H_0}t_i Vh sVt_j^{-1}.
\]
\end{lemma}
\begin{proof}
For parabolics containing a common torus use the product
decomposition into the four intersections of the Levis and
radicals \cite[Proposition 3.4.8]{dignemichel}. The two mixed
groups are conjugate by $s$ since $s^2$ lies in the torus.
The multiplication decomposition is unique and the four groups
are stable under the defining endomorphism, so it restricts to
fixed points. The central kernel lies in both Levis and divides
only the common Levi order. As in \eqref{cl:decomp} absorb
the mixed groups through $s$ into $V$, then count using cell
size $|V|^2/|V_0|$.
\end{proof}

In a simple group use a template on $H_0$, optionally times
$C_l$ for $l=[H:AH_0]$. For extensions use the notation of
Proposition~\ref{red:residual} and take a base tuple of positions
under $K$, of orbit size $m$. Extend the product of common
Levis by the indicated transports over $K_T$ to $R$, taking a
factor $C_m$ and optionally $C_l$ with product index $l$.
When the transports preserve $V$ and the transversal subgroups
and the product $s$ normalizes $R$, the right-transversal
argument of \eqref{cl:decomp} and Lemmas~\ref{kit:orbit}
and~\ref{kit:twist} apply. We give seeds in
$VsV,VsV,Vs^{-1}V$ in each application. For odd characteristic
include the full central preimage of $R$ and lift by
Lemma~\ref{kit:odd}. In even characteristic take full preimages
in Lemma~\ref{kit:preimage} at the matching step.
For the simple inputs construct the four fillings and then
use Proposition~\ref{red:paired}, leaving only five and eight
in the residual case.

\subsection{The highest long root}

\begin{lemma}\label{exc:roots}
Take the parabolic defined by the highest long root $\theta$
in the absolute root system, with $V$ from roots of positive
inner product with $\theta$ and Levi roots perpendicular to it.
Use the diagram involution $\sigma$ for $\,{}^2E_6$. For a Weyl
image $\beta$ of $\theta$ put $i=2(\theta,\beta)/(\theta,\theta)$.
There are five positions, one for each $i=2,1,0,-1,-2$.
The common Levi has the following semisimple types up to
central quotients.
\[
\begin{array}{c|ccc}
 & i=\pm2 & i=\pm1 & i=0\\ \hline
 F_4 & C_3 & A_2 & B_2\\
 E_6 & A_5 & A_2+A_2 & A_3\\
 {}^2E_6 & {}^2A_5 & A_2(q^2)& {}^2A_3\\
 E_7 & D_6 & A_5 & D_4+A_1\\
 E_8 & E_7 & E_6 & D_6
\end{array}
\]
Each position has a representative which is a product of
reflections in mutually strongly orthogonal positive radical
roots, with the set stable under $\sigma$ in $E_6$.
\end{lemma}
\begin{proof}
The stabilizer of the dominant $\theta$ is generated by the
simple reflections fixing it. Thus the positions are Levi Weyl
orbits on the orbit of $\theta$, taking diagram-fixed Weyl
groups in the twisted case. Use edges $12,23,34,35,56$ for
$E_6$, adjoining $67,78$ as appropriate. For $F_4$ take the
chain with squared lengths $4,4,2,2$. In each row below use
no reflections for $i=2$ and reflection in $\theta$ for $i=-2$.
The last three columns list reflecting roots with one digit
per simple coefficient.
\[
\begingroup\setlength{\arraycolsep}{3pt}
\begin{array}{c|c|c|c|c}
 &\theta&i=1&i=0&i=-1\\ \hline
 F_4&2342&1000&1110&1220,1232\\
 E_6&123221&001100&011100,001110&111110,011111,123121\\
 E_7&2342321&1000000&1000000,1221100&1221100,1221221,1242321\\
 E_8&24635432&11101111&11101111,01111111&01111111,12423211,24635431
\end{array}\endgroup
\]
The following algorithm verifies the tables. Close the simple
roots under the reflections $x\mapsto x-2(x,a)a/(a,a)$ and
take the positive root of greatest height. The long-root orbit
sizes are $24,72,126,240$. For each displayed product check
orthogonality and positive pairing with $\theta$, excluding
two short roots together in $F_4$. By lengths these conditions
exclude roots involving nonzero integral multiples of both
members of any pair. Apply the product to $\theta$ and close
the image under the simple reflections fixing $\theta$. The
result is precisely the slice with the indicated $i$. In $E_6$
the involution exchanges $1,6$ and $2,5$. Count the fixed roots
directly, obtaining $24$. Reflections in fixed roots give all
$24$ starting at $\theta$. For each slice use perpendicular
fixed reflections and products on diagram-paired simple Levi
roots to obtain all fixed roots of that slice. These operations
belong to the fixed Weyl group, proving both orbit assertions
there. Finally take the positive roots perpendicular to both
$\theta$ and the image, removing sums of two such roots. Their
Gram matrices give the first table. In the folded row the
diagram reverses the $A_5,A_3$ chains and interchanges the
two $A_2$ components.
\end{proof}

Take $s$ to be the product of rank-one Weyl lifts. A fixed
root gives an image of $\mathrm{SL}_2(q)$, absorbing a possible
parameter sign by choosing a nonzero fixed parameter in its root
line. For a diagram pair the absolute rank-one groups commute
and one determines the other under Frobenius, giving an image
of $\mathrm{SL}_2(q^2)$. All upper groups lie in $V$. The lower
left entry calculation of Lemma~\ref{cl:move} gives the required
seeds by multiplication of commuting seeds, using the identity
at $i=2$. Also $s^2$ is in the torus and $s$ normalizes $H_0$.
In even characteristic $V$ contains a four-group, using $\theta$
and another radical root, chosen diagram-fixed in the twisted case.
These groups commute by lengths and positive pairing and survive
the central quotient.

Proceed in table order. All common Levis have earlier nonabelian
factors and order divisible by twelve with noncyclic Sylow
$2$-subgroups by their displayed root groups. At $B_2(2)$ use
$\mathrm{Sp}_4(2)$ with alternating factor $A_6$. Thus the procedure
after Lemma~\ref{exc:parabolic} gives all four simple inputs.
For the residual groups first allow ordinary actions only.
Use common Levi maps times torus, field and diagram representatives
over $K_T$. Positions are fixed by the standard outer maps since
both $\theta$ and the chosen $\beta$ are diagram-fixed. These maps
preserve $V,H_0,AH_0$. Products of chosen outer representatives
differ from the representative of their product by inner torus
elements. Indeed an inner discrepancy preserving both opposite
standard Borels lies in their intersection, the torus. This
gives exactly the required kernel in $R$. Field and diagram
actions preserve the selected Weyl element and diagonal actions
only scale root parameters. Thus conjugation by $s$ introduces
only inner torus discrepancies and normalizes $R$. The auxiliary
groups have the required orders and earlier factors since $K_T$
has order prime to three. This proves the residual assertion
for ordinary actions. We complete the $F_4$ step for exceptional
graph actions below before using the full table as a composition
result.

\subsection{The two end parabolics of \texorpdfstring{$F_4$}{F4}}

\begin{lemma}\label{exc:fdata}
For $F_4(q)$, $q=2^f$, the multiplier is trivial for $q\ge4$
and cyclic of order two at $q=2$. The automorphisms are inner
times powers of the exceptional map reversing the diagram and
interchanging lengths, with square the field squaring map.
This sends each root group to the dual root group with parameter
map the identity or squaring according to length.
\end{lemma}
See \cite[Theorem 5.1.4 and Table 5.1.D]{kl} and
\cite[Theorem 2.5.12]{gls3}.
For the action on root parameters see \cite[p.~242]{nikolovsegal}, and
for the root strings used below \cite[Theorem 5.2.2]{carter}.

For the residual case in even characteristic orient each
coordinate by omitting node $1$ or $4$, carrying the orientation
by the actual graph transport as in Proposition~\ref{cl:polar}.
Work first in $\overline G$. Every coordinate uses the five
positions of Lemma~\ref{exc:roots} or their images, with two
formal orientations until the final selection. We give a common
bit on each physical pair and component at fixed $K$ value,
read in one fixed direction.

\paragraph{The common radical.}
Let $V_1,V_4$ be the end radicals, $D=V_1V_4$, $C=V_1\cap V_4$.
Their positive root sets require first coordinate positive,
last positive, either, and both respectively. The counts and
distinguished roots in the notation of Lemma~\ref{exc:roots} are
\[
\begin{gathered}
 (|{\Phi}_{V_1}|,|{\Phi}_{V_4}|,|{\Phi}_D|,|{\Phi}_C|)
   =(15,15,20,10),\qquad \Phi_{Z_*}=\{2342,1232\},\\
 \Phi_C\setminus\Phi_{Z_*}=
 \{1111,1121,1122,1221,1222,1231,1242,1342\}.
\end{gathered}
\]
Here $Z_*$ is the product of the two top root groups. They are
central in $D$ by the highest root and its graph image. Each
radical modulo its own top is elementary abelian, since the only
root of first coefficient two is $2342$, and the other case is
its image. Thus $D/Z_*$ has two abelian radical images,
$C/Z_*$ is central elementary abelian of dimension $8f$, and
$D/C$ is elementary abelian. The Levi $H$ at nodes $2,3$
preserves these groups.

For defining bits only, use double cosets $DgD$ with
$g=h_1wh_2$, $h_i\in H$ and $w$ minimal on both sides modulo
the middle Weyl group. These follow from the parabolic Bruhat
decomposition for $D\rtimes H$. Remove the $h_i$ in the endpoint
frames and account for any pure transport separately. The
stabilizer of $w$ under two $D$ shifts matches exactly the
root groups carried into $D$ across $w$.

For $w\ne1$ allow a linear reading on $C/Z_*$ at each end
supported on roots not matched into $C$. These may be chosen
independently. Write the two $D$ multipliers with the second
inverted. At each end order the roots outside the stabilizer
first, then the stabilizer roots in corresponding orders.
Unmatched coordinates are unchanged by simultaneous right
multiplication by the stabilizer. For a selected matched
coordinate add the corresponding reading on its mate, which
is outside $C$ and so adds under multiplication in $D/C$.
By the stabilizer isomorphism the matched coordinate of the
first stabilizer part also adds. The two changes cancel.
Sum the bits at both ends. This uses full root coordinates,
even though neither top is read.

At $w=1$ read the $C/Z_*$ coordinates of the single $D$
parameter in $Dg$ with $g$ normalizing $D$. The two restrictions
are related by the dual action of $g$ including graph and field
transport.

The bit is affine in the two shifts from corresponding end
radicals modulo their respective tops. Indeed in $D/Z_*$
order first the five outside-$C$ groups of one radical, then
those of the other, then $C/Z_*$. Reordering introduces only
central bilinear terms by class two and the elementary abelian
quotients. When one radical varies the other five coordinates
are constant. At identity both shifts vary in the same radical
after transport. Restrictions to $C/Z_*$ are the chosen readings
in physical frames, independently of the starting representative.

\paragraph{Availability for $q\ge4$.}
Enumerate Weyl transformations by closure from the identity
under the four simple reflections. There are $1152$. Require
the images of both middle simple roots under both $w$ and
$w^{-1}$ to be positive. For each surviving word count the
roots in $\Phi_C\setminus\Phi_{Z_*}$ taken outside $\Phi_C$.
The complete frequency table is
\[
\begin{array}{c|rrrrrrr}
 \text{count}&0&3&4&5&6&7&8\\ \hline
 \text{frequency}&1&2&3&6&3&4&14.
\end{array}
\]
Count zero is the identity and three occurs precisely at the
two single letters. Apply the same test to inverse words.
The permitted subspace at the first end annihilates $Z_*$
and $C\cap wCw^{-1}$. Its $H$ translates number at most
$(q+1)^2(q^2+1)$, the flag index of $B_2$. Indeed the positive
Borel of $H$ preserves the intersection since left minimality
takes its positive roots to positive roots under $w^{-1}$.
For a single letter the nonadjacent middle node also preserves
it, since the extra negative group commutes with the simple
lift. This gives the maximal parabolic index $(q+1)(q^2+1)$.
Field maps preserve the standard subspaces and the graph map
permutes the list.

Add dummy points to reach eight. At each vertex mark each
nonzero dual vector on $C/Z_*$ independently and uniformly
by one of the seven neighbors. Use the same marks across
components in the physical frames. We require at each incidence
a permissible reading marked by the neighbor. At identity
the number of endpoint transports is at most $2f|H|$, where
$|H|=(q-1)^2q^4(q^2-1)(q^4-1)$. For a fixed transport the
corresponding vectors at opposite ends are paired bijectively.
Thus the probability of some failure is at most
\[
\begin{aligned}
56\big[&2(q+1)(q^2+1)(6/7)^{q^3-1}\\
 &+30(q+1)^2(q^2+1)(6/7)^{q^4-1}\\
 &+2f|H|(48/49)^{q^8-1}\big].
\end{aligned}
\]
This is below $0.58$ at four and each term decreases under
doubling, since even the last prefactor grows by less than
$2^{17}$ and the respective powers decrease faster. Fix a
successful marking. The two incident restrictions are then
distinct and nonzero at every triangle vertex.

\paragraph{Availability at two.}
Color the physical pairs with seven colors distinct at each
vertex by restricting the one-factorization of eight points
obtained by rotating the matching of infinity with zero and
each nonzero residue modulo seven with its negative. Require
both readings to have the pair color. Identify the dual vectors
on $C/Z_*$ by the eight roots above, low bit first. In order
$0$ through $255$ use the following colors, ignoring entry
zero.
\begin{verbatim}
0345410232010052342356251214262601631151030365162302525252431562
3330605405405530440526223120123324623360550022434103610411654415
4646145060560402624463065401254355162316165113126552632640225112
6363066564425465254042466604521253014044311144500665161403325031
\end{verbatim}

Here are the full tests for the colors. Generate permutations
by dualizing the four middle simple root elements of both signs
and the exceptional symmetry. For $a=\pm\alpha_2,\pm\alpha_3$
send a basis coordinate $x$ to itself plus the coordinates in
the eight-root list among $x+a,x+2a$, omitting short plus
short to long with coefficient two. This is the root string
formula in characteristic two. Terms involving $2x+a$ cannot
survive in the list since their first and last coefficients
are both at least two. The diagram map reverses the nodes
and replaces the coefficient at $j$ by that coefficient
times $(\alpha_j,\alpha_j)/(x,x)$ at $5-j$. Use parity dot
products for the dual maps. The torus is trivial. Closure gives
$1440$ permutations $p$.
\begin{enumerate}
\item For each $p$ the colors of nonzero $x$ having the same
color as $p(x)$ give all seven colors. This treats identity.
\item For each of the thirty words of length at least two take
the coordinate subspace supported on the roots sent outside
$\Phi_C$ in the frequency test. Its nonzero vectors after each
$p$ have all seven colors.
\item For color $i$ and permutation $p$ form the set
\[
 M_{i,p}=\{\lfloor x/8\rfloor:1\le x<128,\
                  \mathrm{color}(p(x))=i\}.
\]
The numbers of distinct sets by color $0$ through $6$ are
\[
 168,\quad171,\quad174,\quad168,\quad159,\quad148,\quad159.
\]
At each color intersect every pair of sets, including a set
with itself. All intersections are nonempty.
\end{enumerate}

The last test treats a single letter. By graph symmetry take
reflection $1$. Of the eight coordinates the first three are
matched outside $C$, the next four fixed and the last sent to
$2342$. The test allows the first three bits to be chosen
independently at the two ends, with the middle four equal and
the last zero. Use the earlier reading for the first three.
For the four fixed coordinates identify the two stabilizer
parts through the reflection and read their product, first
times inverse second. This is invariant under simultaneous
right shifts. We check affineness explicitly.

Modulo the tops the only nonlinear terms are commutators
between different outside-$C$ types. The matched roots outside
$C$ which stay outside $C$ across reflection $1$ are
\[
 1220,\quad0001,\quad0011 ,
\]
all fixed. No outside-$C$ root switches to the other outside
type. Put $1220$ first in the common stabilizer order. It is
the only first-type outside root there. Among the second type
the roots $0111,0122,0121$ cannot contribute with $1220$ to
a fixed coordinate by the root sum test. Thus the only mixed
contributions use $1220$ with $0001$ or $0011$, different
types on both sides. When the same end radical varies at both
vertices one type stays constant. This proves affineness and
leaves the stated restrictions to $C/Z_*$.

\paragraph{Filling the selected halves.}
Apply the oriented orbit construction of Proposition~\ref{cl:polar}
with all coordinates oriented. Use the single-end parabolics
of Lemma~\ref{exc:roots}, taking the graph image of the choices
at node $1$ for node $4$. Its square acts by field maps. The
common Levi templates and their normalizations are those of
the highest-root calculation in aligned frames. Their orders
are divisible by six with only earlier factors, including
$B_2$ with all actions. The bit computed on the larger $D$
cells retains one orientation per physical component.

In one aligned position write $V$ for the end radical, $Z_1$
for its top and $s$ for the selected Weyl lift. Factor $V$ by
$N$ generated by $Z_1$ and also $sZ_1s^{-1}$ if this root
belongs to $V$. This last condition is positive pairing with
the highest root in the long orientation. The subgroup is
normal since $V/Z_1$ is abelian. The common Levi normalizes
both root groups. Transversals and common Levi shifts are
vertex changes common to both incidences, and $V$ shifts
preserve $N$. Thus both incidences use the same subgroup in
physical coordinates.

The bit kills the extra conjugate since its effect on an edge
equals a top shift at the other end. The stabilizer still
projects to a graph between equal-dimensional subspaces. For
the base lift this follows because $s$ identifies the two
copies of $V\cap sVs^{-1}$ and carries the intersection with
$N$ onto itself, both tops when the pairing is positive and
trivial otherwise. These dimensions agree throughout a row.
The distinct nonzero restrictions on $C/Z_*$ prove independence
of the incident forms on the quotient. For $q\ge4$ the dimension
of $V/N$ is at least $13f$. Apply Lemma~\ref{kit:affine}.
The remaining $N$ double cosets have equal sizes by the
stabilizer calculation and product-one representatives by
the shifts. Use Lemma~\ref{kit:matching}, since $N$ contains
the elementary abelian top of order at least four.

For $q=2$ in a fixed single-end position the cell is a radical
coset. Remove coherent vertex representatives, possible since
the Levi preserves the radical and the seed is trivial.
In the common $14$-dimensional quotient by the top take a
two-dimensional subspace in the intersection of the kernels
of the three linear readings. Use its full preimage for $N$.
It is normal of order eight with a four-group quotient, and
the two forms at each vertex remain independent on the new
quotient. The affine and local matching arguments apply.
This choice can be made separately on each triangle. At
pairing one $N$ already has order four and is noncyclic by
the commuting root groups. In the remaining positions the
top of order two has free endpoint coordinates since it
misses the opposite radical. In the centerless case fill
these coordinates by a Latin square.

If a central kernel survives in $L$, it has order two by
Lemma~\ref{exc:fdata}. Use the full preimage of the product
of the chosen $N$ groups at the final matching. Even a single
top has a four-group preimage. Indeed a long root belongs
to an elementary abelian group of order eight whose nonidentity
elements are conjugate. Use the three first-row groups of a
long-root $A_3$ subsystem of $D_4$ containing the root after
conjugation. These are transvections in $\mathrm{SL}_4(2)$
and all their nonidentity products are transvections. Short
roots follow by the exceptional symmetry on the base group.
Squaring lifts defines a quadratic function on this binary
three-space into the central kernel by the class-two product
formula. It is constant off zero by conjugacy, hence zero
since the sum of a binary quadratic over a three-space is
zero. Thus the top lifts to involutions. For larger products
a noncyclic quotient suffices. Lemma~\ref{kit:preimage} now
finishes the matching.

\begin{proposition}\label{exc:high}
All simple $F_4,E_6,{}^2E_6,E_7,E_8$ factors may be added to
Proposition~\ref{cl:orth}, with arbitrary actions.
\end{proposition}
\begin{proof}
Use the highest-root construction in table order, applying
the preceding two-orientation argument at the $F_4$ step
whenever the ordinary transports do not suffice.
\end{proof}

\subsection{The relative hexagon}

\begin{lemma}\label{exc:hexdata}
For $G_2(q)$, $q>2$, and $\,{}^3D_4(q)$ the relative roots
have type $G_2$. The long parameter is $q$ and the short
parameter $Q_s$ is $q$ or $q^3$ respectively. The torus has
order $(q-1)(Q_s-1)$. The simple parameters are additive on
the upper unipotent group. Automorphisms are inner and field,
including triality field powers, with an additional graph-field
map in split characteristic three. In this last case the
multiplier is odd and the exceptional map squares to field
cubing. It preserves the split torus, exchanges lengths and
acts on root groups by identity or cubing up to sign. The
torus is the product of the two simple coroot groups of order
$q-1$. Weyl and exceptional maps carry root coroot directions
to their counterparts up to field powers.
\end{lemma}
See \cite[Theorem 2.5.12]{gls3} and
\cite[Theorem 5.1.4 and Table 5.1.D]{kl}.
For the root groups in the triality case see \cite[Table 2.4]{gls3}, and
for the exceptional map \cite[p.~242]{nikolovsegal} and \cite[Chapter 12]{carter}.

Use simple roots $a$ short and $b$ long. Omit $b$ in split
type and $a$ in triality. Write $r$ for the omitted reflection
and $h$ for the retained one. The minimal double coset words
are $1,r,rhr,rhrhr$ by the dihedral group of order twelve.
The simple reflections act on the ordered pair of roots by
$(-a,3a+b)$ and $(a+b,-b)$. Thus the positive reflecting
roots of the three nonidentity words are
\[
\begin{array}{c|ccc}
 &r&rhr&rhrhr\\ \hline
 G_2&b&a+b&3a+2b\\
 {}^3D_4&a&3a+b&2a+b .
\end{array}
\]
Their upper groups are in $V$. Use a rank-one Weyl lift with
the lower left entry seed. In triality the short simple group
comes from three commuting absolute rank-one groups permuted
by the defining map, giving the diagonal over the cubic field.
The common Levi is $H$ at identity and length five, the last
word being longest times $h$. At lengths one and three the
retained root stays positive but leaves the Levi subsystem.
The common Levi is the torus and $AH_0$ is a rank-one Borel
in $H$, of index $q+1$.

For the simple inputs and the residual case with ordinary
transports use Lemma~\ref{exc:parabolic} and the procedure
following it. Field maps preserve the relative Weyl words up
to torus corrections on lifts. The only new template factors
are rank-one linear or solvable, besides those from $K_T$.
When $H$ occurs it contains an image of $\mathrm{SL}_2(q)$,
supplying a factor twelve and noncyclic Sylow $2$-subgroups
except in triality at two. There it has an $S_3$ section and
supplies a factor six, enough at five and eight. For the simple
group in that case use the full solvable parabolic at identity,
with noncyclic Sylow $2$-subgroups from $V$. At length five
use multiplicity two at six and one otherwise.

If only tori occur, include the transversal indices. In odd
characteristic the torus supplies a factor four. Away from
characteristic three its order times $q+1$ supplies a three.
Use multiplicity one if even and multiplicity two otherwise.
In characteristic three use multiplicity three at five and
eight and one at four and six.

\paragraph{Dividing the cells.}
When multiplicity $p=2,3$ is used, project each indicated
radical to the omitted simple parameter. Its prime-field
dimension is at least two except for split $q=3$. It kills
$V\cap sVs^{-1}$ since every nonidentity word has left
descent $r$, so sends the omitted root negative. The kernel
is preserved by the torus and field maps. In the binary
length-five case the intersection is trivial because the word
reverses all radical roots. Use shifts after the Levi choices,
requiring no invariance of the projection under that Levi.

For split $q=3$ at the two intermediate words, the first
$b$-level in $V$ has roots
\[
 b,\quad a+b,\quad 2a+b,\quad 3a+b.
\]
It is an additive quotient since commutators increase level.
Use the first two coordinates. At $bab$ both roots are
reversed, and at $b$ the first is reversed while the second
goes to the retained root $a$. Thus the projection again
kills the intersection.

With endpoint indices fixed the coordinates modulo the product
kernel $N$ are well defined since it contains both stabilizer
projections. Use Lemma~\ref{kit:trit} for three or variant 2
of Lemma~\ref{cl:move} for two on these vector coordinates.
The proof there uses only the two independent readings and a
Latin square on the remaining coordinates. The residual fibers
are $N$ double cosets of equal size with seeds given by the
shifts. Here $N$ is odd or contains a root group of order at
least four, using a further short root in triality. Apply
Lemmas~\ref{kit:matching} and~\ref{kit:preimage} as appropriate.

\subsubsection{Graph actions in characteristic three}

Only the two residual sizes remain. Work with pure graph-field
transports and permutations over $K$, since the center disappears
by Lemma~\ref{exc:hexdata}. Write $U,T$ for the positive
unipotent and torus groups and $w_0$ for the longest word.
Remove the entirely identity tuple of Bruhat words, the subgroup
$(UT)^d\rtimes K$, which has earlier factors and order divisible
by six. On other tuples keep identity and longest words
unoriented with $U$ shifts and $T$ indices. For all other words
allow both choices of omitted reflection $r$, carried to the
other end by actual transport. In each such orientation use
\[
\begin{array}{c|c|c}
 s&\text{cells}&\text{indices per end}\\ \hline
 r,\ rhr &t_i V t s V t_j^{-1}&q+1\\
 h,\ w_0h& U t s U&1
\end{array}
\qquad (t\in T).
\]
Indeed the intermediate words of the parabolic are
$s,hs,sh,hsh$ with additive lengths. The other two words
remain from fixed and opposite after removing the end words.
Use $t_i=1$ or $x_h(c)n_h$ for the retained root parametrization
and Weyl lift. Since these normalize $V$, collecting
$t_i t s t_j^{-1}$ places the cell in a single Bruhat cell
of word $h^\alpha s h^\beta$, where the exponents indicate
nonidentity transversals. Its torus parameter is a fixed
translate of $h^\alpha(t)$.

Let $L_s$ be the coroot torus for each indicated reflection.
Index by $T/L_s$. In the enclosing Bruhat cell the fiber
is a coset of $h^\alpha(L_s)$, using $\alpha=0$ on individual
words. The other orientation gives another direction. Each
is nonzero in $T/T^2\simeq\F_2^2$ by primitivity of coroots.
Choose a binary functional nonzero on both, for each physical
pair, component, fixed $K$ label and non-end word in the target
frame. Its value on the actual Bruhat parameter assigns the
orientation. Each projected index retains $(q-1)/2$ parameters
in its cell. Pure transports preserve coroot directions up
to the indicated permutation and powers, and changes of lifts
only translate parameters. In particular the right transversal
is transported to representatives of the same system up to
torus factors. Moving these through $s$ preserves the variable
direction.

Use the oriented orbit rule with $R$ the product of full
tori extended by pure transports over $K_T$, and $R'$ its
quotient by the product of $L_s$ on oriented positions.
Take $R'\times C_m\times C_l$ at multiplicity three, admissible
since the torus quotients are even. Use rank-one reflection
lifts and for longest a product of commuting lifts on orthogonal
roots. The product $w$ normalizes $R$ and the kernel since
the transported words agree. In increasing physical direction
append $w$ to a lift from $R'$ and retain the prescribed halves.
The orbit rule now gives each retained cell three occurrences.

Lift the vertex potentials coherently to $R$ so increasing
labels before $w$ are $a,b,ab$. On the seed with indices $w$
in all increasing directions, shifts $a,1,w^{-1}b^{-1}w$ give
$aw,bw,abw$. Removing them and the outer indices thus leaves
arbitrary coroot translates in the reflection positions.
Match the retained tuples arbitrarily across the three lists
of equal size. Any three coroot factors give a seed by the
three nonzero lower left entries in the rank-one group. The
upper shifts are in $V$ for intermediate positions and $U$
for individual words. Use the trivial seed at identity and
two commuting seeds at longest.

For the thirds use the following coordinates after the coherent
choices. On intermediate words use the preceding hexagon
quotient, taking its graph image for the other orientation.
For the single letter $h$ use the radical omitting $h$ itself.
Indeed the other simple group moves through $h$ into that
radical, so the radical cell equals $UthU$. At longest the
$U$ endpoints are free, with two simple readings available.

At $w_0h$ the stabilizer projects precisely to $U_h$. Write
$U=VU_h$ for $V$ omitting $r$. The lift of this reflection
in the orthogonal rank-one group and its coroot torus commute
with $U_h$. Refine by one $U_h$ index after removing coherent
potentials. Vertex parameters $0,x,2x$ as $x$ varies give
every index once on each edge by differences, preserving the
rank-one seed. The refinements transport bijectively by torus
and field actions. Only now apply $V$ shifts, whose endpoints
are free since this word reverses all positive roots except
$h$. Use the same first-layer quotient as for the intermediate
positions, including at three.

On the product of the nonidentity coordinates these quotients
have dimension at least two. In fixed transversal frames each
refined index receives three occurrences. Choose the two endpoint
readings of Lemma~\ref{kit:trit} separately per refined cell,
with at most three conflicts per form. The kernel is odd and
contains the stabilizer projections, so matching finishes as
above. Every oriented coordinate retains precisely one copy
of each label.

\begin{proposition}\label{exc:hex}
The conclusion of Proposition~\ref{exc:high} extends to
$\,{}^3D_4(q)$ and $G_2(q)$ for $q>2$ in the latter case.
\end{proposition}
\begin{proof}
The ordinary construction gives the simple inputs and residual
cases with field transports. The preceding construction gives
all remaining graph actions.
\end{proof}

\subsection{The Ree octagon}

\begin{lemma}\label{exc:octdata}
For $\,{}^2F_4(q)$, $q=2^{2a+1}\ge8$, the relative Weyl group
is dihedral of order sixteen, with torus of order $(q-1)^2$.
The simple root groups of orders $q,q^2$ belong to rank-one
linear and Suzuki groups respectively. The Suzuki root group
modulo its center has an additive parameter of size $q$,
equivariant for the torus and field actions. The simple root
parameter projections are homomorphisms on the positive
unipotent group. Automorphisms are inner times field.
\end{lemma}
See \cite{titsoctagon}, \cite[Table 2.4]{gls3} for the root groups,
\cite[Theorem 13.7.4]{carter} for the torus, and
\cite[Theorem 2.5.12]{gls3} for the automorphisms.

\begin{proposition}\label{exc:oct}
The result of Proposition~\ref{exc:hex} extends to the
simple large Ree groups $\,{}^2F_4(q)$ for $q\ge8$.
\end{proposition}
\begin{proof}
Retain the linear node $h$ and omit the Suzuki node $r$.
The minimal double coset words are
\[
 1,\qquad r,\qquad rhr,\qquad rhrhr,\qquad rhrhrhr .
\]
At lengths zero and seven the common Levi is $H$ containing
$\mathrm{SL}_2(q)$. At lengths one, three and five the
reflections move the retained root line, so the common Levi
is the torus with endpoint count $q+1$. Each nonidentity word
reflects in a root with positive group in $V$.

For a Suzuki reflection take an involutory Weyl lift $s$ in
its rank-one group, possible since the torus has odd order.
Take a nonidentity involution $x$ in the opposite root group,
so $x\in sVs$. Rank-one Bruhat gives $x\in VdsV$ for some
torus element $d$. By disjointness in Lemma~\ref{exc:parabolic}
inversion gives $sds=d^{-1}$. The unique torus square root
$b$ of $d$ satisfies $sbs=b^{-1}$. Thus $b^{-1}xb$ lies in
both $VsV$ and $sVs$. Writing it as $sus$ gives the seed
$s,us,(sus)^{-1}$. This also works at a linear reflection.

Use the ordinary parabolic procedure with field transports.
Each occurrence of $H$ supplies divisibility by twelve and
noncyclic Sylow $2$-subgroups. Otherwise $q+1$ supplies three
since $q\equiv-1\bmod 3$. For an odd template order use
multiplicity two with the projection to the omitted root and
then its quotient by the characteristic center. Every nonidentity
word reverses the omitted simple root, so the projection kills
the radical intersection. Its kernel contains another root
group of order at least eight. The binary division of the
hexagon proof therefore applies, with full preimages in the
residual case. All templates have earlier factors. This gives
the simple and residual assertions.
\end{proof}

\subsection{The derived octagon at two}

\begin{lemma}\label{exc:titsdata}
Put $X={}^2F_4(2)$, $S=X'$. Then $S$ is simple of index two,
has trivial multiplier and has full automorphism group $X$.
In the octagon for $X$ the torus is trivial. Number the positive
roots $1$ through $8$, with generators $u_i$ of order four
for odd $i$ and two for even $i$. The simple reflections at
$1,8$ carry the other positive indices to $10-i,8-i$
respectively. The rank-one groups are Frobenius of order twenty
and $\mathrm{SL}_2(2)$ respectively. The positive parameters
have the usual ordered normal form, with simple parameters
additive. In particular
\[
 u_3u_1=u_1u_2u_3 .
\]
\end{lemma}
See \cite[Example 1.3 and Table 1]{octagon} and the entry
for $\,{}^2F_4(2)'$ in \cite{atlas}.

\begin{proposition}\label{exc:tits}
The result of Proposition~\ref{exc:oct} extends to the Tits group.
\end{proposition}
\begin{proof}
Write $\epsilon$ for the quotient bit of $X/S$. The displayed
relation gives $u_2\in S$, hence all even root groups lie in $S$
by conjugacy. The odd generators are outside $S$ since they
are conjugate up to inversion and all root groups generate $X$.
Simple Weyl lifts are conjugate in the rank-one groups to root
involutions, the square of a generator in the Suzuki case, so
belong to $S$.

Retain node $8$ and omit node $1$. Write $H=\mathrm{SL}_2(2)\le S$
and $V$ for the radical on roots $1$ through $7$. Then
\[
 |V|=2^{11},\qquad |V^*|=2^{10}\quad(V^*=V\cap S).
\]
The root-$1$ parameter maps $V^*$ onto $C_4$ by $u_1u_3$.
Its kernel $N$ has order $256$ and contains the squares of
other odd generators. These supply distinct involutions, so
$N$ and $V^*$ have complete mappings.

Use the five positions in $X$ as above. The common Levi is
$H$ at identity and length seven, with trivial common torus
and three endpoint indices in the other positions. At these
intermediate lengths the two reflection permutations give
\[
\begin{array}{c|c}
 \text{length}&\text{roots of }V\cap sVs^{-1}\\ \hline
 1&3,4,5,6,7\\
 3&5,6,7\\
 5&7
\end{array}
\]
Thus the intersection meets the odd coset of $S$ and both
stabilizer projections have zero root-$1$ parameter. A fixed
parity slice of $VsV$ is one $V^*$ double coset. The two
multipliers have prescribed total parity and the stabilizer
can toggle their individual parities together. This remains
true in fixed transversal frames. At parity zero take the seed
$s,us,(sus)^{-1}$ using the involution $u$ of the positive
reflected root group. It belongs to $S$ and $sus\in VsV$
by rank-one Bruhat with trivial torus.

At length seven $s$ fixes the retained root, normalizes $H$
and reverses every radical root. The reflection is conjugate
to reflection $8$, so the reflected root is linear. The same
seed now has positive multipliers in $V^*$. For increasing
labels $a,b,ab$ of $H$, shifts $a,1,s^{-1}b^{-1}s$ give the
indices $as,bs,abs$. In each full cell $VhsV$ the parity-zero
portion consists of two $V^*$ cells with the two endpoint bits
equal, since the intersection is trivial. Shift the three
vertices of the first seed by elements of $V$ outside $V^*$.
This preserves the full cells and toggles both bits since
$H$ preserves $V,V^*$. The two seeds therefore cover both
subcells at each edge. At identity each $H$ label has just
one parity-zero cell.

For the simple inputs use the solvable parabolic $V^*\rtimes H$
at identity. At length seven use $H$ at multiplicity one except
at six points, where we take two. At intermediate lengths use
$C_3$ at multiplicity one at five points and two otherwise,
giving the endpoint indices by common translations. These
multiplicities are admissible. At multiplicity one apply
Lemma~\ref{kit:matching} to the $V^*$ cells.

For two assign complementary halves to the two occurrences
of each cell on a physical pair, separately for each length-seven
subcell. The two endpoint coordinates modulo $N$ are free
and have four values since the $V^*$ stabilizer projections
lie in $N$. At length seven choose the second reference after
toggling and apply $V^*$ shifts after the $H$ choices. No
$H$-invariance of $N$ is needed. Work inside the fixed transversal
frames in intermediate positions. Changes of reference act
by permutations on the four symbols. There are three balanced
unordered bipartitions of four symbols, any two distinct ones
giving independent bits. Use their sums at the endpoints,
choosing each bipartition to avoid at most two conflicts, one
per occurrence, after the reference permutations. At a vertex
the two bits now parametrize its four shifts. One free bit
per edge realizes the prescribed sums, with any two vertices
seeing all three free bits. This exhausts each half modulo $N$.
The remaining $N$ double cosets have equal stabilizer sizes
and seeds, so local matching finishes.

Finally take the residual case $L=S^d$ and $K=G/L$ even,
as trivial $K$ is already treated. By conjugation and projection
we may represent the elements by $K$ labels with factor permutations
and $X$ entries of prescribed parities. Indeed the kernel is
trivial and all inner corrections are available. The parity
vectors obey the permutation cocycle identity. We therefore
use pure permutations formally and impose the parities separately,
without a splitting assumption on $X$.

Multiplication on either side by $V$ preserves the positions
and indices since $H$ normalizes $V$. Use the orbit rule for
permutations of the positions. At the base extend the product
of $H$ at identity and length seven by the pure permutation
action of $K_T$. Take the orbit factor $C_m$ and one $C_3$
for each intermediate coordinate. The template has earlier
factors, is even by $m|K_T|=|K|$ and has a factor three from
any position. Use multiplicity one. The product of length-seven
lifts normalizes the $H$ and permutation group. Apply the
twist to those positions, with identity elsewhere, keeping
the separate intermediate seeds.

On each triangle after orbit translations realize the required
parities of the formal vertex $K$ labels by elements of $V$
at the vertices. Removing them and aligning by permutation
leaves parity zero on each edge by the cocycle identity,
with the same prescribed $H$ and endpoint indices in aligned
frames. Use the parity-zero fillings above, taking both subcells
at length seven. Restore the vertex lifts. Each full cell now
has exactly its required parity slice, since the vertex changes
are bijective and both subcells were taken together.
\end{proof}

\section{Proof of the main theorem}\label{asm:section}

\begin{proof}[Proof of Theorem~\ref{main}]
Necessity was proved in Section~\ref{red:section}. For sufficiency
consider the class of groups whose nonabelian composition
factors belong to a specified list. This class is closed under
normal subgroups and quotients by Jordan--Hölder. The starting
list consists of the simple Suzuki groups, by
Corollary~\ref{red:soluble}.

We spell out why the successive enlargements cover arbitrary
extensions. For each enlarged list the simple inputs for four
and six are available before invoking Proposition~\ref{red:paired}
on that list. A least failure would then have the form of
Proposition~\ref{red:residual}, with $L/Z(L)=S^d$,
$d\in\{1,2,4,5\}$, $Z(L)$ a cyclic $2$-group and $G/L$ of
order prime to three. All nonabelian composition factors of
$G/L$ are Suzuki groups. If $S$ belonged to the preceding
list, the whole group would already be covered. Hence the
only cases needed after the simple inputs are the residual
constructions at five and eight for a newly added $S$. These
constructions include the induced permutations and automorphisms
of its copies and any surviving cyclic center.

Propositions~\ref{r1:binary}, \ref{r1:lineextension},
\ref{r1:unitary} and~\ref{r1:ree} add the projective linear
groups in dimension two, the projective unitary groups in
dimension three and the small Ree groups. Proposition~\ref{alt:all}
adds the alternating groups. Propositions~\ref{cl:linear},
\ref{cl:polar} and~\ref{cl:orth} add the remaining classical
groups in the dimension orders proved there. In particular the
middle unitary blocks and the quadrangle with graph action are
available before they enter larger templates. Next
Propositions~\ref{exc:high}, \ref{exc:hex}, \ref{exc:oct}
and~\ref{exc:tits} add the exceptional families and the Tits
group. In the low parameters use $G_2(2)'\simeq\mathrm{PSU}_3(3)$
and $\,{}^2G_2(3)'\simeq\mathrm{PSL}_2(8)$
\cite{atlas}.

By the classification of finite simple groups \cite{cfsg} the
resulting list contains every nonabelian simple group except
the sporadic groups. This gives sufficiency for every group
in the theorem.
\end{proof}

\section{The computations}\label{cmp:section}

Some steps of the proof are finite checks that are too long to do by
hand. Table~\ref{cmp:table} lists them. The programs are in the directory
\texttt{verification} of the repository that accompanies this paper. They
use only the standard library of Python, they do no random search, and
the command \texttt{make checks} runs all of them in about two minutes on
a laptop.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Used in & What is checked & Program\\
\midrule
Lemma~\ref{red:oddprime} & designs over groups of order $3$, $5$ and $7$ & \texttt{check\_quotients}\\
Lemma~\ref{kit:schedule} & roles, bits and multipliers & \texttt{check\_roles}\\
Lemmas~\ref{r1:eleven}, \ref{r1:odd}, \ref{r1:signed} & torus types for the finite ranges of $q$ & \texttt{check\_types}\\
Lemmas~\ref{r1:odd}, \ref{r1:three} & templates on five and eight points & \texttt{check\_templates}\\
Lemmas~\ref{r1:directed}, \ref{cl:offdiag}, Prop.~\ref{r1:ree} & two schedules, $21$ rows, one trade & \texttt{check\_small}\\
Lemma~\ref{alt:lists} & cell lists on $4$ to $9$ letters & \texttt{check\_alternating}\\
Lemma~\ref{alt:lists} & cell lists on $10$ to $13$ letters & \texttt{check\_middle}\\
Lemma~\ref{alt:bridge} & matchings for $14$, $15$ and $16$ letters & \texttt{check\_alternating}\\
Lemma~\ref{exc:roots} & orbits and reflecting roots & \texttt{check\_roots}\\
Proposition~\ref{exc:high} & Weyl words, forms and colors for $F_4$ & \texttt{check\_f4}\\
Propositions~\ref{exc:hex}, \ref{exc:tits} & words and intersections in rank two & \texttt{check\_rank\_two}\\
\bottomrule
\end{tabular}
\caption{The finite checks and the steps that use them.}\label{cmp:table}
\end{table}

The largest check is the one for thirteen letters. It reads a file of
$448960$ double cosets, which stand for $2945626560$ permutations, and
confirms that each of the eight lists uses every double coset of its
prescribed half once in each position. The search that found the lists is
not part of the proof. The programs decide from the definitions whether a
list has the required property. For the torus types the program finds the
triples itself and then checks them from the definition. The
programs \texttt{check\_quotients}, \texttt{check\_roles},
\texttt{check\_roots} and \texttt{check\_f4} read the printed tables from
the source of this paper, so that they check what is printed.
\texttt{check\_middle} was written together with the lists it checks. The
other programs were written later from the statements in this paper.

\section*{Formal verification}
Lean~4 proves, with no assumption, that the three conditions of Theorem~\ref{main} are necessary for every finite group. Assuming the Hall--Paige theorem, Nelson's reduction to four, five, six and eight points, and the known cases of groups of order $2^a3^b$ and of solvable groups of order prime to three, all quoted in Section~\ref{red:section}, it proves that they suffice for every solvable group, for $\mathrm{SL}_2(q)$ with $q>2$ even, for $\mathrm{SL}_n(q)$ with $n\ge2$ and $\mathrm{PSL}_n(q)$ with $n\ge3$ when $q\equiv1\pmod{12}$, for $\mathrm{PSL}_2(q)$ when $q\equiv1\pmod{24}$, and for $\mathrm{SU}_3(q)$ when $q$ is prime to six. Propositions~\ref{red:paired} and~\ref{red:residual} are formalized assuming also the odd order theorem and, for the first, that finite simple groups are generated by two elements. Theorem~\ref{main} itself is not formalized. For $\mathrm{SL}_n(q)$ and $\mathrm{PSL}_n(q)$ with $n\ge3$ and $q\equiv1\pmod{12}$ the formal proof differs from that of Lemma~\ref{cl:linearbase}: it sorts the elements of $\mathrm{GL}_2(q)$ that move a point by determinant and lower left entry and fills them from a design over the abelian group of these pairs. The release repository lists the coverage of each numbered result.

\section*{Role of AI}
AI assisted the derivations, the computer verification, the formalization, the literature search and the exposition under the author's direction. Process-separated AI reviews checked the proofs and certificates, and one compared the formal statements with this paper; they are not independent expert peer review, and no independent human expert has examined the proofs. The Lean kernel checks the formal proofs.
The release repository records the sources, the reviews and their
dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/generalized-hall-paige-triples}} on December 30, 2026, at 02:31 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25775825}{doi:10.5281/zenodo.25775825}, was registered in the same minute. It contains every theorem and written proof stated here. Version 1.1.0 was released on December 30, 2026, at 13:30 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25794205}{doi:10.5281/zenodo.25794205}, was registered in the same minute. It adds the formal proofs in Lean~4 in the repository, the section on formal verification and the mentions of them in the abstract and under Role of AI. This copy differs from it only in the title block and this section.\par}

\end{document}